\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{fd4f07cdefe68ade415b61158346459c645c9d845cffdb8c1ebe8faadd34430a}
\newcommand{\revB}{b35a5d05bdc378e3b7858aea3c9872d1205dfae007b8f1f20e6944dbe801c170}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Ex}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\sz}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\Acost}{\mathrm A}
\newcommand{\Tinf}{T_\infty}
\newcommand{\Vinf}{V_\infty}
\newcommand{\Ginf}{G_\infty}
\newcommand{\Rinf}{R_\infty}
\newcommand{\Pe}{P_\eps}
\newcommand{\Rar}{R_{\mathrm{ar}}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\dx}{d_\times}
\newcommand{\eP}{\widehat P}
\newcommand{\tp}[1]{#1^{\top}}
\newcommand{\sq}[1]{[0,#1]^2}
\newcommand{\cconv}{\overline{\operatorname{conv}}\,}

\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\co}{co}

\title{The Ingleton region under independent repetition}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{The Ingleton region under independent repetition}

\hypersetup{
  pdftitle={The Ingleton region under independent repetition},
  pdfauthor={Yifeng Li},
  pdfsubject={For a finite pair (X,Y) with law P, let T(P) be the infimum of I(X;Y|C) + I(X;Y|D) + I(C;D) over finite auxiliaries C, D. We answer Zhang's single-letterization question negatively: for the binary law P = (e, (1-e)/2, (1-e)/2, 0) in the order 00, 01, 10, 11, with n = 2\textasciicircum 400 and e = 1/(400n), T(P\textasciicircum n) < n T(P), and the normalized triple of some extension of P\textasciicircum n lies outside the closed convex hull of the one-copy region. With L = log(1/e) and V(m) = I(X;Y) - T(P\textasciicircum m)/m in nats, for 0 < e < 1 and L >= 64 the supremum over m >= 1 of |V(m)/(eL) - min(1, log m/L)| is at most 49/sqrt(L), while |V(1)/e - log L| <= 15 when (1-e)/(2e) >= 16; under the latter condition, for every real B, every one-copy extension with I(X;Y) - I(X;Y|C) - I(X;Y|D) - I(C;D) >= V(1) - Be has at least exp(-24-B)L letters in each record. For general finite sources, with E the infimum of I(X;Y|W) + I(W;X|Y) + I(W;Y|X), we characterize equality in E + T >= I(X;Y), prove that it is invariant under stabilization, and characterize zero cost by a hierarchy of finite linear feasibility tests. A positive multiple of (x,y,z,t) occurs as (H(X),H(Y),I(X;Y),E) for a finite pair exactly when 0 <= t <= z <= min(x,y) and either t = 0 or t < min(x,y) - z},
  pdfkeywords={Ingleton region, auxiliary random variables, independent repetition, single-letter characterization, uncertainty inequality, entropy inequalities, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For a finite pair $(X,Y)$ with law $P$, let $T(P)$ be the infimum of
$I(X;Y\mid C)+I(X;Y\mid D)+I(C;D)$ over finite auxiliaries $C,D$. We answer Zhang's
single-letterization question negatively: for the binary law
$\Pe=(\eps,(1-\eps)/2,(1-\eps)/2,0)$ in the order $00,01,10,11$, with $n=2^{400}$ and $\eps=1/(400n)$, we prove
$T(\Pe^n)<nT(\Pe)$, and the normalized triple of some extension of $\Pe^n$ lies outside the closed convex hull
of the one-copy region. Writing $L=\log(1/\eps)$ and $V_m=I(X;Y)-T(\Pe^m)/m$ in nats, we prove for
$0<\eps<1$ and $L\ge64$ that the supremum over $m\ge1$ of $\abs{V_m/(\eps L)-\min(1,\log m/L)}$ is
at most $49/\sqrt L$, while $\abs{V_1/\eps-\log L}\le15$ when $(1-\eps)/(2\eps)\ge16$. Under the
latter condition, for every real $B$, every one-copy extension with
$I(X;Y)-I(X;Y\mid C)-I(X;Y\mid D)-I(C;D)\ge V_1-B\eps$ has at least $e^{-24-B}L$ letters in each
record. For general finite sources, with $E$ the infimum of $I(X;Y\mid W)+I(W;X\mid Y)+I(W;Y\mid X)$
over finite auxiliaries $W$, we characterize equality in the uncertainty inequality
$E+T\ge I(X;Y)$, prove that this equality is invariant under stabilization, and characterize zero
cost by a hierarchy of finite linear feasibility tests. Finally, a positive multiple of
$(x,y,z,t)$ occurs as $(H(X),H(Y),I(X;Y),E)$ for a finite pair exactly when
$0\le t\le z\le\min(x,y)$ and either $t=0$ or $t<\min(x,y)-z$. Every numbered statement of this
paper is formalized in Lean~4.
\end{abstract}

\keywords{Ingleton region, auxiliary random variables, independent repetition, single-letter
characterization, uncertainty inequality, entropy inequalities, formal verification}

\section{Introduction}\label{sec:intro}

Let $(X,Y)$ have law $P$ on a finite set $A\times B$ and $M=I(X;Y)$. Two records $C,D$ jointly
distributed with $(X,Y)$ cost $b=I(X;Y\mid C)+I(X;Y\mid D)+I(C;D)$, one record $W$ costs
$\Acost(W)=I(X;Y\mid W)+I(W;X\mid Y)+I(W;Y\mid X)$, and $T$ and $E$ are the infima over finite
records (\cref{sec:defs}). Zhang proved $0\le T\le M$ and wrote that it was not known whether
$T$ is single-letterizable, that is, whether $T(Z^n,U^n)=nT(Z,U)$ for $n$ independent copies of his
pair \cite[Theorem~7 and the paragraph after it, p.~58]{Zhang03}; he states, in normalized form,
that the sum of the two normalized coefficients $E/M$ and $\lim_nT(P^n)/(nM)$ is at least one for
$M>0$, the first coefficient being defined as one at $M=0$ \cite[p.~57, and Theorem~8,
p.~58]{Zhang03}. Csirmaz and Csirmaz study the closed region $R$ of triples
$(I(X;Y\mid C),I(X;Y\mid D),I(C;D))$ and its lower envelope over the square $\sq M$
\cite[(5), (7) and (8), pp.~6--7]{CC26} and the stabilized lower envelope \cite[(11), p.~8]{CC26},
and ask for the pairs with $E+T=M$ and the size of the gap
\cite[after (14), p.~10, and Section~9, pp.~32--33]{CC26}, whether some pair needs unbounded
alphabets, and whether the stabilized envelope is always the lower convex envelope of the envelope
\cite[pp.~33--34]{CC26}.

The law with three positive cells $\Pe=(\eps,(1-\eps)/2,(1-\eps)/2,0)$ on $\{0,1\}^2$, in the order
$00,01,10,11$, answers the question about powers in the negative. Write $L=\log(1/\eps)$,
$r_m=T(\Pe^m)/m$, $V_m=M-r_m$ and $\Tinf=\inf_{m\ge1}r_m$ (\cref{sec:defs}); logarithms
are natural. The first theorem gives the comparison at an explicit length and the separation of the
regions by the coordinate sum, with the regions $R$, $\Rinf$, the lower envelope $z_S$ and its convex
envelope $\co_tz_S$ on $\sq t$ of \cref{def:regions}.

\needspace{14\baselineskip}
\begin{theorem}\label{thm:counterexample}
\begin{enumerate}[label=(\alph*)]
\item Let $n=2^{400}$ and $\eps=1/(400n)$. Then $V_n>100\eps$, $V_1<20\eps$,
$T(\Pe^n)<nT(\Pe)$, and some $j<400$ satisfies $T\bigl((\Pe^{2^j})^2\bigr)<2T(\Pe^{2^j})$.
Some extension of $\Pe^n$ has $b/n<T(\Pe)$, and its triple divided by $n$ lies outside
$\cconv R(\Pe)$.
\item For every $0<\eps<1$ with $L\ge10000$, $\Tinf(\Pe)<T(\Pe)$.
\item For every law $P$ on $A\times B$, $\Tinf(P)<T(P)$ if and only if there are $m\ge1$ and an
extension of $P^m$ with $b/m<T(P)$.
\item There is $\eps_0>0$ with the following property. Let $P$ be a law on $A\times B$ with
$\Tinf(P)<T(P)$, or $P=\Pe$ with $\eps=1/(400\cdot2^{400})$, or with $0<\eps<1$ and $L\ge10000$, or
with $0<\eps<\eps_0$. Then there are $m\ge1$ and an extension of $P^m$ whose triple $w$ gives a
point $v=w/m\in\Rinf(P)$ with $v\notin\cconv R(P)$, $v_1+v_2+v_3<T(P)$, $(v_1,v_2)\in\sq{M(P)}$ and
$z_{\Rinf(P)}(v_1,v_2)\le v_3<\co_{M(P)}z_{R(P)}(v_1,v_2)$.
\end{enumerate}
\end{theorem}

\noindent Thus $T$ is not single-letterizable, which answers the question of
\cite[p.~58]{Zhang03} in the negative, and for some power $Q$ of $\Pe$ already two copies give
$T(Q^2)<2T(Q)$. Taking the arithmetic mean of the triples $(0,M,0)$ and $(M,0,0)$ of the records
$(X,\text{constant})$ and $(\text{constant},Y)$ puts $(M/2,M/2,0)$ into $\conv R$, and every point of
$\cconv R$ has coordinate sum at least $T$ (\cref{sec:defs}).
For $\Pe$ at $\eps=1/(400\cdot2^{400})$ and whenever $L\ge10000$, (d) answers the question of
\cite[p.~34]{CC26}. Exchanging both labels
turns $\Pe$ into the law $(0,p,p,1-2p)$ of \cite[Section~7]{CC26} with $p=(1-\eps)/2$. For
$497/1000\le p\le1/2$, that is $0\le\eps\le3/500$, Phal and Gemini prove in Lean that $(M/2,M/2,0)$
occurs on two copies at half scale while the closed one-copy region has height greater than $3/1000$
nats there \cite[Theorem~1.9, p.~5]{PhalGemini26}; at the fair endpoint $\eps=0$ this enlargement is
also proved by Correia \cite[Theorem~1, p.~2]{Correia26} and, independently, by Riis, as reported in
\cite[footnote~1, p.~27]{CC26}. \Cref{thm:counterexample}(d) separates the stabilized region from $\cconv R$ by the sum.
\Cref{thm:counterexample}(a), (b) and \cref{thm:profile} are proved in \cref{sec:profile},
\cref{thm:counterexample}(c), (d) and the last assertion of (a) in \cref{sec:defs}, and the sign $\Ginf>0$ in
\cref{thm:profile}(c) follows from \cref{prop:stars}(c).

The second theorem gives the deficit for all block lengths with one error term.

\begin{theorem}\label{thm:profile}
Let $0<\eps<1$, and write $P=\Pe$, $M=M(P)$, $E=E(P)$, $\Vinf=M-\Tinf(P)$ and $G_m$, $\Ginf$,
$\ell(\eps,\theta)$ as in \cref{sec:defs}.
\begin{enumerate}[label=(\alph*)]
\item For all $m,k\ge1$, $0\le V_1\le V_m\le\Vinf\le E\le H_P(X\mid Y)\le h(\eps)\le\eps(L+1)$ and
$\fl{m/k}\,k\,V_k\le mV_m$.
\item If $L\ge64$, $m\ge1$ and $m\eps\le L^{-2}$, then
\[
\max\bigl(\log L-15,\ \log m-30\bigl(1+\sqrt{\log(2m)}\bigr)\bigr)\le V_m/\eps\le\log m+\log L+16.
\]
\item If $L\ge64$, then $L-49\sqrt L\le\Vinf/\eps\le L+1$,
$\abs{\Tinf(P)-(M-\eps L)}\le49\eps\sqrt L$, $\abs{E/\eps-L}\le49\sqrt L$, $0<\Ginf\le50/\sqrt L$,
and for every $m\ge1$
\[
\abs{V_m/\eps-\min(L,\log m)}\le49\sqrt L,\qquad
\abs{G_m-\max(0,1-\log m/L)}\le98/\sqrt L;
\]
moreover $\sup_{m\ge1}\abs{V_m/(\eps L)-\min(1,\log m/L)}\le49/\sqrt L$.
\item If $0<\theta<1$, then $\ell(\eps,\theta)$ is the least $m$ with $m\ge1$ and
$V_m\ge\theta\Vinf$; if moreover $L\ge64$ and $(1-\theta)\sqrt L\ge50$, then
$\abs{\log\ell(\eps,\theta)-\theta L}\le98\sqrt L$.
\end{enumerate}
\end{theorem}

\noindent For $k>m$ the inequality in (a) is trivial, since $\fl{m/k}=0$ and $mV_m\ge0$.

\Cref{lem:lengths,cor:least-length} in \cref{sec:profile} add the bounded-length, limiting and
threshold statements for $\Pe$.

\paragraph{Hiding the position of an erasure.} After the second bit is complemented, a word of
$\Pe^m$ leaves the diagonal only at its erasures. The upper bound in \cref{thm:profile} charges the
deficit to the masses incident to off-diagonal cells (\cref{prop:incidence}). For the lower bound,
conditional on exactly one erasure its position $S$ is uniform on the $m$ coordinates. We construct
labels $A',B'$ whose lists intersect in $\{S\}$, while $I(S;A')+I(S;B')+I(A';B')$ is small
(\cref{lem:lists}). The two records together identify $S$. Each list contains many candidate
positions, so that a single label says little about $S$, and each record sees its list only when its
own flag is on; the two flags are independent, so that they add no information shared by the
records. The identity for ordinary palette parity laws is \cite[Proposition~2.7]{LiPalette26};
palette records with parities and a construction in a norm layer of a box are due to Chandler
\cite[Proposition~13, (16), Lemmas~15 and~16, pp.~7--9]{Chandler26}, and a random flip of a
matching bit on Ruzsa--Szemer\'edi graphs to Csirmaz \cite[Definition~1, p.~9]{CsirmazRS26}. Here
the flip is directed, at a loss of at most $4\log2$ (\cref{lem:restriction}); the construction lives
on the product source $\Pe^m$ itself; and the private flags move the entropy charge of the flags to
the event of two or more erasures (\cref{prop:flags}).

\paragraph{Both records must be large.} By \cref{thm:alphabet}, if $0<\eps<1$ and
$a=(1-\eps)/(2\eps)\ge16$, then for every real $B$ every extension of $\Pe$ with
$\Delta\ge V_1-B\eps$ has $\min(\sz C,\sz D)\ge e^{-24-B}L$, while some extension with both sizes
at most $\log a$ has $\Delta\ge V_1-28\eps$. If moreover $0<\theta<1$ and
$4e^{29}\le L^{1-\theta}$, the least common cap retaining $\theta V_1$ lies between
$e^{-24}L^\theta$ and $\ce{e^{29}L^\theta}$. For fixed $0<\theta<1$ its logarithm divided by
$\log L$ tends to $\theta$ as $\eps\to0$ (\cref{cor:cap-exponent}).
No alphabet bound depending only on the two source alphabet sizes therefore suffices for exact
optimization of $T$: for every $k\ge1$ and all sufficiently small $\eps>0$, the supremum of
$\Delta$ over the extensions of $\Pe$ with $\sz C\le k$, and likewise with $\sz D\le k$, is less
than $V_1=M-T$ (\cref{cor:cap-exponent}); for $k\ge2$ this holds whenever $e^{24}k<L$
(\cref{thm:alphabet}).
Whether a single law needs records of unbounded size is question~(2) of \cref{sec:open}. Here the
law varies with the size of the records; Csirmaz and Csirmaz bound one alphabet when the other is
fixed and observe numerical growth \cite[pp.~16, 25 and~32]{CC26}.

\paragraph{Equality in the uncertainty relation.} For every law $M\le E+\Tinf\le E+T$
(\cref{prop:products}). By \cref{thm:equality}, $E+T=M$ holds exactly when $E+\Tinf=M$, and
exactly when the law of every component of the support has $T=0$; then $T=\Tinf=H(J)$, with $J$
the component of $(X,Y)$. A gain under repetition therefore occurs only where the relation is
strict, and there the gap is uniform in the block length, with greatest margin $E+\Tinf-M$
(\cref{thm:equality,prop:component-tests}). The proof extracts one cheap copy from any cheap block
(\cref{prop:extract}) and then decodes the output of a minimizing record
(\cref{sec:support,sec:extract,sec:rigidity}). Without four-cycles $T=0$ is an explicit star test,
and for the bit law with $0<\eps<1$, $E+T=M$ holds exactly when $\eps\ge1/2$ (\cref{prop:stars}).
This gives the characterization of equality asked for after (14) in \cite[p.~10]{CC26}, with $T=0$
characterized in turn by \cref{thm:covering}, and for $\Pe$ the size of the gap is estimated in
\cref{thm:profile}(c).
Hammer, Romashchenko, Shen and Vereshchagin give the law $(1/2,1/4,1/4,0)$, which is $P_{1/2}$, as
$\alpha=\gamma(1-\delta)$, $\beta=\delta(1-\gamma)$ with independent fair bits $\gamma,\delta$ and
$I(\alpha;\beta\mid\gamma)=I(\alpha;\beta\mid\delta)=I(\gamma;\delta)=0$ \cite[second example in the
proof of Theorem~4, p.~457]{HRSV00}; Zhang gives explicit independent perfect coverings of this law
\cite[p.~52]{Zhang03}; Csirmaz and Csirmaz show that the lower envelope of the law $(0,p,p,1-2p)$
vanishes at the origin for $0<p\le1/4$, that is $1/2\le\eps<1$, with independent binary $c,d$, and
compute its height at the origin for $1/4\le p\le1/2$ \cite[Claims~6 and~7, p.~24]{CC26}; and Phal
and Gemini prove in Lean that $(0,0,0)$ is a triple of the bit law for $1/2\le\eps<1$
\cite[Theorem~1.8, p.~5]{PhalGemini26}. Beyond these, \cref{prop:stars} proves the star criterion
for every four-cycle-free support, the threshold $\eps\ge1/2$ for both $E+T=M$ and $E+\Tinf=M$, and
the strict gap $E+\Tinf>M$ for $\eps<1/2$. For the uniform law on the $n+n$ necklace, He states,
for ordinary single-copy optimization, a gap $E+T-M$ with an explicit positive lower bound at $n=3$
and one independent of $n$ for $n\ge4$ \cite[abstract]{HeGap26}; by \cref{prop:stars}(b), every law
positive exactly on the cells $(i,i)$ and $(i,i+1\bmod n)$, $n\ge3$, has a gap uniform in the block
length.

\paragraph{Zero cost.} \Cref{thm:covering} characterizes $T=0$ by independent coverings on two
copies of the simplex of laws, by linear tests on random $k\times k$ grids with independent entries
at positions in different rows and different columns, at every order or at arbitrarily large orders,
and by grids of small discrepancy. Applied to the components,
these tests characterize $E+T=M$ (\cref{thm:equality}). Two rows with disjoint supports and masses
of product $p$ force $T\ge p^2/6$ (\cref{prop:disjoint}).

\paragraph{Earlier bounds.} Additivity of $E$ on independent copies and the non-strict bounds are
due to Zhang \cite[Theorems~5(2) and~6, pp.~54--57]{Zhang03}; the alphabet bound $\abs A\abs B+2$
for the upward-closed tension region, its closedness and its additivity to Prabhakaran and
Prabhakaran \cite[(3), p.~4, Theorem~2.4, p.~5, and proof of Theorem~5.7, part~4,
pp.~17--18]{PP14}; and the coupling behind the eight terms of \cref{prop:products} to
\cite[proof of Theorem~1 after (6), pp.~149--150, and Lemma~8, pp.~158--159]{MMRV02}. Hammer,
Romashchenko, Shen and Vereshchagin prove for five random variables
$H(\xi)\le2H(\xi\mid X)+2H(\xi\mid Y)+I(X;Y\mid C)+I(X;Y\mid D)+I(C;D)$ \cite[Theorem~8, (15),
pp.~460--461]{HRSV00}; \cref{prop:components} gives $T(P)=H(J)+\sum_jw_jT(P_j)$, with the weights
$w_j$ and laws $P_j$ of the components $j$ of the support, and the behaviour of a minimizing record on
each component. Csirmaz shows that under two conditional independences the conditional law is constant
on a connected support \cite[proof of Theorem~2, p.~3]{Csirmaz23}, and Mergen states that one binary
auxiliary suffices for the tension region of a binary pair \cite[summary of Theorem~1, p.~5]{Mergen26}. In \cref{lem:spread} the
common support of a minimizing record follows from optimality alone.

\paragraph{Exact ratios.} The equality $E=M$ also governs a question of its own, treated in
\cref{sec:ratios}: which quadruples $(H(X),H(Y),M,E)$ occur up to a positive factor. By
\cref{thm:ratios} these are exactly the $(x,y,z,t)$ with $0\le t\le z\le\min(x,y)$ and either $t=0$
or $t<\min(x,y)-z$. This determines the region $\Rar$ of entropy ratios at which $E=M$, which is the
$\Rar$ part of \cite[Problem~1, p.~60]{Zhang03}, and the rays realized with
$E=\min(M,H(X\mid Y),H(Y\mid X))$, asked for by Matveev and Romashchenko \cite[Section~7.3, p.~39,
and footnote~5]{MR26}. The rays with $E=M>0$ come
from a spectral condition: if a $d$-regular bipartite graph with $d>0$ and $N\ge1$ vertices on each
side has centred biadjacency matrix of norm at most $\lambda$ and $8N\lambda^2\le d^3$, its uniform
edge law has $E=M$ (\cref{prop:bilinear}).

\paragraph{Formal verification.} Every numbered statement is formalized in Lean~4 with Mathlib, in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0184}{\texttt{B0184}} and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0185}{\texttt{B0185}} of the repository
\cite{clarelab2026math}, published by the author, and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0064/lean}{\texttt{papers/P0064/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0064/lean-covering}{\texttt{papers/P0064/lean-covering}}
of \cite{li2026math}; \cref{thm:equality}, the numbered statements of \cref{sec:tests} and
\cref{prop:disjoint} rest also on \texttt{B0185} and \texttt{papers/P0064/lean-covering}, and
\cref{lem:quantize}(b) and the cap estimate after \cref{lem:quantize} also on \texttt{B0185},
and \cref{app:lean} gives the commits and the declarations of every numbered statement.

\section{Finite records and separation by the sum}\label{sec:defs}

Logarithms are natural and entropies are in nats; $\log x=\log\abs x$ for $x<0$, $\log0=0$ and
$x/0=0$. The natural numbers $\N$ contain $0$, $\nset n=\{0,\dots,n-1\}$, and $n-k$ for $n,k\in\N$
is truncated subtraction, written $(n-k)_+$ in formulas. For $a,k\in\N$ with $k\ge1$, $\fl{a/k}$ is
the quotient in $\N$, and for real $x$, $\ce x$ is the least natural number at least $x$. The infimum
of a set of reals that is empty or unbounded below is $0$, and so is the supremum of a set that is
empty or unbounded above. Limits in $\eps$ are taken as $\eps\to0$ from the right, and
\enquote{eventually} refers to this limit. Alphabets and sample spaces are finite sets, except the
measurable spaces of \cref{sec:tests}; $\varphi(t)=-t\log t$, and $h$ is the binary entropy
function. Probability assertions concern nonnegative normalized weights.

Let $\Omega$ be a finite set. A weight $\mu\colon\Omega\to\R$ is a \emph{law} if $\mu\ge0$ and
$\sum_\omega\mu(\omega)=1$. For a property $s$ of atoms, $\Pr_\mu(s)=\sum_{s(\omega)}\mu(\omega)$; for
a map $f$ on $\Omega$, its law is $\mu_f(x)=\Pr_\mu(f=x)$ and its entropy is
$H_\mu(f)=\sum_{x\in f(\Omega)}\varphi(\mu_f(x))$. For maps $f,g,u$ on $\Omega$,
$I_\mu(f;g)=H_\mu(f)+H_\mu(g)-H_\mu(f,g)$,
$I_\mu(f;g\mid u)=H_\mu(f,u)+H_\mu(g,u)-H_\mu(u)-H_\mu(f,g,u)$ and $H_\mu(f\mid u)=H_\mu(f,u)-H_\mu(u)$.
The \emph{size} $\sz f$ of a map $f\colon\Omega\to\N$ is the number of its values at atoms of positive
weight. The weight conditioned on $s$ is $\mu(\omega\mid s)=\mu(\omega)/\Pr_\mu(s)$ if $s(\omega)$ holds
and $0$ otherwise. A \emph{table} on $A\times B$ is a function $P\colon A\times B\to\R$. For a table
$P$, with $X,Y$ the coordinate maps of $A\times B$ and the weight $P$, put $H_P(X)$, $H_P(Y)$,
$M(P)=I_P(X;Y)$ and $d=d(P)=\sz{A\times B}$, and for a table $Q$ the \emph{product defect}
$e(Q)=\sum_{(x,y)}\bigl(Q(x,y)-Q_X(x)Q_Y(y)\bigr)^2$, with $Q_X,Q_Y$ the laws of the coordinates
under $Q$.

An \emph{extension} of a table $P$ on $A\times B$ consists of a finite set $\Omega$, a law $\mu$ on
$\Omega$, maps $X\colon\Omega\to A$ and $Y\colon\Omega\to B$ such that the law of $Z=(X,Y)$ is $P$, and
two \emph{records} $C,D\colon\Omega\to\N$. Its two costs and its deficit are
\[
\Acost(C)=I(X;Y\mid C)+I(C;X\mid Y)+I(C;Y\mid X),\quad
b=I(X;Y\mid C)+I(X;Y\mid D)+I(C;D),\quad
\Delta=I(X;Y)-b,
\]
all under $\mu$; in the first cost the record is called $W$, and $\Acost(W)$ ignores $D$. For a
cell $z$, $I_z(C;D)$ is $I(C;D)$ under $\mu(\cdot\mid Z=z)$. Finally $E(P)=\inf\Acost(W)$ and
$T(P)=\inf b$, the infima over all extensions of $P$, taken separately. For an extension of a law
$P$ one has $I(X;Y)=M(P)$, so $\Delta=M(P)-b$.

For tables $P$ on $A\times B$ and $Q$ on $U\times V$, the \emph{power} $P^n$ is the table on $A^{\nset n}\times B^{\nset n}$
with $P^n(x,y)=\prod_{i\in\nset n}P(x_i,y_i)$, the \emph{tensor product} $P\otimes Q$ is the table on
$(A\times U)\times(B\times V)$ with $(P\otimes Q)((x,u),(y,v))=P(x,y)Q(u,v)$, and $\tp P(y,x)=P(x,y)$.
The \emph{rate} is $r_n=r_n(P)=T(P^n)/n$ and $\Tinf(P)=\inf_{n\in\N}r_{n+1}$; the \emph{deficit
rate} is $M(P)-r_n$ and the \emph{stabilized deficit} is $M(P)-\Tinf(P)$. For a law $P$ the power $P^0$ has one
cell of mass one and $T(P^0)=0$; every rate, supremum and infimum of the paper ranges over
$m\ge1$.

For real $\eps$ the \emph{bit table} $\Pe$ on $\{0,1\}\times\{0,1\}$ has $\Pe(0,0)=\eps$,
$\Pe(0,1)=\Pe(1,0)=(1-\eps)/2$ and $\Pe(1,1)=0$; it is a law for $0\le\eps\le1$. Put
$L=\log(1/\eps)$, $V_m=M(\Pe)-r_m(\Pe)$ and $\Vinf=M(\Pe)-\Tinf(\Pe)$. For $m\in\N$ and real
$\theta$, the length $m$ \emph{retains} $\theta$ if $m\ge1$ and $\theta\Vinf\le V_m$, and
$\ell(\eps,\theta)$ is the least retaining length, or $0$ if there is none. Finally
$G_m=(E(\Pe)-V_m)/(\eps L)$ and $\Ginf=(E(\Pe)-\Vinf)/(\eps L)$.

\begin{definition}\label{def:regions}
Let $P$ be a table on $A\times B$. The \emph{triple} of an extension is
$\bigl(I(X;Y\mid C),I(X;Y\mid D),I(C;D)\bigr)\in\R^3$. The \emph{region} $R=R(P)$ is the closure of
the set of triples of extensions of $P$, and the \emph{stabilized region} is
$\Rinf=\Rinf(P)=\overline{\bigcup_{n\in\N}(n+1)^{-1}R(P^{n+1})}$. For $S\subseteq\R^3$ and
$u\in\R^2$ the \emph{lower envelope} is $z_S(u)=\inf\{z:(u_1,u_2,z)\in S\}$. For real $t$ the
\emph{convex envelope} $\co_t z_S(u)$ is the supremum of $f(u)$ over the functions
$f\colon\R^2\to\R$ that are convex on the square $\sq t$ and satisfy $f\le z_S$ there.
\end{definition}

The extension of a law $P$ in which $C$ encodes $X$ injectively and $D$ is constant has triple
$(0,M,0)$, and the one with $C$ constant and $D$ encoding $Y$ has triple $(M,0,0)$. The arithmetic
mean of the two triples is the midpoint $(M/2,M/2,0)\in\conv R$, and its coordinate sum $M$ is at
least $T$, as every coordinate sum on $\cconv R$ is (proof of \cref{thm:counterexample} below). The
separation in \cref{thm:counterexample}(d) is a strict comparison of this kind for the sum.

\begin{proposition}\label{prop:products}
\begin{enumerate}[label=(\alph*)]
\item For laws $P$ on $A\times B$ and $Q$ on $U\times V$, $E(P\otimes Q)=E(P)+E(Q)$ and
$T(P\otimes Q)\le T(P)+T(Q)$.
\item For every law $P$, $r_n\to\Tinf$ as $n\to\infty$, $M-\Tinf$ is the least upper bound of
$\{M-r_{n+1}:n\in\N\}$, $M\le E+\Tinf$, $\Tinf\le T$, and $n(M-E)\le T(P^n)$ for every $n\ge1$.
\item Let $\mu$ be a law on a finite set, $X,Y,W$ maps into finite sets and $C,D$ maps into $\N$ with
$I(W;C,D\mid X,Y)=0$, and let $\Acost(W)$ and $b$ be formed as for an extension above. Then
\begin{multline*}
I(X;Y\mid W,C)+I(X;Y\mid W,D)+I(C;D\mid W)+I(W;X,Y\mid C,D)\\
+I(W;C\mid X)+I(W;C\mid Y)+I(W;D\mid X)+I(W;D\mid Y)=\Acost(W)+b-I(X;Y),
\end{multline*}
and each of the eight terms on the left is nonnegative.
\end{enumerate}
\end{proposition}

\begin{proof}
Product extensions with paired records add both costs, so $E$ and $T$ are subadditive. If $W$ is the
record of an extension of $P\otimes Q$, then $W$ is a record for the first pair and an encoding of
$(W,X_1,Y_1)$ one for the second; by independence of the pairs the cost of $W$ exceeds the sum of
these two costs by $2I(X_2;Y_1\mid X_1,W)+2I(Y_2;X_1\mid Y_1,W)\ge0$, proving (a). In (c) the hypothesis
gives $H(W,Z,S)=H(W,Z)+H(Z,S)-H(Z)$ for $S\in\{C,D,(C,D)\}$, $Z=(X,Y)$, and expanding the eight terms
gives the identity. For (b), couple an extension with record $W$ and one with records $C,D$ by the
weight $\mu(\omega)\nu(\omega')/P(z)$ on pairs of atoms at the same positive cell $z$; then (c) gives
$\Acost(W)+b\ge M$, hence $M\le E+T$. On $P^n$ this gives $n(M-E)\le T(P^n)$ by (a), and
subadditivity of $T(P^n)$ with Fekete's lemma gives $r_n\to\inf_{n\ge1}r_n=\Tinf\le r_1=T$; the
remaining clauses follow on dividing by $n$ and from the definition of $\Tinf$.
\end{proof}

\begin{proof}[Proof of \cref{thm:counterexample}(c), (d) and of the last assertion of (a)]
(c) Let $P$ be a law. If $\Tinf<T$, then $r_m<T$ for some $m\ge1$, which gives an extension of $P^m$
with $b<mT$; conversely $\Tinf\le r_m\le b/m$. (d) Take such an extension. If
$I(X;Y\mid C)>M(P^m)=mM$, replace $C$ by a constant, which makes $I(X;Y\mid C)=mM$ and $I(C;D)=0$
without increasing $b$, and treat $D$ in the same way. The triple $w$ of the result gives
$v=w/m\in\Rinf$ with $v_1+v_2+v_3<T$ and $(v_1,v_2)\in\sq M$. Since $T\le b$, every triple of an
extension of $P$ lies in the closed convex set $H$ of points of $[0,\infty)^3$ with coordinate sum at
least $T$, so $\cconv R\subseteq H$, which does not contain $v$. Triples are nonnegative, so
$\Rinf\subseteq[0,\infty)^3$ and $z_{\Rinf}(v_1,v_2)\le v_3$. For $u\in\sq M$ let $C$ reveal $X$
under an independent flag of probability $1-u_1/M$ and $D$ reveal $Y$ under another of probability
$1-u_2/M$, both flags on if $M=0$. Then $I(X;Y\mid C)=u_1$ and $I(X;Y\mid D)=u_2$, so the fibre of $R$
over $u$ is nonempty and its points have third coordinate at least $f(u)=\max(0,T-u_1-u_2)$. As $f$
is convex, $f\le z_R$ on $\sq M$ and every admissible function is at most $z_R(v_1,v_2)$ at
$(v_1,v_2)$, we get $\co_Mz_R(v_1,v_2)\ge f(v_1,v_2)>v_3$. For the bit law,
\cref{thm:counterexample}(a), (b), proved in \cref{sec:profile}, give $r_n<T$ for $n=2^{400}$ and
$\eps=1/(400n)$, and $\Tinf<T$ whenever $0<\eps<1$ and $L\ge10000$, that is, for
$0<\eps\le e^{-10000}$, so $\eps_0=e^{-10000}$ serves; in each case the argument above gives the point. Finally, as
$T(\Pe^n)<nT(\Pe)$ for $n=2^{400}$ and $\eps=1/(400n)$, some extension of $\Pe^n$ has $b/n<T(\Pe)$,
and its triple divided by $n$ has coordinate sum $b/n$, so it lies outside $H\supseteq\cconv R(\Pe)$.
\end{proof}

\section{Incidence bound and the one-copy alphabet}\label{sec:bounds}

\subsection{An upper bound from incident masses}\label{sec:incidence}

This section bounds the deficit $\Delta$ of a square law with positive diagonal by its off-diagonal
cells. For $0<\eps<1$, complementing the right bit turns $\Pe$ into the law with masses $(1-\eps)/2$ at $(0,0)$ and
$(1,1)$, $\eps$ at $(0,1)$ and $0$ at $(1,0)$; its only positive off-diagonal cell is
$(0,1)$, and complementing the right bit in an extension changes neither $I(X;Y)$ nor $b$. This exceptional cell is
the source of the one-copy estimates of \cref{sec:caps}.

\noindent On the power of order $m$ of the complemented law every diagonal entry equals
$((1-\eps)/2)^m$, and the off-diagonal mass is $1-(1-\eps)^m$.

\begin{definition}\label{def:incidence}
Let $A$ be a finite set and $P$ a table on $A\times A$. The \emph{off-diagonal cells} of $P$ form the
set $\mathcal E=\{(i,j):i\ne j,\ P(i,j)>0\}$. For $i\in A$ the \emph{incident cells} are
$\mathcal E_i=\{e\in\mathcal E:e_1=i\text{ or }e_2=i\}$, the \emph{degree} of $i$ is
$\abs{\mathcal E_i}$, and the \emph{incident mass} is $m_i=P(i,i)+\sum_{e\in\mathcal E_i}P(e)$.
\end{definition}

\noindent Throughout, $\alpha=\sum_{e\in\mathcal E}P(e)$ and $e=(e_1,e_2)$ for $e\in\mathcal E$.

\begin{proposition}\label{prop:incidence}
Let $A$ be a finite set and $P$ a law on $A\times A$.
\begin{enumerate}[label=(\alph*)]
\item Suppose $P(i,i)>0$ for every $i$. Let $\delta>0$ with $\sum_{e\in\mathcal E_i}P(e)\le\delta$ for
every $i$. Then for every extension of $P$ and every $a\colon A\times A\to\R$ with
$\max(m_{e_1},m_{e_2})\le a(e)P(e)$ for every $e\in\mathcal E$,
\[
\Delta\le9\alpha+\sum_{e\in\mathcal E}P(e)\log\frac{\delta}{P(e)}
+\sum_{e\in\mathcal E}P(e)\min\bigl(I_e(C;D),4+\log(1+\log a(e))\bigr).
\]
\item Let $d_0>0$ with $P(i,i)=d_0$ for every $i$, let $0<u\le1$ and $\lambda>0$, and suppose
$\sum_{e\in\mathcal E_i}P(e)\le ud_0$ for every $i$. Put $S=\sum_{e\in\mathcal E}P(e)\log(d_0/P(e))$.
Then every extension of $P$ satisfies
$\Delta\le\alpha(12+\log u+\log\lambda+2/\lambda)+S+S/\lambda$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix an extension; expectations are under $\mu$, and $\beta=\sum_{e\in\mathcal E}P(e)\log(\delta/P(e))$. For letters
$c,d$ and a cell $z$ put $\gamma_z(c)=\Pr(Z=z,C=c)$, $\eta_z(d)=\Pr(Z=z,D=d)$,
$\gamma^*_i=\gamma_{(i,i)}+\sum_{e\in\mathcal E_i}\gamma_e$ and likewise $\eta^*_i$, and
\[
U_i=\frac{\gamma^*_i(c)\eta^*_i(d)}{m_i},\quad B_z=\frac{\gamma_z(c)\eta_z(d)}{P(z)},\quad
R_*=\max\bigl(\{U_i\}_{i\in A}\cup\{B_e\}_{e\in\mathcal E}\bigr),\quad
S_*=\sum_im_i+\alpha-\sum_{c,d}R_*,
\]
the sum over $c$ and $d$ in the value sets of $C$ and $D$ on positive atoms. For $e=(i,j)\in\mathcal E$ let
$W_e=\min(U_i,U_j)/B_e$ and $O_e=\sum_{c,d}\min(U_i,U_j)$. Since $\sum_{c}\gamma^*_i(c)=m_i$ and
$\sum_c\gamma_z(c)=P(z)$, we have $\sum_{c,d}U_i=m_i$, $\sum_{c,d}B_e=P(e)$ and $\sum_im_i=1+\alpha$.

Step 1 (reference masses). We show
$\Delta\le10\alpha-S_*+\sum_{e\in\mathcal E}\Ex[\ind{Z=e}\log W_e(C,D)]$. For a record $R\in\{C,D\}$
let $A_R=\Ex\log\bigl(\Pr(X,R)\Pr(Y,R)/\Pr(Z,R)^2\bigr)$, the probabilities taken at the observed values,
and $A_0=\Ex\log\bigl(P_X(X)P_Y(Y)/P(Z)^2\bigr)$. Expanding the entropies gives
\[
\Delta=A_C+A_D-A_0-\Ex\log\bigl(\Pr(C,D)/B_Z(C,D)\bigr).
\]
On atoms at $(i,i)$, $\log t\le t-1$ bounds the part of $A_R$ by the excess of the row and column
masses of $(i,R)$ over the cell mass; summed over $i$ and letters this is
$\sum_i(P_X(i)-P(i,i))+\sum_i(P_Y(i)-P(i,i))=2\alpha$. Off the diagonal the row and column masses
of a letter are at most its incident masses $\gamma^*_i$ or $\eta^*_i$. In $A_0$ the diagonal terms
are nonnegative, and replacing $P_X(i)$ by $m_i\ge P_X(i)$ on the cells leaving $i$ costs at most
$P_X(i)\log(m_i/P_X(i))\le m_i-P_X(i)$, whose sum over $i$ is $\alpha$; likewise for columns. For the last
term split $\log(\Pr/B_Z)=\log(\Pr/R_*)+\log(R_*/B_Z)$, with $R_*>0$ on positive atoms. By
$\log t\ge1-1/t$ the first part has mean at least $1-\sum_{c,d}R_*=S_*-2\alpha$. At $(i,i)$,
$R_*\ge U_i\ge(P(i,i)/m_i)B_{(i,i)}$, and $\sum_iP(i,i)\log(P(i,i)/m_i)\ge\sum_i(P(i,i)-m_i)=-2\alpha$.
These five losses of at most $2\alpha$ leave, at an atom with $Z=e=(i,j)$, the logarithm
\[
\log U_i+\log U_j-\log B_e-\log R_*\le\log W_e,
\]
since $U_i,U_j\le R_*$.

Step 2 (one edge). Fix $e=(i,j)\in\mathcal E$, let $\pi$ be the law of $(C,D)$ given $Z=e$ and $\nu$
the product of its marginals; we show
\[
\Ex_\pi\log W_e\le\log(O_e/P(e))+\min\bigl(I_e(C;D),4+\log(1+\log a(e))\bigr).
\]
As $\pi_C(c)=\gamma_e(c)/P(e)$ and $\pi_D(d)=\eta_e(d)/P(e)$, we get
$0<\Ex_\nu W_e\le O_e/P(e)$. Jensen's inequality for $W_e\nu/\pi$ on the support of $\pi$ gives
$\Ex_\pi\log W_e\le I_e(C;D)+\log\Ex_\nu W_e$. For the second bound put $x=\gamma^*_i/\gamma_e$,
$y=\gamma^*_j/\gamma_e$ (functions of $c$), $x'=\eta^*_i/\eta_e$, $y'=\eta^*_j/\eta_e$ (functions of $d$),
$a_i=m_i/P(e)$ and $a_j=m_j/P(e)$. These ratios are evaluated on the positive marginal supports of
$\pi$, where they are at least $1$, and $W_e=\min(xx'/a_i,yy'/a_j)$. With $N$ the greatest integer at
most $\log(x/y)$, a function of $c$ with values in $\mathbb Z$, and
$F_n=\min(\exp(n)x'/a_i,y'/a_j)$ we have $yF_N\le W_e\le\exp(1)\,yF_N$. On a class $\{N=n\}$ of
$\pi$-probability $w_n>0$, Jensen's inequality bounds the contribution of $\log y+\log F_n$ by
$w_n\log(s_n/w_n)+w_n\log(t_n/w_n)$, where $s_n=\Ex_\pi[y\ind{N=n}]$ and
$t_n=\Ex_\pi[F_n\ind{N=n}]\le\Ex_{\pi_D}F_n$. Since $\sum_ns_n\Ex_{\pi_D}F_n=\Ex_\nu[yF_N]\le\Ex_\nu W_e$
and $\sum_nw_n\log(s_nt_n/w_n^2)=\sum_nw_n\log(s_nt_n/w_n)+H_\pi(N)$, Jensen's inequality under
the weights $w_n$ gives
\[
\Ex_\pi\log W_e\le1+H_\pi(N)+\log\Ex_\nu W_e .
\]
An integer variable $N$ with $\Ex\abs N=v_0$ has $H(N)\le1+\log2+\log(1+v_0)$: for $v_0=0$ it is
constant; otherwise Gibbs' inequality against the weights $r^{\abs n}$, $r=v_0/(1+v_0)$, of sum
$1+2v_0$ gives $H(N)\le v_0\log(1+1/v_0)+\log(1+2v_0)$, and $v_0\log(1+1/v_0)\le1$. Here $\abs N\le1+\log x+\log y$, and
$\Ex_\pi\log x\le\log\Ex_\pi x\le\log a_i$ because $\sum_c\gamma^*_i(c)=m_i$; likewise
$\Ex_\pi\log y\le\log a_j$. As $1\le a_i,a_j\le a(e)$,
$\log(2+\log a_i+\log a_j)\le\log2+\log(1+\log a(e))$, and $2+2\log2\le4$ gives the second bound.

Step 3 (overlap). For fixed letters $c,d$ let $i_0$ maximize $U_i$. Every $e\in\mathcal E$ has an
endpoint $i\ne i_0$ with $\min(U_{e_1},U_{e_2})\le U_i$, and $R_*\le U_{i_0}+\sum_{e\in\mathcal E}B_e$.
Charging each cell to that endpoint, cells of total mass at most $\delta$ reach each vertex; summing
over $c,d$ gives $\sum_eP(e)O_e\le\delta S_*$, where $O_e>0$ by a positive atom at $e$. The tangent
inequality $\log(O_e/P(e))\le\log(\delta/P(e))+O_e/\delta-1$, multiplied by $P(e)$ and summed, gives
$\sum_eP(e)\log(O_e/P(e))\le\beta+S_*-\alpha$; this holds also when $\mathcal E$ is empty.

Step 4. Multiplying the edge bound by $P(e)$, summing, and adding the two previous steps, $S_*$ cancels and
$\Delta\le10\alpha-S_*+\beta+S_*-\alpha+\sum_eP(e)\min(\cdots)$, which is (a). For (b), apply
(a) with $\delta=ud_0$ and $a(e)=2d_0/P(e)$, admissible as $m_i\le d_0+ud_0\le2d_0$. Bound the minimum
by its second entry and use $\log t\le\log\lambda+t/\lambda-1$ with $t=1+\log a(e)\ge1$ (as
$P(e)\le ud_0\le2d_0$),
$\log a(e)=\log2+\log(d_0/P(e))$ and $1+\log2\le2$: the minimum is at most
$3+\log\lambda+2/\lambda+\log(d_0/P(e))/\lambda$. With $\log(ud_0/P(e))=\log u+\log(d_0/P(e))$ the sum
over $\mathcal E$ is the bound of (b).
\end{proof}

The same steps give a bound by degrees. Let $P$ be a law on $A\times A$ with $P(i,i)>0$ for every $i$, let $q\ge1$ be a natural number
with $\abs{\mathcal E_i}\le q$ for every $i$, and let $a$ be as in \cref{prop:incidence}(a). Then every
extension of $P$ satisfies
\[
\Delta\le\alpha(9+\log q)+\sum_{e\in\mathcal E}P(e)\min\bigl(I_e(C;D),4+\log(1+\log a(e))\bigr).
\]
Indeed, in Step 3 at most $q$ cells reach each vertex, so $\sum_eO_e\le qS_*$, and $S_*\ge0$ as
$R_*\le U_{i_0}+\sum_eB_e$. If $\mathcal E$ is empty, Step 3 reads $0\le S_*$; otherwise
$\alpha>0$, and concavity of $\log$ under the weights $P(e)/\alpha$ with $\log t\le t-1$ gives
$\sum_eP(e)\log(O_e/P(e))\le\alpha\log q+S_*-\alpha$, which replaces $\beta$ by $\alpha\log q$ in Step 4.

\subsection{How large must both records be?}\label{sec:caps}

This section bounds the deficit of one copy of $\Pe$ under caps on the sizes of the records.

\begin{definition}\label{def:caps}
For real $\eps$ the \emph{odds} are $a=(1-\eps)/(2\eps)$, and $\eps$ satisfies the \emph{odds
hypothesis} if $0<\eps<1$ and $a\ge16$. A \emph{cap} is an element $k$ of $\N_{\ge1}\cup\{\infty\}$,
\emph{admissible} if $k\in\N_{\ge2}\cup\{\infty\}$, and $n\in\N$ is \emph{within} $k$ if $n\le k$.
For real $u$ put $k\sqcap u=\min(k,u)$, so that $\infty\sqcap u=u$. For caps $h,k$, $V(h,k)$ is the
supremum of $\Delta$ over the extensions of $\Pe$ with $\sz C$ within $h$ and $\sz D$ within $k$.
For real $\theta$, $k\in\N$ is a \emph{retaining cap} for $\theta$ if $k\ge2$ and
$\theta V_1\le V(k,k)$.
\end{definition}

\begin{theorem}\label{thm:alphabet}
For an extension of $\Pe$ write $J_0=I_{(0,0)}(C;D)$.
\begin{enumerate}[label=(\alph*)]
\item If $0<\eps<1$, then $V(\infty,\infty)=V_1$, for every $0<\theta<1$ there is a least retaining
cap for $\theta$, and for every $k\ge2$ with $e^{24}k<L$, $V(k,\infty)<V_1$ and $V(\infty,k)<V_1$.
For every $k\ge2$, eventually $V(k,\infty)<V_1$ and $V(\infty,k)<V_1$.
\item If $0<\eps<1$, every extension of $\Pe$ satisfies $\Delta/\eps\le9+J_0$ and
$\Delta/\eps\le13+\log(1+L)$.
\item Let $\eps$ satisfy the odds hypothesis. For all admissible caps $h,k$,
$-14\le V(h,k)/\eps-\log\bigl(h\sqcap(k\sqcap\log a)\bigr)\le14$, and
$\abs{V_1/\eps-\log L}\le15$. For every real $B$, every extension of $\Pe$ with
$V_1-B\eps\le\Delta$ satisfies
\[
\log L-24-B\le J_0\le\log\min(\sz C,\sz D),\qquad e^{-24-B}L\le\min(\sz C,\sz D).
\]
Some extension of $\Pe$ has $\sz C\le\log a$, $\sz D\le\log a$ and $V_1-28\eps\le\Delta$.
\item If $0<\theta<1$, $\eps$ satisfies the odds hypothesis and $4e^{29}\le L^{1-\theta}$, then there
is a least retaining cap $k$ for $\theta$, and $e^{-24}L^\theta\le k\le\ce{e^{29}L^\theta}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Step 1 (the rare cell). Let $0<\eps<1$ and take an extension of $\Pe$. Replacing $Y$ by
$1-Y$ preserves $\Delta$ and turns $\Pe$ into $Q(x,y)=\Pe(x,1-y)$, with diagonal masses $(1-\eps)/2$
and one positive off-diagonal cell $e=(0,1)$, of mass $\eps$, where $I_e(C;D)=J_0$. Incident masses
are at most $1$, so $a_e=1/\eps$ has $a_eQ(e)\ge\max(m_0,m_1)$, and the bound by degrees after
\cref{prop:incidence}, with $q=1$, gives
\[
\Delta\le9\eps+\eps\min\{J_0,\,4+\log(1+L)\},
\]
which is (b). Since $T\le b$ and $r_1=T$, also $\Delta\le M-T=V_1$. Under $\mu(\cdot\mid Z=(0,0))$
the records take only values of positive $\mu$-weight, so
$J_0\le\min\{H(C\mid Z=00),H(D\mid Z=00)\}\le\log\min(\sz C,\sz D)$, the conditional entropies taken
under this law.

Step 2 (geometric records). If $k\ge2$ and $256^k\le a$, some extension of $\Pe$
has $\sz C,\sz D\le k+2$ and $\Delta\ge\eps(\log k-11)$. Put $S^z(c)=\Pr(Z=z,S=c)$ for a map $S$,
$l(x,y)=\varphi(x)+\varphi(y)-\varphi(x+y)$, $l(x,y,w)=\varphi(x)+\varphi(y)+\varphi(w)-\varphi(x+y+w)$,
$O(p,q)=\sum_cl(p(c),q(c))$ and $O(p,q,s)=\sum_cl(p(c),q(c),s(c))$, and write $R_1=C$, $R_2=D$. If the
cell $(1,1)$ is null, then $X=0$ exactly on the cells $00,01$ and $Y=0$ exactly on $00,10$, and
grouping the atoms by cell gives $I(X;Y\mid S)=O(S^{00},S^{01},S^{10})-O(S^{00},S^{01})-O(S^{00},S^{10})$
for every record $S$, the constant one included, and
$H(S)=\sum_z\sum_c\varphi(S^z(c))-O(S^{00},S^{01},S^{10})$ for $S\in\{C,D,(C,D)\}$; as
$\sum_c\varphi(\pi_zp(c))=\pi_zH(p)+\varphi(\pi_z)$ for a law $p$, with $\pi_z$ the mass of $z$ and
$I_z=I_z(C;D)$ this yields
\begin{multline*}
\Delta=\sum_{i=1,2}\bigl(O(R_i^{00},R_i^{01})+O(R_i^{00},R_i^{10})\bigr)-l(\pi_{00},\pi_{01})
-l(\pi_{00},\pi_{10})\\
-O\bigl((C,D)^{00},(C,D)^{01},(C,D)^{10}\bigr)-\textstyle\sum_z\pi_zI_z.
\end{multline*}
Records take values in $\nset{k+2}$, and we write $\star_s=k+s$. Let $f_i=256^i/a$ and $g_i=1/(k256^i)$
for $i\in\nset k$; geometric summation gives $\sum_if_i,\sum_ig_i\le1$, and $f^s$, $g^s$
denote the laws extending $f$, $g$ by the missing mass on $\star_s$ and $0$ on $\star_{1-s}$. On the
cell $00$ (mass $\eps$) let $C=D$ be uniform on $\nset k$; on $01$ (mass $\eps a=(1-\eps)/2$) let
$C,D$ be independent with laws $f^1,g^1$; on $10$ (mass $\eps a$) independent with laws $g^0,f^0$.
The law of $Z$ is $\Pe$ and $\sum_z\pi_zI_z=\eps\log k$. By
$l(x,y)\le x(1+\log((x+y)/x))$ and $\eps+\eps a\le2\eps a$, $l(\eps,\eps a)\le\eps(\log a+2)$.

For the overlaps, $C^{00}$ vanishes off $\nset k$. At $i\in\nset k$ put $x=\eps/k$; the masses
$y=\eps af_i=\eps256^i$ and $w=\eps ag_i$ of $C^{01}$ and $C^{10}$ satisfy $yw=akx^2$, so
$l(x,y)\ge x\log(y/x)$ gives $l(x,y)+l(x,w)\ge x\log(ak)$. Summing over $i$, and likewise for $D$
with $f,g$ exchanged, the four overlaps total at least $2\eps(\log a+\log k)$. For the joint term, a
pair involving $\star_s$ carries weight on at most one cell, and $l$ vanishes there. An ordinary pair
$(i,j)$ has weights $x\ind{i=j}$, $\eps af_ig_j=x\,256^i/256^j$ and $\eps ag_if_j=x\,256^j/256^i$ on the
cells $00,01,10$. For $i=j$ the loss is $3x\log3\le6x$. For $i\ne j$ put $t=16^{\abs{i-j}}$; the loss
is $l(x/t^2,xt^2)\le(x/t^2)(1+\log2+4\log t)\le5x/t$ by $\log t\le t-1$. So each pair costs at most
$6x\cdot16^{-\abs{i-j}}$, and $\sum_{n\in\mathbb Z}16^{-\abs n}\le17/15$ bounds the joint term by
$k\cdot6\cdot\frac{17}{15}x\le7\eps$. Altogether
$\Delta\ge2\eps(\log a+\log k)-2\eps(\log a+2)-7\eps-\eps\log k=\eps(\log k-11)$.

Step 3 (real sizes). Let $\eps$ satisfy the odds hypothesis and $2\le x\le\log a$. If
$x\le12$, the records $C=X$ and constant $D$ have sizes at most $2$ and $\Delta=0>\eps(\log x-14)$.
If $x>12$, then $k=\fl{x/6}$ satisfies $k\ge2$, $k+2\le x\le12k$ and $k\log256\le x\le\log a$, so
Step 2 gives sizes at most $x$ and $\Delta/\eps\ge\log k-11\ge\log x-14$, as $\log12\le3$.

Step 4 (assembly). Let $0<\eps<1$. The records $C=X$ and constant $D$ give $\Delta=0$ and have
sizes at most $2$, so for admissible caps the set defining $V(h,k)$ is nonempty, and it is bounded
above by $V_1$ (Step 1). Taking the supremum of $M-b$ over all extensions gives
$V(\infty,\infty)=M-T=V_1$. If $V_1=0$, the cap $2$ retains every $0<\theta<1$; otherwise
$\theta V_1<V(\infty,\infty)$ gives an extension with $\Delta>\theta V_1$, and the maximum of $2$ and
its two sizes is a retaining cap; by well-ordering a least retaining cap exists.

Now let $\eps$ satisfy the odds hypothesis. Then $1/\eps=2a+1$, hence $2\le\log a\le L\le2\log a$ and
$1+L\le2\log a$. In (c), Step 3 at $x=h\sqcap(k\sqcap\log a)$ gives the lower bound, and Step 1 bounds
$\Delta/\eps$ by $9+\log n$ for each finite cap $n$ and by $13+\log(1+L)\le14+\log\log a$. For
$h=k=\infty$, with $\log L-1\le\log\log a\le\log L$, this gives the error $15$; $x=\log a$ gives the
witness within $28\eps$; and $\Delta/\eps\ge\log L-15-B$ with $\Delta/\eps\le9+J_0$ gives the
necessity after exponentiating. In (d), $x=e^{29}L^\theta$ has $x\ge2$ and $4x\le L$, so
$2\le\ce x<2x\le\log a$ and (c) gives $V(\ce x,\ce x)/\eps\ge\log x-14=\theta\log L+15\ge
\theta V_1/\eps$, so $\ce x$ retains $\theta$; every retaining cap $k$ has
$9+\log k\ge\theta(\log L-15)$, so $\log k\ge\theta\log L-24$.

Finally, in (a) let $k\ge2$ and $e^{24}k<L$. Then $L\le1/\eps-1$ gives $1/\eps>33$, so $a\ge16$, and
$9+\log k<\log L-15\le V_1/\eps$ by (c), so $V(k,\infty),V(\infty,k)\le\eps(9+\log k)<V_1$. For fixed
$k$, eventually $0<\eps<1$ and $L>e^{24}k$.
\end{proof}

\begin{corollary}\label{cor:cap-exponent}
For $0<\theta<1$ let $k_\theta(\eps)$ be the least retaining cap for $\theta$, or $0$ if none exists.
Then $\log k_\theta(\eps)/\log L\to\theta$. For every $k\in\N_{\ge1}$, eventually $V(k,\infty)<V_1$ and
$V(\infty,k)<V_1$.
\end{corollary}

\begin{proof}
If $\eps$ satisfies the odds hypothesis, $4e^{29}\le L^{1-\theta}$ and $L>1$, then
\cref{thm:alphabet}(d) and $\ce x\le2x$ for $x\ge1$ give
$\theta-24/\log L\le\log k_\theta(\eps)/\log L\le\theta+(29+\log2)/\log L$; the hypotheses hold
eventually, which gives the limit. For $k\ge2$ the second assertion is \cref{thm:alphabet}(a), and
$V(1,\infty)\le V(2,\infty)$, $V(\infty,1)\le V(\infty,2)$ since extensions within the cap $1$ are within
the cap $2$.
\end{proof}

\section{Directed construction and block profile}\label{sec:construction}

\subsection{A directed flip and two private flags}\label{sec:lists}

After the second word of a positive-mass cell of $\Pe^m$ with exactly one erasure $i$ ($x_i=y_i=0$) is complemented, the
two words differ exactly at $i$, where the first is $0$. Records that see lists of candidate positions
recover this bit by a parity (\cref{lem:lists,lem:restriction}); private flags move the charge for the
event to the cells with two or more erasures (\cref{prop:flags}).

\begin{definition}\label{def:lists}
Let $m\in\N$. A \emph{position-list system} consists of a finite set $\Omega$, a law $\mu$ on
$\Omega$, maps $S\colon\Omega\to\nset m$ and $A',B'\colon\Omega\to\N$, and maps $a\mapsto\mathcal L_a$,
$a\mapsto\mathcal R_a$ from $\N$ to the subsets of $\nset m$, such that $\mu_S(i)=1/m$ for every
$i\in\nset m$ and $\mathcal L_{A'(\omega)}\cap\mathcal R_{B'(\omega)}=\{S(\omega)\}$ whenever
$\mu(\omega)>0$. Its value is $F=\log m-I(S;A')-I(S;B')-I(A';B')$ under $\mu$. A \emph{word} is an
element $u$ of $\{0,1\}^{\nset m}$, and $u^{(i)}$ is $u$ with the bit $i$ complemented. The \emph{record
data} of a word $u$, a label $a\in\N$ and a set $s\subseteq\nset m$ is the triple consisting of $a$,
the word that is $0$ on $s$ and equal to $u$ off $s$, and the number of $i\in s$ with $u_i=1$ taken
modulo $2$. On $\Omega\times\{0,1\}^{\nset m}$ the \emph{ordinary weight} is
$\nu_0(\omega,u)=\mu(\omega)2^{-m}$ and the \emph{directed weight} is
$\nu_1(\omega,u)=2\mu(\omega)2^{-m}$ if $u_{S(\omega)}=0$ and $\nu_1(\omega,u)=0$ otherwise. With
$U=u$, $V=u^{(S(\omega))}$, $C$ the record data of $(u,A'(\omega),\mathcal L_{A'(\omega)})$ and $D$
that of $(u,B'(\omega),\mathcal R_{B'(\omega)})$, the \emph{ordinary} and \emph{directed deficits} are
$\Delta_j=I(U;V)-I(U;V\mid C)-I(U;V\mid D)-I(C;D)$ under $\nu_j$, $j=0,1$. For real $\eps$, $Q_m$ is
$\Pe^m$ conditioned on the cells $(x,y)$ with at most one $i$ such that $x_i=y_i=0$, and
$p=m\eps(1-\eps)^{(m-1)_+}$ (so $p=0$ at $m=0$), $\rho=m/(2a+m)$ with $a=(1-\eps)/(2\eps)$ as in \cref{def:caps}.
\end{definition}

\begin{lemma}\label{lem:lists}
Let $m\ge1$.
\begin{enumerate}[label=(\alph*)]
\item For all $s,b_0\in\N$ with $s,b_0\ge1$ and $m\le b_0^s$ there is a position-list system with
$F\ge\log m-\bigl(s\log b_0-\log m+3\log(sb_0^2+1)+4s\log2\bigr)$.
\item There is a position-list system with $F\ge\log m-\bigl(17+14\sqrt{\log(2m)}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Embed $\nset m$ injectively in $\nset{b_0}^s\subseteq\mathbb Z^s$, $i\mapsto z_i$; of the at
most $s(b_0-1)^2+1$ squared norms, one layer $\Lambda=\{r\in\nset{b_0}^s:\nrm r^2=q\}$ has
$\sz\Lambda\ge b_0^s/(sb_0^2+1)$. Take $(S,r)$ uniform on $\nset m\times\Lambda$, $A',B'$ injective
codes of $z_S+r$, $z_S-r$, and as lists of a code $n$ the $c$ such that $z_c+r'$, respectively
$z_c-r'$, has code $n$ for some $r'\in\Lambda$; the lists of codes that do not occur are empty. A common position $c$ gives $d=z_S-z_c$ with $d+r,r-d\in\Lambda$, and
$\nrm{d+r}^2+\nrm{r-d}^2=2\nrm r^2+2\nrm d^2$ forces $d=0$. The pairs $(S,A')$, $(S,B')$, $(A',B')$
determine $(S,r)$ and $H(A'),H(B')\le s\log(2b_0)$, so $F=2\log m+3\log\sz\Lambda-2H(A')-2H(B')$ gives
(a). (b) With $t=\sqrt{\log(2m)}$, $s=\ce t$ and $b_0=\ce{m^{1/s}}$ one has $m\le b_0^s$, $s<t+1$, $\log s\le t$
and $\log b_0\le\log2+\log m/s\le\log2+t$, and (a) with $\log(sb_0^2+1)\le\log2+\log s+2\log b_0$ gives
$F\ge\log m-14\log2-(9+5\log2)t\ge\log m-17-14t$.
\end{proof}

\begin{lemma}\label{lem:restriction}
\begin{enumerate}[label=(\alph*)]
\item Let $m\ge1$. For every position-list system, $\nu_0$ and $\nu_1$ are laws, $\Delta_0=F$ and
$\Delta_1\ge F-4\log2$.
\item Let $P$ be a law on $A\times B$, $s$ a property of cells with $\beta=\Pr_P(s)>0$, and let an
extension of $P(\cdot\mid s)$ have deficit $\Delta'$. Then some extension of $P$ has deficit at
least $\beta\Delta'-2h(\beta)$, and $\beta\Delta'-2h(\beta)\le M(P)-T(P)$.
\item Let $m\ge1$, fix a position-list system and let $0<\eps<1$. Then $p(F-4\log2)-2h(p)\le mV_m$, and
some extension of $\Pe^m$ has deficit at least $p(F-4\log2)-2h(p)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Step (a). Both weights are laws, as $2^{m-1}$ of the $2^m$ words have a prescribed bit $0$.
Put $B=m\log2$, $R_1=C$, $R_2=D$, and let $A_R$ be the label of $R$ ($A_{R_1}=A'$, $A_{R_2}=B'$).
Under either weight
\[
\Delta=H(U)+H(V)-H(U,V)+H(C,D)+\sum_{i=1,2}\bigl[H(U,V,R_i)-H(U,R_i)-H(V,R_i)\bigr].
\]
On positive atoms the following pairs determine each other: $(U,V)$ and $(S,U)$; $(U,R)$ and
$(A_R,U)$; $(V,R)$ and $(V,A_R)$, as $S$ lies in the list, where the flip changes the parity and keeps
the outside bits; $(U,V,R)$ and $((S,A_R),U)$; $(C,D)$ and $((A',B'),U)$, as the outside bits give every
bit but the bit $S$, which a parity supplies. For a map $G$ of $\omega$, $H(G,U)=H_\mu(G)+B$ under
$\nu_0$, and $H(G,U)=H_\mu(G)+B-\log2$ under $\nu_1$ if $G$ determines $S$ on positive atoms, as $S$,
$(S,A_R)$ and $(A',B')$ do. Under $\nu_0$, conditional on $\omega$, the map $u\mapsto u^{(S(\omega))}$
is a permutation of the uniform cube, so $H(U)=H(V)=B$, $H(V,A_R)=H(A_R)+B$, and the expansion
equals $H(A',B')-\log m+\sum_{i=1,2}[H(S,A_{R_i})-2H(A_{R_i})]=F$; this
identity is stated for palette parity laws in \cite[Proposition~2.7]{LiPalette26}. Under $\nu_1$,
$H(S,V)=H(S,U)=\log m+B-\log2$ gives $H(U),H(V)\ge B-\log2$, and $H(U,A_R),H(V,A_R)\le H(A_R)+B$; against
$\nu_0$ the terms $H(U)$, $H(V)$, $H(C,D)$, $H(U,V,C)$ and $H(U,V,D)$ lose at most $\log2$ each and $-H(U,V)$ gains
$\log2$, so $\Delta_1\ge F-4\log2$.

(b) If $\beta=1$, then $P(\cdot\mid s)=P$, $h(1)=0$, and the given extension of $P$ gives the bound.
Otherwise both conditional weights below are laws. Weight the atoms of the given extension by $\beta$
times its law and each cell $z$ outside $s$ by
$P(z)$; on the first part keep $X,Y$ and tag both records with $0$, on the second let $C$ be $X$ and $D$
constant, both tagged with $1$. This extension of $P$ has sum $\beta b'+(1-\beta)I'+h(\beta)$, with $b'$
the given sum and $I'$ the information of $P(\cdot\mid\neg s)$, and conditioning
both marginal entropies on the tag, a function of the cell, gives
$M(P)\ge\beta M(P(\cdot\mid s))+(1-\beta)I'-h(\beta)$. So its deficit is at least
$\beta\Delta'-2h(\beta)$, and $T(P)$ is at most its sum.
(c) Weight $(\omega,u)$ by $p\nu_1$, with $X=u$, $Y$ equal to $u$ at $S$ and opposite elsewhere, and
the record data of $(u,A',\mathcal L_{A'})$ and $(u,B',\mathcal R_{B'})$ tagged with $0$, and the other
cells as in (b). The cell $(u,Y)$ has its only erasure at $S$ and weight
$p\,m^{-1}2^{1-m}=\Pe^m(u,Y)$, so the law of $(X,Y)$ is $\Pe^m$; the accounting of (b) with $\beta=p$
and $Y$ the complement of $V$ gives deficit at least $p\Delta_1-2h(p)\ge p(F-4\log2)-2h(p)$ by (a); with
$mV_m=M(\Pe^m)-T(\Pe^m)$ and $T\le b$ this gives the inequality for $mV_m$.
\end{proof}

The tag in (c) costs $2h(p)$. In the extension of $Q_m$ below each record decides by its own coin whether it
sees its list or the whole word, and the entropy of the coins is recovered up to $\rho$.

\begin{proposition}\label{prop:flags}
Let $m\ge1$, fix a position-list system and let $0<\eps<1$. Some extension of $Q_m$ has deficit at
least $\rho\bigl(F-(1+4\log2)\bigr)$.
\end{proposition}

\begin{proof}
Here $0<\rho<1$; put $t=\sqrt\rho$, $h_t=h(t)$, $B=m\log2$. Draw independent flags $f_1,f_2$ equal
to $1$ with probability $t$, and then $(\omega,u)$ as in the table. Let $U=u$. The record $C$ is
$(A'+1,\text{the word }0\text{ on }\mathcal L_{A'}\text{ and }u\text{ off it})$ if $f_1=1$ and $(0,u)$ if
$f_1=0$, coded in $\N$; $D$ is formed in the same way from $f_2$, $B'$ and $\mathcal R$. The extension
has $X=U$ and $Y$ the complement of $V$. In each branch the record $R$ and the pair $(C,D)$ recover,
together with $U$, the following, where $A_R$ is as in Step (a) of the proof of \cref{lem:restriction}.
\begin{center}\small
\begin{tabular}{lllll}
branch & probability & $(\omega,u)$, $V$ & $R$ with flag $1$, beyond $U$ & $(C,D)$ beyond $U$\\
\hline
$f_1=f_2=1$ & $t^2$ & by $\nu_1$, $V=u^{(S)}$ & $A_R$, and $(U,V)$ gives $S$ & $A',B'$, hence $S$\\
one flag $1$ & $2t(1-t)$ & by $\nu_0$, $V=u$ & $A_R$ & the label of that record\\
$f_1=f_2=0$ & $(1-t)^2$ & by $\nu_0$, $V=u$ & no record has flag $1$ & nothing\\
\end{tabular}
\end{center}
A record with flag $0$ recovers nothing beyond $U$. In the first row $R$ is a function of $(A_R,U)$
and of $(A_R,V)$, since $S$ lies in the list, where the flip changes the parity and keeps the outside
bits; the pair $(C,D)$ gives all of $U$ but the bit $S$, which is $0$.

Law. With $\varpi=(1-\eps)^m+p$ one has $\varpi\rho=p$ and $\varpi(1-\rho)=(1-\eps)^m$. The
branch $f_1=f_2=1$ yields each cell with exactly one erasure with mass $\rho\Pe^m/p=\Pe^m/\varpi$, as in
\cref{lem:restriction}(c); the others yield $(u,\bar u)$, $\bar u$ the complement of $u$, with mass
$(1-\rho)2^{-m}$, and $\Pe^m(u,\bar u)=((1-\eps)/2)^m$, while other cells without erasure are null. So
$\varpi$ times the law of $(X,Y)$ is $\Pe^m$ restricted to at most one erasure; summing shows that
$\varpi$ is the mass of this event, and the law is $Q_m$. Complementing $Y$ is a bijection, so the
deficit is the expansion of Step (a) of the proof of \cref{lem:restriction} for $U,V,C,D$. A mixture with a visible branch has entropy $h$
of the branch weights plus the mean entropy, and at least the mean entropy in any case.

Entropies. The flags of $R$ and, when it is $1$, of the other record are visible in $(U,V,R)$, as
$U\ne V$ exactly in the first row; both flags are visible in $(C,D)$. With the values of that Step (a) the
table gives:
(i) $H(U)+H(V)\ge2(B-t^2\log2)$;
(ii) $H(U,V)=h(t^2)+B+t^2(\log m-\log2)$;
(iii) $H(U,R),H(V,R)\le B+h_t+tH(A_R)$;
(iv) $H(U,V,R)=h_t+th_t+B+t(1-t)H(A_R)+t^2(H(S,A_R)-\log2)$;
(v) $H(C,D)=2h_t+B+t(1-t)(H(A')+H(B'))+t^2(H(A',B')-\log2)$.

Sum. Insert (i)--(v) in the expansion. The multiples of $B$ cancel, the terms in $H(A_R)$ add to
$-2t^2H(A_R)$, the remaining entropies of $\mu$ give $t^2F$, the terms in $\log2$ give $-4t^2\log2$, and
the flag entropies give $2th_t-h(t^2)$. Thus $\Delta\ge t^2F-4t^2\log2+2th_t-h(t^2)$. Finally
$h(x)\le x\log(1/x)+x$ for $x<1$, since $-(1-x)\log(1-x)\le x$; at $x=t^2$ this gives
$h(t^2)-t^2\le-2t^2\log t\le2th_t$, and $\Delta\ge t^2(F-1-4\log2)=\rho(F-(1+4\log2))$.
\end{proof}

\subsection{From one erasure to all block lengths}\label{sec:profile}

This section proves \cref{thm:profile} and \cref{thm:counterexample}(a), (b), and
collects in \cref{lem:lengths,cor:least-length} the consequences for fixed, bounded, varying and least
lengths. On a short block \cref{prop:incidence}
bounds $V_m$ from above and the two private flags of \cref{prop:flags} bound it from below; the
flags leave their entropy charge only on the event of two or more erasures, of mass at most
$(m\eps)^2$. One short block then serves all longer lengths by concatenation.

\begin{proof}[Proof of \cref{thm:counterexample}(a), (b)]
Let $n=2^{400}$, $\eps=1/(400n)$; then $L\le409\log2$, $1+L<285<e^7$, and the bound
$\Delta\le\eps(13+\log(1+L))$ of \cref{thm:alphabet}(b) gives $V_1<20\eps$. \Cref{lem:lists} with $s=20$,
$b_0=2^{20}$ gives $F\ge185\log2$, as $20\cdot2^{40}+1\le2^{45}$. For $p=n\eps(1-\eps)^{n-1}$
Bernoulli's inequality gives $399/160000\le p\le1/400$, so $h(p)\le p\log(1/p)+p\le p(9\log2+1)$, and
\cref{lem:restriction} gives $nV_n\ge p(F-4\log2)-2h(p)\ge p(163\log2-2)>\frac14=100n\eps$. Hence
$V_n>100\eps>V_1$, that is, $T(\Pe^n)<nT(\Pe)$. If $T((\Pe^{2^j})^2)\ge2T(\Pe^{2^j})$ for all $j<400$, then, as
$(\Pe^{2^j})^2$ is $\Pe^{2^{j+1}}$ up to relabelling, $T(\Pe^{2^j})\ge2^jT(\Pe)$ by induction, false
at $j=400$. For $0<\eps<1$ with $L\ge10000$ take $m=\fl{1/(400\eps)}$: then $1/800\le m\eps\le1/400$,
$\log m\ge L-7$, $\log(2m)\le L$, and $p=m\eps(1-\eps)^{m-1}$ has $p\ge\frac{399}{400}m\eps$ and
$\log(1/p)<7$. \Cref{lem:lists} gives $F\ge\log m-17-14\sqrt{\log(2m)}\ge L-24-14\sqrt L$, and
\cref{lem:restriction} with $h(p)\le p\log(1/p)+p<8p$ and $4\log2\le3$ gives
$mV_m\ge p(L-14\sqrt L-43)$. As $\sqrt L\ge100$ and
$\log(1+L)\le2\sqrt L$, $V_m\ge\frac{399}{400}\eps(L-14\sqrt L-43)>\eps(13+2\sqrt L)\ge V_1$, so
$\Tinf\le r_m<T$.
\end{proof}

\begin{proof}[Proof of \cref{thm:profile}]
Throughout $0<\eps<1$, $P=\Pe$ and $r=m\eps$.

We begin with the chain and concatenation. The extension with $C=X$ and $D$ constant has $\Delta=0$, so
$V_1\ge0$. For $m,k\ge1$ write $m=t+\fl{m/k}k$ with $t<k$. As $P^{s+u}$ is $P^s\otimes P^u$ after
relabelling, \cref{prop:products}(a) gives $T(P^m)\le T(P^t)+\fl{m/k}T(P^k)$ and, with $T(P^0)=0$,
$T(P^t)\le tT(P)\le tM$; rearranging, $\fl{m/k}kV_k\le mV_m$, and $k=1$ gives $V_1\le V_m$. Next
$V_m\le\Vinf$ as $\Tinf\le r_m$, and $\Vinf\le E$ as $M\le E+\Tinf$ (\cref{prop:products}(b)). The
record $W=X$ has $\Acost(W)=H(X\mid Y)$, so $E\le H(X\mid Y)$. On the support of $P$ the indicator
$\chi$ of $X=Y$ is that of the cell $00$, and $(\chi,Y)$ determines $X$; hence
$H(X\mid Y)=H(\chi,Y)-H(Y)\le H(\chi)=h(\eps)\le\eps\log(1/\eps)+\eps=\eps(L+1)$, the last step by
$-(1-\eps)\log(1-\eps)\le\eps$.

Short blocks, upper bound. Let $L\ge64$, $m\ge1$ and $r\le L^{-2}$, so $r\le1/4096$ and
$rL\le1/64$. Complementing the second bit turns $P^m$ into $Q=P'^m$ with $P'(0,0)=P'(1,1)=(1-\eps)/2$,
$P'(0,1)=\eps$, $P'(1,0)=0$, and leaves $M$ and $T$ unchanged. All diagonal entries of $Q$ equal
$d_0=((1-\eps)/2)^m$. Every row and column of $P'$ has mass at most $(1+\eps)/2$, and
$\frac{1+\eps}2(1-4\eps)\le\frac{1-\eps}2$ with $(1-4\eps)^m\ge1-4r$ gives
$((1+\eps)/2)^m\le(1+8r)d_0$; as each row and column of $Q$ contains $d_0$, the incident cells of
every word carry mass at most $16rd_0$. The off-diagonal
mass $\alpha=1-(1-\eps)^m$ satisfies $r(1-r)\le\alpha\le r$. For a law with constant diagonal $d$
the off-diagonal sum of $Q(e)\log(d/Q(e))$ equals $\log d+H(Q)$; for $P'$ this is $\eps\log a$, so for
$Q$ it is $S=m(\log\frac{1-\eps}2+H(P'))=r\log a$, and $\log a\le L$. The equal-diagonal estimate \cref{prop:incidence}(b) with
$u=16r$ and the parameter $L$ gives, for every extension of $Q$,
\[
\Delta\le\alpha\bigl(12+\log16+\log m-L+\log L+2/L\bigr)+S+S/L .
\]
Using $\alpha\le r$ on the nonnegative terms, $\alpha L\ge rL-r^2L\ge rL-r/64$, $\log16\le14/5$,
$2/L\le1/32$, $S\le rL$ and $S/L\le r$, the right side is at most $r(\log m+\log L+16)$. As
$M(P^m)=mM$, this is $V_m/\eps\le\log m+\log L+16$.

Short blocks, lower bounds. In the same range, $\log L-15\le V_1/\eps\le V_m/\eps$ by
\cref{thm:alphabet}(c), since $L\ge64$ gives $a\ge16$. For the second lower bound take
$p$ and $\rho$ of \cref{def:lists} and let $\varpi=(1-\eps)^m+p$ be the mass of the words with at most
one erasure, so that $\varpi\rho=p$. Take the system of \cref{lem:lists} with
$F\ge\log m-17-14\sqrt{\log(2m)}$. \Cref{prop:flags} gives an extension of the
law conditioned on at most one erasure with $\Delta\ge\rho(F-1-4\log2)$, and the restriction bound
of \cref{lem:restriction} transfers it to the whole power:
\[
mM-T(P^m)\ge p(F-1-4\log2)-2h(\varpi).
\]
Bernoulli's inequality gives $r(1-r)\le p\le r$ and $(1-\eps)^m\ge1-r$, hence
$\beta=1-\varpi\le r^2$. If $\beta=0$, then $h(\beta)=0$. If $\beta>0$, applying $\log x\le x-1$ to
$x=\eps^2/\beta$ in $h(\beta)\le\beta\log(1/\beta)+\beta=\beta\log(\eps^2/\beta)+2\beta L+\beta$ gives
$h(\beta)\le\eps^2+2\beta L\le3r^2L$; and $h(\varpi)=h(\beta)$. Now $\log m\le L$, $\log2\le1$ and $rL\le1/64$
give $p\log m\ge r\log m-r/64$, $p(18+4\log2+14\sqrt{\log(2m)})\le r(22+14\sqrt{\log(2m)})$ and
$6r^2L\le6r/64$, so
\[
V_m/\eps\ge\log m-30\bigl(1+\sqrt{\log(2m)}\bigr).
\]
Since $\sqrt{\log(2m)}\le\sqrt L+1$ and $\sqrt L\ge8$, this implies $V_m/\eps\ge\log m-40\sqrt L$.

Long blocks. Let $L\ge64$ and $r>L^{-2}$, so $\log m>L-2\log L$. Put $k=\ce{e^{L-8\sqrt L}}$; then
$L-8\sqrt L\le\log k\le L-8\sqrt L+\log2\le L-3\log L$, so $k\eps\le L^{-2}$, $V_k/\eps\ge L-48\sqrt L$,
and $\log m-\log k>\log L$, that is, $kL\le m$. With $q=\fl{m/k}k$ we have $m-k\le q\le m$, and
concatenation gives
\[
mV_m/\eps\ge q(L-48\sqrt L)\ge(m-k)L-48m\sqrt L\ge m(L-1-48\sqrt L)\ge m(L-49\sqrt L).
\]
Together with the short-block bounds, $\log L\le2\sqrt L$, $16\le2\sqrt L$, the upper bound
$V_m/\eps\le\Vinf/\eps\le L+1$ of the chain and $\min(L,\log m)\ge L-2\log L$ for long blocks, this
gives $\abs{V_m/\eps-\min(L,\log m)}\le49\sqrt L$ for every $m\ge1$. At $m=\ce{e^L}$ the minimum is $L$,
so $L-49\sqrt L\le V_m/\eps\le\Vinf/\eps\le E/\eps\le L+1$; this gives the bounds on $\Vinf$, on
$\abs{\Tinf-(M-\eps L)}=\abs{\Vinf-\eps L}$ and on $\abs{E/\eps-L}$. Dividing by $L$ gives
$\abs{V_m/(\eps L)-\min(1,\log m/L)}\le49/\sqrt L$ for each $m\ge1$, hence for the supremum.

Gaps. Since $\max(0,1-\log m/L)=1-\min(L,\log m)/L$,
\[
G_m-\max(0,1-\log m/L)=\bigl((E/\eps-L)-(V_m/\eps-\min(L,\log m))\bigr)/L,
\]
whose absolute value is at most $98\sqrt L/L=98/\sqrt L$. Also $\Ginf\le(1+49\sqrt L)/L\le50/\sqrt L$,
and for $L\ge64$ we have $\eps<1/2$, so $\Ginf>0$ by \cref{prop:stars}(c).

Least length. Let $0<\theta<1$. If $\Vinf>0$, then $\Vinf$ is the least upper bound of the $V_m$
(\cref{prop:products}(b)), so some $m$ retains $\theta$; otherwise $m=1$ retains $\theta$ since
$\theta\Vinf\le0\le V_1$. Hence $\ell=\ell(\eps,\theta)$ is the least retaining length. Let $L\ge64$
and $(1-\theta)\sqrt L\ge50$. As $\ell$ retains $\theta$,
$\theta(L-49\sqrt L)\le V_\ell/\eps\le\log\ell+49\sqrt L$, so $\log\ell\ge\theta L-98\sqrt L$.
Conversely $x=\theta L+50\sqrt L\le L$, and $m'=\ce{e^x}$ has $x\le\log m'\le x+1$, so
$V_{m'}/\eps\ge x-49\sqrt L=\theta L+\sqrt L\ge\theta(L+1)\ge\theta\Vinf/\eps$. Thus $m'$ retains
$\theta$, $\ell\le m'$ and $\log\ell\le\theta L+50\sqrt L+1\le\theta L+98\sqrt L$.
\end{proof}

\begin{lemma}\label{lem:lengths}
\begin{enumerate}[label=(\alph*)]
\item For every $m\ge1$, eventually $\abs{r_m-(M-\eps\log L)}\le\eps(16+\log m)$, and
$V_m/(\eps\log L)\to1$.
\item If $k\ge1$, $\theta>0$, $0<\eps<1$ and $\log k+100<\min(\theta,1)\sqrt L$, then $V_m<\theta\Vinf$
and $\Tinf<r_m$ for every $1\le m\le k$. For every $k\in\N$ and $\theta>0$, eventually $V_m<\theta\Vinf$
and $\Tinf<r_m$ for every $1\le m\le k$.
\item As $\eps\to0$, $\sup_{m\ge1}\abs{V_m/(\eps L)-\min(1,\log m/L)}\to0$, $E/(\eps L)\to1$,
$\Ginf\to0$, $\Vinf/E\to1$, and $G_m\to1$ for every $m\ge1$. If $m\colon\R\to\N$ satisfies $m(\eps)\ge1$
eventually and $\log m(\eps)/L\to\alpha\in\R$, then $V_{m(\eps)}/(\eps L)\to\min(1,\alpha)$ and
$G_{m(\eps)}\to\max(0,1-\alpha)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $L\ge64$ one has $\sqrt L\ge8$ and $\log L\le2\sqrt L$, and $m\eps\le L^{-2}$ is equivalent to
$\log m\le L-2\log L$. As $\eps\to0$, $L\to\infty$, so a quantity $f(\eps)$ with
$\abs{f(\eps)-c}L\le K\sqrt L$ for all small $\eps$ tends to $c$. (a) For small $\eps$ we have $L\ge64$
and $\sqrt L>\log m$, hence $\log m\le L-2\log L$, and \cref{thm:profile}(b) gives
$\log L-15\le V_m/\eps\le\log m+\log L+16$, that is, the first assertion; dividing by $\log L$ gives
$\abs{V_m/(\eps\log L)-1}\le(16+\log m)/\log L\to0$. (b) Here $\sqrt L>100$, so $L\ge64$. For
$1\le m\le k$ the estimate $\abs{V_m/\eps-\min(L,\log m)}\le49\sqrt L$ of \cref{thm:profile}(c) gives
$V_m/\eps\le\log k+49\sqrt L$, while, with $t=\min(\theta,1)$, $tL>(\log k+100)\sqrt L\ge\log k+100\sqrt L$
and $t\Vinf/\eps\ge t(L-49\sqrt L)\ge tL-49\sqrt L$. Hence $V_m<t\Vinf$; as $V_m\ge V_1\ge0$,
$\Vinf>0$, so $V_m<\theta\Vinf$ and $V_m<\Vinf$, the latter being $\Tinf<r_m$. For fixed $k\ge1$ and
$\theta$ the hypothesis holds for all small $\eps$, and for $k=0$ there is no $m$ with $1\le m\le k$. (c) The bounds of \cref{thm:profile}(c) are of the
form above with $K=49$ for the supremum and for $E/(\eps L)$ and $\Vinf/(\eps L)$, which gives the
first two limits and $\Vinf/E\to1$, and with $K=50$ for $\Ginf$. For fixed $m\ge1$, once
$\sqrt L\ge\log m$ the gap bound gives $\abs{G_m-1}L\le98\sqrt L+\log m\le99\sqrt L$. For varying
$m(\eps)$, $\abs{V_{m(\eps)}/(\eps L)-\min(1,\log m(\eps)/L)}\le49/\sqrt L$ and
$\abs{G_{m(\eps)}-\max(0,1-\log m(\eps)/L)}\le98/\sqrt L$ eventually, and $\min(1,\cdot)$ and
$\max(0,1-\cdot)$ are continuous.
\end{proof}

\begin{corollary}\label{cor:least-length}
For every $0<\theta<1$, $\log\ell(\eps,\theta)/L\to\theta$.
\end{corollary}

\begin{proof}
For all small $\eps$ we have $L\ge64$ and $(1-\theta)\sqrt L\ge50$, so \cref{thm:profile}(d) gives
$\abs{\log\ell(\eps,\theta)/L-\theta}L\le98\sqrt L$, and the limit follows as in \cref{lem:lengths}.
\end{proof}

\section{Equality and the support of a minimizing record}\label{sec:support}

We state the equality criterion and prove the facts on minimizing records that its proof in
\cref{sec:rigidity} uses.

\begin{definition}\label{def:components}
Let $P$ be a table on $A\times B$. Cells $z,w$ are \emph{adjacent} if $P(z)>0$, $P(w)>0$ and $z,w$
agree in one coordinate. The \emph{component} of a cell $z$ is the set of cells $w$ with $P(w)>0$
reached from $z$ by a finite, possibly empty, chain of adjacent steps; the \emph{components} of $P$
are those of the cells $z$ with $P(z)>0$. For a component $j$ put $w_j=\Pr_P(Z\in j)$ and
$P_j=P(\cdot\mid Z\in j)$; a property holds \emph{on each component} if every $P_j$ has it. $H(J)$ is
the entropy under $P$ of the map sending a cell to its component. The support is \emph{connected} if
there is exactly one component, and $P$ has a \emph{uniform gap} if for some $\delta>0$,
$n(M(P)-E(P)+\delta)\le b$ for every $n\ge1$ and every extension of $P^n$.
\end{definition}

\needspace{16\baselineskip}
\begin{theorem}\label{thm:equality}
Let $P$ be a law on $A\times B$ and write $M,E,T,\Tinf,r_n$ for their values at $P$.
\begin{enumerate}[label=(\alph*)]
\item $E+T=M$ if and only if $E+\Tinf=M$, and $E+\Tinf=M$ if and only if $T(P_j)=0$ for every
component $j$.
\item If $E+T=M$, then $T=H(J)$, $\Tinf=H(J)$ and $E=M-H(J)$.
\item $P$ has a uniform gap if and only if $M<E+T$; it has one if its support is connected and
$E<M$.
\item For every component $j$,
$M-E+w_j\bigl(\Tinf(P_j)+E(P_j)-M(P_j)\bigr)\le\Tinf$.
\item $E+T=M$ if and only if $T=H(J)$, and if and only if $\Tinf=H(J)$.
\item For every $n\ge1$, $E+r_n=M$ if and only if $E+T=M$.
\item If $E+T=M$, then $T(P^n)=nH(J)$ for every $n\ge1$.
\item $E+T=M$ if and only if every component law has a compact independent covering; if and only if
every component law passes all linear tests; if and only if every component law passes the sharp
array tests; and if and only if every component law has small discrepancy
(\cref{def:covering,def:grids,def:linear-tests}).
\end{enumerate}
\end{theorem}

\begin{proposition}\label{prop:minimum}
Let $P$ be a law on $A\times B$ and $s$ the number of cells $z$ with $P(z)>0$. Some extension of $P$
has $\Acost(W)=E(P)$ and $\sz W\le s$.
\end{proposition}

\begin{proof}
Expanding, $\Acost(W)=2H_P(X,Y)-H_P(X)-H_P(Y)+2H(X,W)+2H(Y,W)-H(W)-3H(X,Y,W)$. If $W=j$ has weight
$w_j>0$ and $Q_j$ is the law of $Z$ given $W=j$, this is
\[
\Acost(W)=2H_P(X,Y)-H_P(X)-H_P(Y)+\sum_jw_j\,g(Q_j),\qquad g(Q)=2H_Q(X)+2H_Q(Y)-3H_Q(X,Y).
\]
For the set $S$ of cells with $P(z)>0$, the points $(Q(z)+g(Q))_{z\in S}$, $Q$ a law vanishing off
$S$, form a compact set, so their convex hull $K\subseteq\R^S$ is compact by Carath\'eodory's
theorem; each extension puts $(P(z)+t)_z$ in $K$, $t$ being its sum $\sum_jw_jg(Q_j)$. The $t$ with
$(P(z)+t)_z\in K$ form a compact set containing $g(P)$; take the least. By Carath\'eodory's theorem
this point is a combination with positive weights of affinely independent points of the set. If
there were $s+1$ of them, they would span $\R^S$ affinely and the point would be interior to their
hull, so $(P(z)+t-\delta)_z\in K$ for some $\delta>0$, against the choice of $t$. So at most $s$
terms occur, and summing coordinates gives $\sum_iw_ig(Q_i)=t$ and $\sum_iw_iQ_i=P$, so the weights $w_iQ_i(z)$ with
$W=i$ give the minimizer.
\end{proof}

\begin{lemma}\label{lem:spread}
Let $P$ be a law on $A\times B$ and $M=M(P)$, $E=E(P)$.
\begin{enumerate}[label=(\alph*)]
\item If $M<H_P(X)$, then $E<H_P(X)-M$; if $M<H_P(Y)$, then $E<H_P(Y)-M$.
\item For every extension of $P$ with $\Acost(W)=E$, every atom $\omega$ with $\mu(\omega)>0$ and every
cell $z$ in the component of $Z(\omega)$, there is an atom $\omega'$ with $\mu(\omega')>0$,
$W(\omega')=W(\omega)$ and $Z(\omega')=z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Moving a mass $0<t\le\mu(\omega_0)/2$ from an atom $\omega_0$ to a new atom on which a map $f$ takes a
value $a\ne f(\omega_0)$ changes $H(f)$ by $D=\lambda(t,v-t)-\lambda(t,w)$, where
$v=\Pr(f=f(\omega_0))$, $w=\Pr(f=a)$ and $\lambda(x,y)=\varphi(x)+\varphi(y)-\varphi(x+y)$. As
$0\le\lambda(x,y)\le x(2-\log x)$ for $x>0$, $y\ge0$, $x+y\le2$, $\lambda(x,y)\ge x(\log y-\log x)$ for
$x,y>0$, and $v-t\ge\mu(\omega_0)/2$: $D\le t(2-\log t)$, and $D\le t(2-\log\mu(\omega'))$ if
$f(\omega')=a$, $\mu(\omega')>0$; $D\ge t(\log\frac{\mu(\omega_0)}2-2)$, and
$D\ge t(\log\frac{\mu(\omega_0)}2-\log t)$ if $w=0$.

(b) Let $\Acost(W)=E$, let $\omega_0,\omega_1$ have masses $u_0,u_1>0$ and cells in one row or column,
and suppose that no positive atom at $Z(\omega_0)$ has the letter $W(\omega_1)$. Move
$t=\min(u_0/2,e^{-11}u_1^2(u_0/2)^4)$ from $\omega_0$ to a new atom with the same cell and the letter
$W(\omega_1)$. This is an extension of $P$, and in the expansion of $\Acost(W)$ in the proof of
\cref{prop:minimum} only $2H(X,W)+2H(Y,W)-H(W)-3H(X,Y,W)$ changes. The new value of $(X,W)$ or of
$(Y,W)$ occurs at $\omega_1$, that of $(X,Y,W)$ had probability $0$, and $W(\omega_0)\ne W(\omega_1)$;
so the change is at most
\[
2t(2-\log t)+2t(2-\log u_1)-t(\log\tfrac{u_0}2-2)-3t(\log\tfrac{u_0}2-\log t)
=t\log t+t\bigl(10-2\log u_1-4\log\tfrac{u_0}2\bigr)\le-t,
\]
as the choice of $t$ gives $\log t\le-11+2\log u_1+4\log\frac{u_0}2$; a contradiction. Applying this along a chain of adjacent cells from $Z(\omega)$ to $z$, with $\omega_0$
a positive atom at the next cell, proves (b).

(a) On $A\times B$ with the law $P$, the record $W$ coding $X$ has $\Acost(W)=H_P(X)-M$. If
$E\ge H_P(X)-M$, it is optimal, and the argument for (b) applied to two positive cells in one column
shows that they have the same first coordinate; then $H_P(Y)=H_P(X,Y)$, so $M=H_P(X)$. The second
claim follows with $W$ coding $Y$.
\end{proof}

\begin{proposition}\label{prop:components}
Let $P$ be a law on $A\times B$; sums run over the components $j$ of $P$.
\begin{enumerate}[label=(\alph*)]
\item $E(P)=\sum_jw_jE(P_j)$, $M(P)=H(J)+\sum_jw_jM(P_j)$ and $T(P)=H(J)+\sum_jw_jT(P_j)$.
\item Let an extension of $P$ have $\Acost(W)=E(P)$, and let $J(\omega)$ be the component of
$Z(\omega)$. Then $H(J,W)=H(W)$, and for every component $j$ the cost $\Acost(W)$ formed under
$\mu(\cdot\mid J=j)$ equals $E(P_j)$.
\end{enumerate}
\end{proposition}

\begin{proof}
On positive atoms $J$ is a function of $X$ and of $Y$, and averaging over $J$ gives
$M=H(J)+\sum_jw_jM_j$, $\Acost(W)=H(J\mid W)+\sum_jw_j\Acost_j(W)$ and
$b=H(J)+H(J\mid C,D)+\sum_jw_jb_j$, the index $j$ meaning evaluation under $\mu(\cdot\mid J=j)$, which
gives an extension of $P_j$. Extensions of the $P_j$ combined with weights $w_j$, records tagged by
$j$, realize $\sum_jw_j\Acost_j$ and $H(J)+\sum_jw_jb_j$; with minimizers from \cref{prop:minimum} and
extensions within $\delta$ of each $T(P_j)$ this proves (a). In
(b), as $w_j>0$, the inequalities $H(J\mid W)\ge0$ and $\Acost_j(W)\ge E(P_j)$ are then equalities.
\end{proof}

\section{Extraction and equality}\label{sec:extraction}

\subsection{Extracting one copy from a cheap block}\label{sec:extract}

To extract one copy from a cheap extension of $P^n$ we reveal selected pairs $Z_j$ and frozen
quantized posteriors, paid for by drops of the block information; this gives $\Tinf=0\Rightarrow T=0$,
used in \cref{sec:rigidity}.

\begin{definition}\label{def:modulus}
For tables $P,Q$ on a finite set, $\TV(P,Q)=\frac12\sum_i\abs{P(i)-Q(i)}$. For $d\in\N$ and real $t$,
the \emph{clipped entropy modulus} is $f_d(t)=0$ if $d\le1$ and otherwise $f_d(t)=h(v)+v\log(d-1)$
with $v=\min(t,1-1/d)$ and $h(v)=-v\log v-(1-v)\log(1-v)$. For real $\eta,\tau$ the \emph{round
factor} is $\Gamma=\Gamma_1+(1+\Gamma_1)\log N/\eta$ with $\Gamma_1=1+3\log d/\eta$ and $N=(1+\ce{d/\tau})^d$.
\end{definition}

For a law $\mu$ on $\Omega$ and maps $X,F$ on $\Omega$, the \emph{posterior} $\pi^{X\mid F}_\omega$ is
the law of $X$ under $\mu(\cdot\mid F=F(\omega))$. The coupling of laws $p,q$ on a finite set is
$\kappa(i,j)=[i=j]m_i+(p_i-m_i)(q_j-m_j)/\TV(p,q)$ with $m_i=\min(p_i,q_i)$.

\begin{lemma}\label{lem:facts}
Let $\mu$ be a law on a finite set $\Omega$, $d\in\N$ and $t$ real.
\begin{enumerate}[label=(\alph*)]
\item For laws $p,q$ on a finite set with $q_i>0$ whenever $p_i>0$,
$2\TV(p,q)^2\le\sum_ip_i\log(p_i/q_i)$. For maps $X,F$ on $\Omega$, $X$ into a finite set,
$2\sum_\omega\mu(\omega)\TV(\pi^{X\mid F}_\omega,\mu_X)^2\le I(X;F)$.
\item For $X,Y\colon\Omega\to A$ with $\sz A\le d$ and $\Pr(X\ne Y)\le t$: $H(X,Y)-H(Y)\le f_d(t)$,
and $\abs{H(X,C)-H(Y,C)}\le f_d(t)$ for every map $C$ on $\Omega$. For laws $p,q$ on a set $A$ with
$\sz A\le d$ and $\TV(p,q)\le t$, $\abs{H(q)-H(p)}\le f_d(t)$.
\item $f_d$ is continuous, $f_d(0)=0$, and $f_d$ is nonnegative and nondecreasing on $[0,\infty)$. If
$x\colon\Omega\to[0,\infty)$ and $\sum_\omega\mu(\omega)x(\omega)\le t$, then
$\sum_\omega\mu(\omega)f_d(x(\omega))\le f_d(t)$.
\item Let $P,Q$ be laws on $A\times B$ with $\TV(P,Q)\le t$, $d=d(P)$, and let $(\Omega,\mu,X,Y,C,D)$
be an extension of $P$ with sum $b$. The weight $\mu(\omega)\kappa(Z(\omega),z')/P(Z(\omega))$ on
$\Omega\times(A\times B)$, with $\kappa$ the coupling of $P,Q$, the coordinates of $z'$ and the
records $C(\omega),D(\omega)$, is an extension of $Q$ with sum at most $b+6f_d(t)$. Hence
$\abs{T(P)-T(Q)}\le6f_d(\TV(P,Q))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Items (a) and (b) are the standard inequalities of Pinsker and Fano: (a) applied to
$I(X;F)=\sum_\omega\mu(\omega)\KL(\pi^{X\mid F}_\omega\Vert\mu_X)$, (b) extended by the chain rule and
to $p,q$ through their coupling $\kappa$, under which the two coordinates differ with probability
$\TV(p,q)$; this gives $H(q)\le H(p)+f_d(t)$, and the symmetry of $\TV$ the reverse. (c) Continuity on
$\R$ follows from continuity of $x\log\abs x$, extended by zero at zero. For $d\ge2$, on
$0<v<1-1/d$ the derivative of $h(v)+v\log(d-1)$ is $\log((1-v)(d-1)/v)$, decreasing to zero; the
constant continuation is therefore concave and nondecreasing on $[0,\infty)$, and Jensen's inequality
gives the average bound. (d) The new weight keeps the common mass $\min(P,Q)$ on the diagonal and has
marginals $\mu$ and $Q$, so by (b) each of $I(X;Y\mid C)$, $I(X;Y\mid D)$ changes by at most three
entropy errors, while $I(C;D)$ is unchanged; take infima and exchange $P,Q$.
\end{proof}

\begin{lemma}\label{lem:quantize}
Let $\mu$ be a law on a finite set $\Omega$, $X\colon\Omega\to A$ with $a=\sz A$, $F$ a map on
$\Omega$ and $\tau>0$. Let $q(\omega)\colon A\to\{0,\dots,\ce{a/\tau}\}$ be
$q(\omega)(x)=\min(\fl{\pi^{X\mid F}_\omega(x)\,a/\tau},\ce{a/\tau})$, with the floor of a real.
\begin{enumerate}[label=(\alph*)]
\item $q$ is a function of $F$ on atoms of positive weight, its values lie in a set of
$(1+\ce{a/\tau})^a$ elements, and $H(X\mid q)\le H(X\mid F)+f_a(\tau)$.
\item For $X\colon\Omega\to A$, $Y\colon\Omega\to B$, $C,D\colon\Omega\to\N$, let $q_C,q_D$ be formed
as in (a) from $Z=(X,Y)$ with $F=C$ and $F=D$. Then the sum $b$ of $(q_C,q_D)$ is at most that of
$(C,D)$ plus $2f_d(\tau)$, with $d=\sz{A\times B}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Posteriors lie in $[0,1]$, so those given $F$ with equal $q$ differ by at most $\tau/a$ per letter;
the posterior given $q$ is their average over the fibre, within $\TV$ distance $\tau$, and
$H(X\mid F)=\sum_\omega\mu(\omega)H(\pi^{X\mid F}_\omega)$, so \cref{lem:facts}(b) gives (a). For (b),
$I(X;Y\mid q)\le I(X;Y\mid F)+H(Z\mid q)-H(Z\mid F)$ and $I(q_C;q_D)\le I(C;D)$.
\end{proof}

\noindent The proof of \cref{prop:extract} freezes such quantized posteriors of single coordinates.
For every law $P$ on $A\times B$, $d=d(P)$, $\tau>0$ and $c>2$, \cref{lem:quantize}(a), (b),
applied to an extension of $P$ with $b<T(P)+(c-2)f_d(\tau)$ (one exists as $f_d(\tau)>0$ for
$d\ge2$), or to constant records if $d\le1$, give an extension of $P$ with
$\sz C,\sz D\le(1+\ce{d/\tau})^d$ and $b\le T(P)+cf_d(\tau)$. For support size $m$ and accuracy
$\delta$, separate deterministic coarsenings with $O_m(\delta^{-(m-1)/2})$ letters apiece, changing each
conditional information by at most $\delta$ and not increasing $I(C;D)$, are stated in
\cite[Result]{CSP0163}.

For the rest of this subsection let $P$ be a law on $A\times B$, $d=d(P)$, $n\in\N$, and
$(\Omega,\mu,X,Y,C,D)$ an extension of $P^n$ with sum $b$; then $Z_j=(X_j,Y_j)$ has law $P$. For a
record $R\colon\Omega\to\N$ and $S\subseteq\nset n$ let $R_S$ encode $R$ together with $(Z_j)_{j\in S}$;
then $H(R_S)\le H(R)+\sz S\log d$. Put $\Phi(R)=\sum_j\bigl(H(Z_j\mid C,R)+H(Z_j\mid D,R)\bigr)$, so
that $0\le\Phi\le2n\log d$, and $\lambda_j(R)=\sum_\omega\mu(\omega)f_d(\TV(\pi^{Z_j\mid R}_\omega,P))$.

\begin{lemma}\label{lem:round}
Let $\eta,\tau>0$ and $\Gamma$ the round factor of $d,\eta,\tau$. For every record $R\colon\Omega\to\N$
there is a record $R''$ such that $H(R'')\le\Gamma u$ for every real $u$ with $H(R)\le u$ and $b\le u$, and
\[
nT(P)\le n\bigl(2\eta+4f_d(\tau)\bigr)+\Phi(R)-\Phi(R'')+6\textstyle\sum_j\lambda_j(R'').
\]
\end{lemma}

\begin{proof}
Step 1 (conditioning on a public record). For maps $X',Y',C',D',R$ on a law $\mu$ with $X',Y'$ into
$A,B$ and $C',D'$ into finite sets,
$T(\mu_{X'Y'})\le I(X';Y'\mid C',R)+I(X';Y'\mid D',R)+I(C';D'\mid R)
+6\sum_\omega\mu(\omega)f_d(\TV(\pi^{(X',Y')\mid R}_\omega,\mu_{X'Y'}))$ with $d=\sz{A\times B}$. Indeed on
each positive-probability fibre of $R$ the records form an extension of the posterior,
\cref{lem:facts}(d) moves it to $\mu_{X'Y'}$, and the costs on the fibres average to the conditional
informations given $R$.

Step 2 (two selections). The records chosen here do not depend on $u$; let $H(R),b\le u$. Let $\beta(F)=I(X;Y\mid C,F)+I(X;Y\mid D,F)$ and $\alpha_j(F)$ the same with
$X_j,Y_j$. For $j\notin S$ and $G=(C,R_S)$ the chain rule gives
$I(X;Y\mid G)\ge I(X_j;Y_j\mid G)+I(X;Y\mid G,X_j,Y_j)$, since $X_j$ is a function of $X$ and $Y_j$ a
function of $Y$; with the same inequality for $D$ in place of $C$, this is
$\alpha_j(R_S)+\beta(R_{S\cup\{j\}})\le\beta(R_S)$, while $\alpha_j(R_S)\le0$ for $j\in S$. Adding a
coordinate with $\alpha_j>\eta$ while there is one gives $S$ with all $\alpha_j(R_S)\le\eta$ and
$\sz S\eta\le\beta(R)\le b+2H(R)\le3u$. Put $R'=R_S$, so $H(R')\le\Gamma_1u$. Freeze the quantized
posteriors $q^C_j,q^D_j$ of $Z_j$ given $(C,R')$ and $(D,R')$ (\cref{lem:quantize}) and let $R'[S']$
encode $R'$ with $(q^C_j)_{j\in S'}$. Since $q^C_j,q^D_j$ are functions of $(C,R'[S'])$, $(D,R'[S'])$,
a coordinate $j\notin S'$ satisfies
$I(q^C_j;q^D_j\mid R'[S'])+I(C;D\mid R'[S'\cup\{j\}])\le I(C;D\mid R'[S'])$, while
$I(q^C_j;q^D_j\mid R'[S'])\le0$ for $j\in S'$. The same selection gives $S'$ with every
$I(q^C_j;q^D_j\mid R'')\le\eta$ for $R''=R'[S']$ and $\sz{S'}\eta\le I(C;D\mid R')\le b+H(R')\le
(1+\Gamma_1)u$, so $H(R'')\le\Gamma_1u+\sz{S'}\log N\le\Gamma u$.

Step 3 (one coordinate). For $G\in\{C,D\}$ and $q=q^G_j$ expand
$I(X_j;Y_j\mid V)=H(X_j\mid V)+H(Y_j\mid V)-H(Z_j\mid V)$. Passing from $(q,R')$ to $(q,R'')$ does not
increase $H(X_j\mid\cdot)$; passing from $(G,R')$ to its function $(q,R')$ raises it by at most the rise
of $H(Z_j\mid\cdot)$, at most $H(Z_j\mid q)-H(Z_j\mid G,R')\le f_d(\tau)$ by \cref{lem:quantize}(a);
likewise for $Y_j$; and $H(Z_j\mid q,R'')\ge H(Z_j\mid G,R'')$. Hence
\[
I(X_j;Y_j\mid q,R'')\le I(X_j;Y_j\mid G,R')+2f_d(\tau)+H(Z_j\mid G,R')-H(Z_j\mid G,R'').
\]
Apply Step~1 to $(X_j,Y_j,q^C_j,q^D_j,R'')$, insert this bound for both sides, use
$\alpha_j(R')\le\eta$, $I(q^C_j;q^D_j\mid R'')\le\eta$ and $H(Z_j\mid G,R')\le H(Z_j\mid G,R)$ ($R$ is
a function of $R'$), and sum over $j$.
\end{proof}

\begin{proposition}\label{prop:extract}
Let $P$ be a law on $A\times B$, $d=d(P)$, $\eta,\tau>0$, $s\ge1$ an integer and $\Gamma$ the round factor
of $d,\eta,\tau$.
\begin{enumerate}[label=(\alph*)]
\item For every $n\ge1$ and every extension of $P^n$ with sum $b$,
\[
T(P)\le2\eta+4f_d(\tau)+\frac{2\log d}{s}+6f_d\Bigl(\sqrt{\Gamma^sb/(2n)}\Bigr).
\]
\item $T(P)\le2\eta+4f_d(\tau)+2\log d/s+6f_d\bigl(\sqrt{\Gamma^s\Tinf(P)/2}\bigr)$.
\item $\Tinf(P)=0$ if and only if $T(P)=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Fix $n\ge1$ and an extension of $P^n$ with sum $b$, with the notation fixed before
\cref{lem:round}. Start with a constant $R^{(0)}$ and let $R^{(k+1)}$ be the record
$R''$ of \cref{lem:round} for $R=R^{(k)}$. As $\Gamma\ge1$, induction gives $H(R^{(k)})\le \Gamma^kb$, applied
with $u=\Gamma^kb$. Since $\sum_{k<s}(\Phi(R^{(k)})-\Phi(R^{(k+1)}))\le2n\log d$, some $k<s$ has a drop at
most $2n\log d/s$; put $R_2=R^{(k+1)}$, so $H(R_2)\le \Gamma^sb$. By \cref{lem:facts}(a),
$2\sum_\omega\mu(\omega)\TV(\pi^{Z_j\mid R_2}_\omega,P)^2\le I(Z_j;R_2)$, and
$\sum_jI(Z_j;R_2)\le H(R_2)$, because $H(Z_0,\dots,Z_{n-1})=nH(P)$ by independence and
$H(Z_0,\dots,Z_{n-1}\mid R_2)\le\sum_jH(Z_j\mid R_2)$. Under the weight $\mu(\omega)/n$ on
$\nset n\times\Omega$ the mean of $\TV^2$ is at most $\Gamma^sb/(2n)$, so by the Cauchy--Schwarz inequality
and \cref{lem:facts}(c), $\sum_j\lambda_j(R_2)\le nf_d(\sqrt{\Gamma^sb/(2n)})$. Divide the inequality of
\cref{lem:round} by $n$.

(b) For $\xi>0$ choose $n\ge1$ with $r_n<\Tinf+\xi/2$ and an extension of $P^n$ with
$b<T(P^n)+n\xi/2$, so $b/n<\Tinf+\xi$. Then (a) and monotonicity of $f_d$ bound $T(P)$ by the right
side of (b) with $\Tinf+\xi$ for $\Tinf$; let $\xi\to0$ and use the continuity of $f_d$.

(c) Let $\xi>0$. By \cref{lem:facts}(c) choose $\tau>0$ with $f_d(\tau/2)<\xi/16$ and $\delta>0$ with
$f_d(t)<\xi/24$ for $0\le t<\delta$; let $\eta=\xi/8$, $s=\ce{8\log d/\xi}+1$ and $\Gamma$ the round factor
of $d,\eta,\tau/2$. If $\Tinf=0<2\delta^2/\Gamma^s$, some $n\ge1$ and some extension of $P^n$ have
$b<2\delta^2n/\Gamma^s$, so (a) with $\tau/2$ gives $T(P)<\xi/4+\xi/4+\xi/4+\xi/4=\xi$; hence $T(P)=0$, as
$\xi$ is arbitrary and $T\ge0$. Conversely $0\le\Tinf\le T$, as rates are nonnegative, by
\cref{prop:products}.
\end{proof}

\subsection{Decoding the optimal output at equality}\label{sec:rigidity}

This section proves \cref{thm:equality}. Its core is the connected case, where $E+\Tinf=M$ forces
$T=0$. What is decoded there is the label $L_z$ of a cell $z$, a law on the output alphabet built from
an optimal channel and its row and column averages: from the records and the other outputs, the
posterior of one output $W_i$ determines $L_{Z_i}$ up to an error that vanishes with the cost, so the
label is constant on positive cells, and this makes the output independent of the cell. Independent
copies of an optimal record $W$ are attached to a block whose records $C,D$ nearly attain $\Tinf$, and
$n\Acost(W)+b-nM$ is expanded into the eight terms of \cref{prop:products}(c). These terms control the
block given all outputs and the output word as a whole, but not one output $W_i$ withheld from the
observer, that is, $I(W_i;C,W_{-i}\mid X_i)$. This estimate comes from perturbing the output towards
its side posterior, which costs quadratically by optimality, and replacing coordinates one at a time,
which gains linearly (\cref{lem:thinning}); \cref{lem:withheld} then bounds the distance to
$L_{Z_i}$. Marking one component gives the general case.

A \emph{channel} from $A\times B$ to a finite set $V$ is a family of laws $K_z$ on $V$, one for each
cell $z$. For a law $P$ on $A\times B$, $\Acost(K)$ is the first cost of the map $(z,w)\mapsto w$ under
the weight $P(z)K_z(w)$, an extension of $P$; so $E\le\Acost(K)$. For an extension of $P^n$, $n\ge1$,
with atoms $\omega$, cells $Z_i=(X_i,Y_i)$ and records $C,D$, the \emph{attached law} of $K$ is
$\mu(\omega)\prod_{i\in\nset n}K_{Z_i(\omega)}(w_i)$ on pairs $(\omega,w)$, $w\in V^{\nset n}$, with
output word $W=(W_i)_i$; $W_{-i}$ omits $W_i$. Put $B_K(C,D)=n\Acost(K)+b-nM$. The pairs $(Z_i,W_i)$ are
independent with law $P(z)K_z(w)$, and $W$ is conditionally independent of $(C,D)$ given the cell word,
so by \cref{prop:products}(c), with $X,Y,Z$ the words,
\[
B_K(C,D)=I(X;Y\mid W,C)+I(X;Y\mid W,D)+I(C;D\mid W)+I(W;Z\mid C,D)
+\sum_{S=C,D}\bigl[I(W;S\mid X)+I(W;S\mid Y)\bigr],
\]
a sum of eight nonnegative terms.

The channel $K$ is \emph{optimal with floor} $\kappa>0$ if $\Acost(K)=E$ and $K_z(w)\ge\kappa$ for every
positive cell $z$ and every $w\in V$. Let $s_x(w)=\sum_yP(x,y)K_{(x,y)}(w)/\sum_yP(x,y)$ if the row $x$
has positive mass, $s_x(w)=1/\sz V$ otherwise, and define $t_y$ in the same way from the columns; $s_x$
is a law and $\sum_yP(x,y)K_{(x,y)}(w)=(\sum_yP(x,y))s_x(w)$. For a positive cell $z=(x,y)$ the
\emph{label} $L_z$ is the law on $V$ proportional to $s_x(w)t_y(w)/K_z(w)$; if $K$ has a floor, its
normalizer $N_z$ is positive since $K_z(u)>0$ implies $s_x(u),t_y(u)>0$.

\begin{lemma}\label{lem:thinning}
Let $P$ be a law on $A\times B$. Fix an extension of $P^n$, $n\ge1$, a record $F$ on its atoms and a
map $\psi$ from $A\times B$ to a finite set, and write $S_i=\psi(Z_i)$ and $S=(S_i)_i$. Let $K,K'$ be
channels to $V$, $s_a$ a law on $V$ for each element $a$ of that set, and $0\le p\le1$, with
$K_z=pK'_z+(1-p)s_{\psi(z)}$ for every positive cell $z$. Then, with subscripts naming attached laws,
\[
(1-p)\sum_{i\in\nset n}I_K(W_i;F,W_{-i}\mid S_i)\le I_{K'}(W;F\mid S).
\]
\end{lemma}

\begin{proof}
Attached laws $\mu(\omega)\prod_iK^{(i)}_{Z_i(\omega)}(w_i)$ are defined for families $(K^{(i)})_i$ of
channels as well; for such a family put $G_i=I(W_i;F,W_{-i}\mid S)$. The cells $Z_i$ are independent
with law $P$ and $W_i$ depends on $Z_i$ alone, so $I(W_i;W_{-i}\mid S)=0$, $I(W_i;S_{-i}\mid S_i)=0$, and
$I(W;F\mid S)=I(W_{-j};F\mid S)+G_j$. Change $K^{(j)}$ from $K'$ to $K$. The law of $(F,S,W_{-j})$, hence
the first term, does not change. The new attached law is the $p$-mixture of those with $K'$ and with
$s_\psi$ at $j$ (the channel $z\mapsto s_{\psi(z)}$), which agree on $(F,S,W_{-j})$; for two laws
that agree on $(U',U'')$, $I(U;U'\mid U'')$ under the $p$-mixture is at most the $p$-mixture of the two
values, as adjoining the mixture flag shows. With $s_\psi$ at $j$, $W_j$ depends on $S_j$ alone and
$G_j=0$; so the new $G_j$ is at most $p$ times the old, and $I(W;F\mid S)$ drops by at least
$(1-p)G_j$. For $k\ne j$ the chain rule writes $G_k$ as $I(W_k;F,W_{-\{j,k\}}\mid S)$, which does not
change, plus $I(W_j;W_k\mid F,W_{-\{j,k\}},S)$, which by the mixture bound is at most $p$ times its old
value, its value with $s_\psi$ at $j$ being at most $I(W_j;F,W_{-j}\mid S)=0$. So no $G_k$ increases.
Changing the coordinates from $K'$ to $K$ one at a time, each change lowers $I(W;F\mid S)$ by at least
$(1-p)$ times the current $G_j$, which is at least the final $G_j$ at $K$ everywhere; summing,
$I_K(W;F\mid S)+(1-p)\sum_jG_j\le I_{K'}(W;F\mid S)$, where $I_K(W;F\mid S)\ge0$. Finally
$I(W_i;F,W_{-i}\mid S_i)\le I(W_i;S_{-i}\mid S_i)+G_i=G_i$.
\end{proof}

\begin{lemma}\label{lem:withheld}
Let $P$ be a law on $A\times B$ and $K$ a channel to $V$ that is optimal with floor $\kappa$. For every
extension of $P^n$, $n\ge1$, every record $F$ on its atoms and every $i\in\nset n$, with $U_i=(F,W_{-i})$
under the attached law of $K$,
\[
\Ex\nrm{\Pr(W_i=\cdot\mid U_i)-L_{Z_i}}_1\le\frac2\kappa\Bigl(
2\sqrt{\tfrac12I(X_i;Y_i\mid F,W)}+2\sqrt{\tfrac12I(W_i;U_i\mid X_i)}
+2\sqrt{\tfrac12I(W_i;U_i\mid Y_i)}\Bigr).
\]
\end{lemma}

\begin{proof}
Given $U_i$ and $Z_i$, $W_i$ has law $K_{Z_i}$. Fix $U_i$; let $q$ be the posterior of $Z_i$ with
marginals $q_X,q_Y$, $a_w=\sum_zq_zK_z(w)$, $\beta_{xw}=\sum_yq_{(x,y)}K_{(x,y)}(w)$ and
$\gamma_{yw}=\sum_xq_{(x,y)}K_{(x,y)}(w)$. The left side is the mean of $\sum_zq_z\nrm{a-L_z}_1$. For
$q_z>0$ put $g_z=q_X(x)q_Y(y)N_z$; dividing by $K_z(w)\ge\kappa$,
\[
\sum_w\abs{q_za_w-g_zL_z(w)}\le\kappa^{-1}\sum_w\abs{q_zK_z(w)a_w-q_X(x)q_Y(y)s_x(w)t_y(w)},
\]
and as $a$ and $L_z$ are laws, $\abs{g_z-q_z}$ is at most the same sum, so $q_z\nrm{a-L_z}_1$ is at
most $2/\kappa$ times it. Split
\begin{multline*}
q_zK_z(w)a_w-q_X(x)q_Y(y)s_x(w)t_y(w)=\bigl(q_zK_z(w)a_w-\beta_{xw}\gamma_{yw}\bigr)\\
+\bigl(\beta_{xw}-q_X(x)s_x(w)\bigr)\gamma_{yw}+q_X(x)s_x(w)\bigl(\gamma_{yw}-q_Y(y)t_y(w)\bigr)
\end{multline*}
and use $\sum_y\gamma_{yw}=a_w\le1$ and $\sum_xq_X(x)s_x(w)\le1$; summing over $z,w$ gives
\[
\sum_zq_z\nrm{a-L_z}_1\le\frac2\kappa(\Pi+\rho+\rho'),\qquad
\begin{aligned}
\Pi&=\textstyle\sum_{z,w}\abs{q_zK_z(w)a_w-\beta_{xw}\gamma_{yw}},\\
\rho&=\textstyle\sum_{x,w}\abs{\beta_{xw}-q_X(x)s_x(w)},\quad
\rho'=\textstyle\sum_{y,w}\abs{\gamma_{yw}-q_Y(y)t_y(w)}.
\end{aligned}
\]
Since $q_zK_z(w)=a_w\Pr(Z_i=z\mid U_i,W_i=w)$ and likewise for $\beta,\gamma$, and $a_w\le1$, the mean of
$\Pi$ is at most $2\Ex\TV$ of the law of $Z_i$ given $(U_i,W_i)$ from the product of its marginals.
Since $\beta_{xw}=q_X(x)\Pr(W_i=w\mid X_i=x,U_i)$ and $s_x$ is the law of $W_i$ given $X_i=x$, the mean of
$\rho$ is $2\Ex\TV$ of the law of $W_i$ given $(X_i,U_i)$ from that given $X_i$; likewise for $\rho'$.
Pinsker's inequality (\cref{lem:facts}(a)) and the Cauchy--Schwarz inequality bound these three means
by $2\sqrt{I/2}$, with $I$ respectively equal to $I(X_i;Y_i\mid U_i,W_i)=I(X_i;Y_i\mid F,W)$,
$I(W_i;U_i\mid X_i)$ and $I(W_i;U_i\mid Y_i)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:equality}]
Step 1. Let $P$ have connected support and $E+\Tinf=M$; we show $T=0$. Write $d=\sz{A\times B}$.

(i) The optimal channel and its perturbation. There are a finite set $V$, $\kappa>0$ and a channel $K$
to $V$ that is optimal with floor $\kappa$. Indeed, take the record $W$ of \cref{prop:minimum}
attaining $E$, let $V$ be its set of values at positive atoms and $K_z$ the law of $W$ given $Z=z$ if
$P(z)>0$, uniform otherwise; $(Z,W)$ has the same law under $P(z)K_z(w)$, so $\Acost(K)=E$. By
\cref{lem:spread} every value of $W$ at a positive atom occurs at a positive atom of every cell of the
same component, so $K_z(w)>0$ for all positive $z$ and all $w$, and $\kappa$ is the least of these
numbers.

Let $K^v_z=K_z+v(K_z-s_x)$ for positive $z=(x,y)$ and $K^v_z=K_z$ otherwise, and define $\tilde K^v$ in
the same way with $t_y$. For $\abs v\le\kappa/2$, $K^v$ and $\tilde K^v$ are channels and
\[
\Acost(K^v)\le E+12v^2/\kappa,\qquad \Acost(\tilde K^v)\le E+12v^2/\kappa .
\]
Each $K^v_z$ sums to one and $K^v_z(w)\ge\kappa-\abs v\ge0$ as $\abs{K_z(w)-s_x(w)}\le1$. Expand
$\Acost$ as in the proof of \cref{prop:minimum}. The weight of $K^v$ is $p_0+v\pi$ with
$p_0(z,w)=P(z)K_z(w)$, $\pi(z,w)=P(z)(K_z(w)-s_x(w))$, and $\pi$ sums to zero over $y$, so the laws of
$(X,W)$, $W$ and $Z$ do not depend on $v$. The law of $(Y,W)$ is affine in $v$, so by concavity of
$\varphi$ its entropy has nonpositive second difference $H_v+H_{-v}-2H_0$. For an atom with
$a=p_0(z,w)>0$ and $h=v\pi(z,w)$ the tangent bound $x\log x\le x\log a+x(x-a)/a$ at $x=a\pm h$ gives
\[
2\varphi(a)-\varphi(a+h)-\varphi(a-h)\le2h^2/a\le2v^2P(z)\abs{K_z(w)-s_x(w)}/\kappa,
\]
using $K_z(w)\ge\kappa$ and $(K_z(w)-s_x(w))^2\le\abs{K_z(w)-s_x(w)}$; null atoms give zero. As
$\sum_{z,w}P(z)\abs{K_z(w)-s_x(w)}\le2$, the second difference of $-H(X,Y,W)$ is at most $4v^2/\kappa$,
whence $\Acost(K^v)+\Acost(K^{-v})-2\Acost(K)\le12v^2/\kappa$. Since $\Acost(K^{-v})\ge E=\Acost(K)$, the
first bound follows; the second is the first for $\tp P$ and the transposed channel, which has the same
cost.

(ii) Local estimates. Put $c_0=1+4\log d$, $c_1=c_0+12/\kappa$, let $0<v\le\min(1,\kappa/2)$ and let an
extension of $P^n$ have $B_K(C,D)\le nv^4$. We build a record $R$ on its atoms and put $C'=(C,R)$,
$D'=(D,R)$. The first selection in the proof of \cref{lem:round}, applied with threshold $v^2$ to the
attached law with records $(C,W),(D,W)$, reveals the cells of a set $Q$ of coordinates, recorded by
$R$, after which $I(X_i;Y_i\mid C',W)+I(X_i;Y_i\mid D',W)\le v^2$ for all $i$; moreover $\sz Qv^2$ is at
most $I(X;Y\mid W,C)+I(X;Y\mid W,D)\le B_K(C,D)$, and $H(R)\le\sz Q\log d\le nv^2\log d$. Joining $R$
costs at most $H(R)$ in each conditional term and $2H(R)$ in $I(C;D)$, so
$B_K(C',D')\le nv^4+4nv^2\log d\le nv^2c_0$. For each $F\in\{C',D'\}$, apply \cref{lem:thinning} with
$\psi$ the first coordinate, $K'=K^v$ and $p=(1+v)^{-1}$: $K_z=pK^v_z+(1-p)s_x$ for positive $z=(x,y)$,
so $\sum_iI_K(W_i;F,W_{-i}\mid X_i)\le\frac{1+v}vI_{K^v}(W;F\mid X)$; this is one of the eight terms of
$B_{K^v}(C',D')$, which by (i) is at most $B_K(C',D')+12nv^2/\kappa\le nv^2c_1$, so the sum is at most
$nv(1+v)c_1\le2nvc_1$. For the second coordinate use $\tilde K^v$ and $t_Y$.

Summing \cref{lem:withheld} over $i$ and using these bounds with
$\sum_i\sqrt{x_i}\le\sqrt{n\sum_ix_i}$: under the hypotheses of (ii), $B_K(C',D')\le nv^2c_0$ and, for
$F\in\{C',D'\}$,
\[
\sum_{i\in\nset n}\Ex\nrm{\Pr(W_i=\cdot\mid F,W_{-i})-L_{Z_i}}_1\le ne_v,\qquad
e_v=\frac2\kappa\bigl(2\sqrt{v^2/2}+4\sqrt{vc_1}\bigr).
\]

(iii) Decoding a constant label. For every $v>0$ some extension of some $P^n$, $n\ge1$, has
$B_K(C,D)\le nv^4$: take $r_n<\Tinf+v^4/2$ and $b<T(P^n)+nv^4/2$; then $B_K(C,D)=b-n\Tinf\le nv^4$ as
$\Acost(K)=E=M-\Tinf$. Suppose $L_z\ne L_{z'}$ for two positive cells. Let $\sigma>0$ be the least
$\nrm{L_z-L_{z'}}_1$ over positive cells with $L_z\ne L_{z'}$, and let $\lambda(z)$ be a fixed cell with
label $L_z$, so that $\lambda(z)=\lambda(z')$ if and only if $L_z=L_{z'}$. Predict $\lambda(Z_i)$ from
$U_i=(F,W_{-i})$ by $\lambda(\hat z)$, where $\hat z$ is a positive cell whose label is nearest to
$\Pr(W_i=\cdot\mid U_i)$. A wrong prediction forces
$\sigma\le\nrm{L_{\hat z}-L_{Z_i}}_1\le2\nrm{\Pr(W_i=\cdot\mid U_i)-L_{Z_i}}_1$, so by Markov's
inequality and the prediction bound of \cref{lem:facts}(b),
$H(\lambda(Z_i)\mid U_i)\le f_d\bigl((2/\sigma)\Ex\nrm{\Pr(W_i=\cdot\mid U_i)-L_{Z_i}}_1\bigr)$. The chain
rule gives $H(\lambda(Z)\mid W)\le H(\lambda(Z)\mid C',W)+H(\lambda(Z)\mid D',W)+I(C';D'\mid W)$ for the
label word; by subadditivity and discarding $W_i$ in the $i$th term,
\[
nH(\lambda(Z_0)\mid W_0)\le\sum_iH(\lambda(Z_i)\mid C',W_{-i})+\sum_iH(\lambda(Z_i)\mid D',W_{-i})+B_K(C',D'),
\]
the left side computed under $P(z)K_z(w)$. The averaging bound of \cref{lem:facts}(c) and the summed
estimate give $H(\lambda(Z_0)\mid W_0)\le2f_d(2e_v/\sigma)+v^2c_0$ for $0<v\le\min(1,\kappa/2)$; the
right side is continuous in $v$ and zero at $v=0$, so $H(\lambda(Z_0)\mid W_0)=0$. For any $w_0\in V$
the atoms $(z,w_0)$, $(z',w_0)$ are positive as $K_z(w_0),K_{z'}(w_0)\ge\kappa$, so
$\lambda(z)=\lambda(z')$, a contradiction. Hence all positive cells have the same label $q$.

(iv) Independence of the output. By the triangle inequality and convexity, the mean total variation of
$\Pr(W_i=\cdot\mid U_i)$ from the law of $W_i$ is at most $\Ex\nrm{\Pr(W_i=\cdot\mid U_i)-q}_1$, so the
continuity of entropy in \cref{lem:facts}(b) and its averaging bound (c) give
$I(W_i;U_i)\le f_{\sz V}\bigl(\Ex\nrm{\Pr(W_i=\cdot\mid U_i)-q}_1\bigr)$. The chain rule gives
$I(W;Z)\le I(W;C')+I(W;D')+I(C';D'\mid W)+I(W;Z\mid C',D')$, whose last two terms are among the eight,
and $H(W)=\sum_iH(W_i)$ gives $I(W;C')\le\sum_iI(W_i;C',W_{-i})$, likewise for $D'$. Hence
$nI(W_0;Z_0)\le\sum_iI(W_i;C',W_{-i})+\sum_iI(W_i;D',W_{-i})+2B_K(C',D')$, and so
$I(W_0;Z_0)\le2f_{\sz V}(e_v)+2v^2c_0$, which tends to $0$ with $v$. Thus the output is independent of
the cell under $P(z)K_z(w)$, so $I(X;Y\mid W)=M$, $I(W;X\mid Y)=I(W;Y\mid X)=0$ and $E=\Acost(K)=M$. Then
$\Tinf=0$ and $T=0$ by \cref{prop:extract}(c).

Step 2. For every law $P$ and every component $j$,
$M-E+w_j\bigl(\Tinf(P_j)+E(P_j)-M(P_j)\bigr)\le\Tinf$. Let $K$ be the channel of an optimal record built
as in (i), with $\Acost(K)=E$; no connectedness is used. Let $K^j_z$ be the point mass at a new symbol
$\ast$ for $z\in j$ and $K^j_z=K_z$ otherwise. Then $\Acost(K^j)\le\Acost(K)+w_j(M(P_j)-E(P_j))$. Indeed,
the indicator $J$ of $Z\in j$ is a function of $X$ and of $Y$ on positive atoms, so as in the proof of
\cref{prop:components} the first cost of an output $W$ is $H(J\mid W)+\sum_b\Pr(J=b)\Acost_b(W)$, with
$\Acost_b$ the cost under the weight conditioned on $J=b$. Under $K^j$, $J$ is a function of the output,
so $H(J\mid W)=0$; on $J=1$ the output is constant and the cost is $M(P_j)$, while under $K$ it is the
cost of a channel for $P_j$, at least $E(P_j)$; on $J=0$ the two costs agree. As $\Pr(J=1)=w_j$ the
claim follows.

Attach $K^j$ to an extension of $P^n$ with records $C,D$. Given an output word $w$ of positive
probability with $k$ positions equal to $\ast$, the cells at these positions, in increasing order, have
law $P_j^k$ by factorization over the positions, and with $C,D$ they form an extension of $P_j^k$. Its
sum is at least $T(P_j^k)\ge k\Tinf(P_j)$, also for $k=0$, and at most
$I(X;Y\mid C,W=w)+I(X;Y\mid D,W=w)+I(C;D\mid W=w)$: for fixed $w$, the selected first and second
coordinates are deterministic projections of the first and second words, respectively, so conditional
data processing bounds each of the two conditional informations separately. The mean of $k$ is $nw_j$
and the mean of the right side is the sum of the first three of the eight terms of $B_{K^j}(C,D)$, so
\[
nw_j\Tinf(P_j)\le B_{K^j}(C,D)\le n\bigl(E+w_j(M(P_j)-E(P_j))\bigr)+b-nM .
\]
Taking the infimum over extensions of $P^n$, dividing by $n$ and taking the infimum over $n\ge1$
proves Step 2.

Step 3. Each component law has connected support, since paths of adjacent positive cells stay in
their component. If $E+\Tinf=M$, Step 2 and $w_j>0$ give $\Tinf(P_j)+E(P_j)\le M(P_j)$, equality holds
by \cref{prop:products}(b), and Step 1 gives $T(P_j)=0$. Conversely let $T(P_j)=0$ for all $j$; the
constant record gives $E(P_j)\le M(P_j)$ and \cref{prop:products}(b) the reverse, so by
\cref{prop:components} $E=\sum_jw_jM(P_j)=M-H(J)$ and $T=H(J)$, hence $E+T=M$. In either case
$M\le E+\Tinf\le E+T$ turns $E+T=M$ into $E+\Tinf=M$ and $\Tinf=T$. This proves the equivalence of
$E+T=M$, $E+\Tinf=M$ and $T(P_j)=0$ for all $j$, and $T=\Tinf=H(J)$, $E=M-H(J)$ under them.

A uniform gap $\delta>0$ gives $T(P^n)\ge n(M-E+\delta)$, so $\Tinf\ge M-E+\delta$; conversely if
$M<E+\Tinf$, then $\delta=E+\Tinf-M$ is a uniform gap as $b\ge T(P^n)\ge n\Tinf$. And $M<E+\Tinf$ if
and only if $M<E+T$, by $\Tinf\le T$ and since $E+\Tinf=M$ would give $E+T=M$. Finally, for connected
support with $E<M$ we have $T\ne0$, since $T=0$ gives $E=M$; so $E+\Tinf\ne M$ by Step 1, hence
$M<E+\Tinf$ and the uniform gap holds.

Step 4 (clauses (e) to (h)). By \cref{prop:components}, $T=H(J)+\sum_jw_jT(P_j)$, so $T=H(J)$ exactly
when all $T(P_j)=0$, which is $E+T=M$ by (a). If $\Tinf=H(J)$, the formulas for $E$ and $M$ with
$E(P_j)\le M(P_j)$ give $E+\Tinf\le M$, hence $E+\Tinf=M$ by \cref{prop:products}(b), which is $E+T=M$
by (a); the converse is (b). This is (e). Subadditivity gives $\Tinf\le r_n\le T$, which with
$M\le E+\Tinf$ gives (f) and, under equality, $r_n=H(J)$ by (b), that is (g). Clause (h) is (a) with
\cref{thm:covering}(i), (ii), (iii), (iv) and (v) applied to each $P_j$, the simplex being compact
metric, (iv) giving $T(P_j)=0$ from the orders $k\ge4$.
\end{proof}

\section{Independent coverings and finite linear tests}\label{sec:tests}

Throughout, $P$ is a law on $A\times B$ and $d=\sz{A\times B}$.

\begin{definition}\label{def:covering}
The \emph{simplex} $\mathcal S$ is the set of laws on $A\times B$, a compact subset of $\R^{A\times B}$
with its Borel $\sigma$-algebra; a \emph{product table} is a law $Q$ with $Q(x,y)=Q_X(x)Q_Y(y)$ for
all $x,y$. An \emph{independent covering} of $P$ on measurable spaces $U,V$ consists of measures
$m_z$ on $U\times V$ for $z\in A\times B$ and maps $q$ on $U$ and $r$ on $V$ into the tables on
$A\times B$, each entry measurable, such that $\mu=\sum_zm_z$ is a probability measure,
$m_z(U\times V)=P(z)$ for every $z$, $\mu(s\times t)=\mu(s\times V)\,\mu(U\times t)$ for all
measurable $s\subseteq U$ and $t\subseteq V$, $q(u)$ and $r(v)$ are product tables for $\mu$-almost
every $(u,v)$, and for all $z,s,t$
\[
m_z(s\times V)=\int_{s\times V}q(u)(z)\,d\mu(u,v),\qquad
m_z(U\times t)=\int_{U\times t}r(v)(z)\,d\mu(u,v).
\]
A \emph{compact independent covering} is one on compact metric spaces with their Borel
$\sigma$-algebras.
\end{definition}

\begin{definition}\label{def:grids}
A \emph{grid} of side $k\in\N$ is a map $G\colon\nset k\times\nset k\to A\times B$, \emph{supported}
if $P(G(i,j))>0$ for all $i,j$. The \emph{empirical weight} of a map $f$ on a finite set $\Omega$ is
$s\mapsto\sz{\{\omega:f(\omega)=s\}}/\sz\Omega$, a probability law when $\Omega$ is nonempty. Let
$\eP_G$, $Q_i$ and $R_j$ be the empirical weights of
$(i,j)\mapsto G(i,j)$, of the row $G(i,\cdot)$ and of the column $G(\cdot,j)$, and
\[
D(G)=\sum_z\bigl(\eP_G(z)-P(z)\bigr)^2+\frac1k\sum_ie(Q_i)+\frac1k\sum_je(R_j).
\]
$P$ passes the \emph{sharp array tests} if for every $k\ge1$ some supported grid of side $k$ has
$D(G)\le4/k$, and has \emph{small discrepancy} if for every $\xi>0$ some grid of some side $k\ge1$
has $D(G)\le\xi$. A map $C\colon\Omega\to\N$ under a law $\mu$ is \emph{uniform on exactly $k$
values} if $\mu_C$ is the law of $f(\iota)$ for an injective $f\colon\nset k\to\N$ and $\iota$ with
weights $1/k$ on $\nset k$.
\end{definition}

\begin{definition}\label{def:linear-tests}
Let $w$ be a law on the grids of side $k$, and let $\ell$ assign to each grid a word
$\ell(G)\in(A\times B)^{\nset k}$, with $\ell_a=(\ell_a^X,\ell_a^Y)$. Then $w$ satisfies the
\emph{line equation} along $\ell$ if for all $z=(x,y)$ and pairwise distinct $a,b,c,d\in\nset k$
\[
\Pr_w(\ell_a=\ell_b=z)-2\Pr_w(\ell_a=z,\,\ell_b^X=x,\,\ell_c^Y=y)
+\Pr_w(\ell_a^X=\ell_b^X=x,\,\ell_c^Y=\ell_d^Y=y)=0.
\]
$P$ passes the \emph{linear test} at order $k$ if some law $w$ on the grids of side $k$ gives
positive weight only to supported grids, has $\Pr_w(G(i,j)=z)=P(z)$ for all $i,j,z$ and
$\Pr_w(G(i,j)=z,\,G(i',j')=z')=P(z)P(z')$ whenever $i\ne i'$ and $j\ne j'$, and satisfies the line
equation along every row $G(i,\cdot)$ and every column $G(\cdot,j)$; $P$ passes \emph{all linear
tests} if it passes at every order $k\ge4$. For $\phi\colon(A\times B)^{\nset k}\to\R$ and a table
$Q$ put $S_Q\phi=\sum_u\prod_tQ(u_t)\,\phi(u)$. The law $w$ satisfies the \emph{line bound} along
$\ell$ if $\sum_Gw(G)\phi(\ell(G))\le b$ for all $\phi$ and real $b$ with $S_Q\phi\le b$ for every
product table $Q$.
\end{definition}

The line equation comes from one row. For independent $v_0,\dots,v_{k-1}$ of law $Q$ and distinct
$a,b,c,d$ the three probabilities factor as $Q(z)^2$, $Q(z)Q_X(x)Q_Y(y)$ and $Q_X(x)^2Q_Y(y)^2$, so
the combination has mean $(Q(z)-Q_X(x)Q_Y(y))^2$, the term of $e(Q)$ at $z$.
Feasible joint laws of posterior beliefs about a binary state are characterized in \cite[Theorems~2--3]{ABST20}, and signals revealing
nothing about one another are studied in \cite{HST25}. Wolfe, Spekkens and Fritz test a law by
compatibility conditions on copies of its variables \cite[Theorem~9]{WSF19}, and Navascu\'es and
Wolfe show that these tests, taken over growing numbers of copies, converge to exact compatibility \cite[Theorem~1 and Section~4.2]{NW20}.

\subsection{Finite label models}\label{sec:tests-labels}
For a law $Q$ on $A\times B$ put $\dx(Q)=\TV(Q,Q_X\otimes Q_Y)$.

\begin{lemma}\label{lem:labels}
A \emph{label model} consists of finite sets $L,N$, laws $\alpha$ on $L$ and $\beta$ on $N$, and laws
$K_{ij}$ on $A\times B$ for $(i,j)\in L\times N$; its row tables are $Q_i=\sum_j\beta_jK_{ij}$, its
column tables $R_j=\sum_i\alpha_iK_{ij}$ and its source $P'=\sum_i\alpha_iQ_i$. It
\emph{$\eta$-approximates} a table $P$ if $\abs{P'(z)-P(z)}\le\eta$ for every $z$,
$\sum_i\alpha_i\dx(Q_i)\le\eta$ and $\sum_j\beta_j\dx(R_j)\le\eta$.
\begin{enumerate}[label=(\alph*)]
\item Let $\nu$ be a law on a finite set $\Omega$, $Z=(X,Y)\colon\Omega\to A\times B$, and $F,G$ maps
from $\Omega$ to finite sets. If $\eta>0$ and $I(X;Y\mid F)+I(X;Y\mid G)+I(F;G)\le2(\eta/4)^2$ under
$\nu$, then some label model $\eta$-approximates $\nu_Z$. In particular, if $T(P)=0$, then for every
$\eta>0$ some label model $\eta$-approximates $P$.
\item If $P$ has an independent covering on measurable spaces $U,V$, then for every $\eta>0$ some
label model $\eta$-approximates $P$.
\end{enumerate}
\end{lemma}

\begin{proof}
For laws $Q,R$, inserting $R$ and $R_X\otimes R_Y$ gives $\dx(Q)\le\dx(R)+3\TV(Q,R)$, since
marginals contract $\TV$ and the $\TV$ of products is at most the sum for the factors.
(a) Take $\alpha=\nu_F$, $\beta=\nu_G$ and $K_{fg}$ the law of $Z$ given $(F,G)=(f,g)$, or $\nu_Z$ if
this event is null. Given $F=f$, the law of $Z$ mixes the $K_{fg}$ by the conditional law of $G$, so
$Q_f$ lies within $\TV(\beta,\nu_{G\mid F=f})$ of it. Pinsker's inequality (\cref{lem:facts}) on each
fibre and Cauchy--Schwarz bound the mean of these distances by $\sqrt{I(F;G)/2}$ and the mean $\dx$
of the conditional laws of $Z$ by $\sqrt{I(X;Y\mid F)/2}$. Hence each cell error is at most
$\eta/2$ and $\sum_f\alpha_f\dx(Q_f)\le\sqrt{I(X;Y\mid F)/2}+3\sqrt{I(F;G)/2}$; columns
are symmetric, and each root is at most $\eta/4$.
For $T(P)=0$ apply this to an extension with $b<2(\eta/4)^2$, its records recoded into finite sets.
(b) Let $\tau=\eta/2$ and let $F,G$ be the bins of $q(u)$ and $r(v)$, the vectors of
$\min(\fl{dQ(z)/\tau},\ce{d/\tau})$, so that laws in one bin differ by at most $\tau/d$ in each entry. By
independence on rectangles the bins are independent, of laws $\alpha,\beta$. Put
$K_{ij}(z)=m_z(F=i,G=j)/(\alpha_i\beta_j)$, and $K_{ij}=P$ on null rectangles; then
$\alpha_iQ_i(z)=m_z(F=i)$, so $P'=P$, and by calibration $Q_i$ is the $\mu$-average of $q$ over its
bin. A bin with $\alpha_i=0$ does not contribute to $\sum_i\alpha_i\dx(Q_i)$. A bin with $\alpha_i>0$
contains a point at which $q$ is a product table, as $q$ is one almost everywhere; comparing with it
gives a $\TV$ of at most $\tau/2$, hence $\dx(Q_i)\le3\tau/2<\eta$. Columns are the same.
\end{proof}

\subsection{Zero cost}\label{sec:tests-zero}
Here $f_d$ is the clipped entropy modulus of \cref{def:modulus}.

\needspace{12\baselineskip}
\begin{theorem}\label{thm:covering}
Let $P$ be a law on $A\times B$.
\begin{enumerate}[label=(\roman*)]
\item $T(P)=0$ if and only if $P$ has an independent covering on $\mathcal S,\mathcal S$.
\item If $P$ has an independent covering on some measurable spaces $U,V$, then $T(P)=0$.
\item $T(P)=0$ if and only if $P$ passes the linear test at every order $k\ge1$.
\item $T(P)=0$ if and only if for every $n\in\N$ the linear test passes at some order $k>n$.
\item $T(P)=0$ if and only if $P$ passes the sharp array tests; if and only if $P$ has small
discrepancy; and if and only if for every $\delta>0$ some extension of $P$ has $I(C;D)=0$ and
$b<\delta$.
\end{enumerate}
\end{theorem}

\begin{proposition}\label{prop:finite-order}
Let $P$ be a law on $A\times B$.
\begin{enumerate}[label=(\alph*)]
\item If $T(P)=0$, then for every $k\ge1$ some law $w$ on the grids of side $k$ satisfies all
conditions of the linear test at order $k$ and the line bound along every row and every column.
\item For every $k\ge1$, if $P$ passes the linear test at order $k$, then some supported grid of side
$k$ has $D(G)\le26/k$.
\item For every $k\ge1$ and every grid $G$ of side $k$ there is an extension of $P$ with $I(C;D)=0$,
$\sz C,\sz D\le k$, $C$ and $D$ uniform on exactly $k$ values, and
$b\le2f_d\bigl(2\sqrt{d\,D(G)}\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \cref{thm:covering,prop:finite-order}]
Put $\eta_n=1/(n+1)$.

Step 1 (zero cost gives a covering on the simplex). Let $T(P)=0$ and let label models
$\eta_n$-approximate $P$ (\cref{lem:labels}(a)). For each $z$ put
\[
\mu_{n,z}=\sum_{i,j}\alpha_i\beta_jK_{ij}(z)\,\delta_{(Q_i,R_j)},\qquad
\sum_z\mu_{n,z}=\Bigl(\sum_i\alpha_i\delta_{Q_i}\Bigr)\otimes\Bigl(\sum_j\beta_j\delta_{R_j}\Bigr),
\]
measures on the compact metric space $\mathcal S\times\mathcal S$, where $\mu_{n,z}$ has total mass
$P'(z)\le1$. Measures of mass at most $1$ on a compact metric space form a weakly compact set,
so along an ultrafilter finer than the cofinite filter on $\N$ each of the finitely many $\mu_{n,z}$
converges to some $\nu_z$: $\int f\,d\mu_{n,z}\to\int f\,d\nu_z$ for continuous $f$. Put
$\mu=\sum_z\nu_z$ and $q(Q)=r(Q)=Q_X\otimes Q_Y$, continuous maps into the product tables. Testing
$f=1$ gives $\nu_z(\mathcal S\times\mathcal S)=P(z)$. By the product form, $\sum_z\mu_{n,z}$ integrates
$\phi(Q)\psi(R)$ to the product of the integrals of $\phi(Q)$ and $\psi(R)$, and this passes to $\mu$
for continuous $\phi,\psi$. For continuous $\phi$, $\int\phi(Q)\,d\mu_{n,z}=\sum_i\alpha_iQ_i(z)\phi(Q_i)$
as $Q_i=\sum_j\beta_jK_{ij}$, and by the product form
$\int q(Q)(z)\phi(Q)\,d\sum_{z'}\mu_{n,z'}=\sum_i\alpha_iq(Q_i)(z)\phi(Q_i)$; the two differ by at most
$2\eta_n\sup\abs\phi$, as $\abs{Q(z)-q(Q)(z)}\le2\dx(Q)$, and in the limit
$\int\phi(Q)\,d\nu_z=\int q(Q)(z)\phi(Q)\,d\mu$. A finite Borel measure on a metric space is
determined by the integrals of continuous functions; applied to the images on the first factor of
$\nu_z$ and of $q(\cdot)(z)\mu$ this gives the first calibration identity, and the second is the
same. For independence, the same uniqueness applied, for continuous $\psi\ge0$, to the images on
the first factor of $\psi(R)\,\mu$ and of $(\int\psi(R)\,d\mu)\,\mu$ gives
$\int_{s\times\mathcal S}\psi(R)\,d\mu=\mu(s\times\mathcal S)\int\psi(R)\,d\mu$ for Borel $s$, and by
$\psi=\psi^+-\psi^-$ for every continuous $\psi$; applied once more to the images on the second factor of $\mu$ restricted to $s\times\mathcal S$ and of
$\mu(s\times\mathcal S)\,\mu$ it gives $\mu(s\times t)=\mu(s\times\mathcal S)\,\mu(\mathcal S\times t)$.

Step 2 (label models give one law per side with all line bounds). Let label models
$\eta_n$-approximate $P$ for every $n$, and fix $k$. For a model, draw independent row labels
$\rho_i$ of law $\alpha$ and column labels $\kappa_j$ of law $\beta$, and then independent entries
$G(i,j)$ of laws $K_{\rho_i\kappa_j}$. Entries have law $P'$, entries in different rows and columns
are independent, and given $\rho_i=c$ the row $G(i,\cdot)$ is independent of law $Q_c$, so
$\Ex\phi(G(i,\cdot))=\sum_c\alpha_cS_{Q_c}\phi$; columns are the same. A subsequence of these laws on
the finite set of grids converges to a law $w$, which has entries of law $P$, independent entries at positions in different
rows and different columns, and only supported grids of positive weight. Only then fix $\phi,b$ as in a line bound and $\delta>0$: by
compactness of $\mathcal S$ and continuity of $\dx$ there is $C_\delta\ge0$ with
$S_Q\phi\le b+\delta+C_\delta\dx(Q)$ for every law $Q$, so the row means are at most
$b+\delta+C_\delta\eta_n$, and at most $b+\delta$ in the limit. The line combination and its negative
have $S_Q=0$ on product tables, so the line bounds give the line equations.

Step 3 (the discrepancy of a random grid). Let $k\ge1$ and let $w$ have entries of law $P$ and
independent entries at positions in different rows and different columns. With $\delta_p(z)=\ind{G(p)=z}-P(z)$ for $p\in\nset k^2$,
\[
\Ex_w\sum_z(\eP_G(z)-P(z))^2=k^{-4}\sum_{p,p'}\sum_z\Ex_w\delta_p(z)\delta_{p'}(z).
\]
The inner sum vanishes when $p,p'$ differ in both coordinates and equals
$\sum_z\Pr_w(G(p)=G(p')=z)-\sum_zP(z)^2\le1$ otherwise; at most $2k^3$ pairs share a row or a column,
so this term is at most $2/k$. For a word $v$ of length $k$ and $z=(x,y)$ put $f_a=\ind{v_a=z}$,
$g_b=\ind{v_b^X=x}$, $h_c=\ind{v_c^Y=y}$; the identity
$\sum_{a,b,c,d}(f_af_b-2f_ag_bh_c+g_ag_bh_ch_d)=(k\sum_af_a-\sum_bg_b\sum_ch_c)^2$ gives
$e(\eP_v)=k^{-4}\sum_z\sum_{a,b,c,d}\lambda_z(v;a,b,c,d)$, where $\lambda_z$ is the line combination
evaluated on $v$. Always $\sum_z\lambda_z\le2$. Under the line equation, distinct $a,b,c,d$ contribute zero in
expectation; the other quadruples satisfy one of six equalities, so there are at most $6k^3$ of them,
and $\Ex_we\le12/k$ on each line. Passing the linear test at order $k$ thus gives
$\Ex_wD(G)\le2/k+12/k+12/k=26/k$. Under the line bounds, fix a product table $Q$ and the first
coordinates $u$ of an independent word of law $Q$; with $a_i(x)=\ind{u_i=x}-k^{-1}\sum_j\ind{u_j=x}$
the error of the empirical product at $(x,y)$ is $k^{-1}\sum_ia_i(x)\ind{v_i^Y=y}$. The second
coordinates are independent of $u$ with law $Q_Y$ and $\sum_ia_i(x)=0$, so its conditional second
moment is $k^{-2}(Q_Y(y)-Q_Y(y)^2)\sum_ia_i(x)^2\le k^{-2}Q_Y(y)\sum_ia_i(x)^2$; summing and using
$\sum_{x,i}a_i(x)^2\le k$ gives $S_Qe(\eP_\cdot)\le1/k$. Every line then has $\Ex_we\le1/k$, and
$\Ex_wD(G)\le2/k+1/k+1/k=4/k$. In both cases some grid of positive weight, hence supported, has $D(G)$
at most the mean.

Step 4 (correcting a grid). Let $G$ have side $k\ge1$, $D(G)\le u$ and $s=\sqrt{du}$. Let
$(i,j)$ be uniform on $\nset k^2$ and $Z_0=G(i,j)$, of law $\eP_G$. The coupling of $\eP_G$ and $P$ defined before
\cref{lem:facts} gives a law on $\nset k^2\times(A\times B)$ with uniform first marginal, second coordinate $Z=(X,Y)$ of
law $P$ and $\Pr(Z\ne Z_0)=\TV(\eP_G,P)$; with $C,D$ the natural codes of $i,j$ it is an extension of
$P$ with $I(C;D)=0$, $\sz C,\sz D\le k$ and both records uniform on exactly $k$ values. By continuity
of entropy (\cref{lem:facts}), $M(Q)\le f_d(\dx(Q))$ for every law $Q$. Now $I(X;Y\mid C)$ is the
mean of $M$ of the posterior law of $Z$ given $i$; that posterior has $\dx$ at most $\dx(Q_i)$ plus
three times its $\TV$ from $Q_i$, the posterior of $Z_0$, and these $\TV$ have mean at most
$\Pr(Z\ne Z_0)$. As $f_d$ is monotone and averages below its value at the mean,
$I(X;Y\mid C)\le f_d\bigl(k^{-1}\sum_i\dx(Q_i)+3\TV(\eP_G,P)\bigr)$. By Cauchy--Schwarz
$\TV(Q,R)\le\frac12\sqrt{d\sum_z(Q(z)-R(z))^2}$, so $\TV(\eP_G,P)\le s/2$ and
$k^{-1}\sum_i\dx(Q_i)\le\frac12\sqrt{d\,k^{-1}\sum_ie(Q_i)}\le s/2$. Thus
$I(X;Y\mid C)\le f_d(2s)$, likewise for $D$, and $b\le2f_d(2s)$.

Step 5 (the equivalences). Parts (b) and (c) of \cref{prop:finite-order} are Steps 3 and 4. As $f_d$
is continuous with $f_d(0)=0$, Step 4 turns supported grids with $D(G)\le c/k$ for all large $k$, or,
for every $k\ge1$, a grid of some side with $D(G)\le1/k$, into extensions with $I(C;D)=0$ and $b$
arbitrarily small, which give $T(P)=0$ since $T\le b$. Hence, by Step 3, the linear test at every
order $k\ge4$ gives $T(P)=0$. A covering on any $U,V$ gives label models (\cref{lem:labels}(b)) and
then the linear test at every order (Step 2); this is (ii) and one direction of (i). Conversely,
$T(P)=0$ gives the covering of (i) by Step 1, and the laws of \cref{prop:finite-order}(a), the linear
test at every order and the sharp array tests by \cref{lem:labels}(a) and Steps 2 and 3, whence the
forward directions of (iii), (iv) and (v). If for every $n$ the test passes at some $k>n$, take
$n>26/\xi$; Step 3 gives $D(G)\le26/k<\xi$, so $P$ has small discrepancy and $T(P)=0$.
\end{proof}

\subsection{Equality tested on the components}\label{sec:tests-components}
Applied to the component laws, the criteria of \cref{thm:covering} characterize $E+T=M$; these
equivalences, and the rates of an equal law, are clauses of \cref{thm:equality}. The margin of a
strict law is as follows.

\begin{proposition}\label{prop:component-tests}
Let $P$ be a law on $A\times B$. If $M<E+T$, then $E+\Tinf-M$ is the greatest real $\delta>0$ such
that every extension of $P^n$ has $b\ge n(M-E+\delta)$ for every $n\ge1$.
\end{proposition}

\begin{proof}
By \cref{thm:equality}(a) and $M\le E+\Tinf\le E+T$ (\cref{prop:products}(b)),
strictness means $M<E+\Tinf$; $\delta=E+\Tinf-M$ is admissible as $b\ge T(P^n)\ge n\Tinf$, and an
admissible $\delta$ has $M-E+\delta\le r_n$ for all $n$, while $r_n\to\Tinf$.
\end{proof}

\begin{corollary}\label{cor:power-rates}
Let $P$ be a law and $k\ge1$. Then $r_m(P^k)=k\,r_{mk}(P)$ for every $m\ge1$ and
$\Tinf(P^k)=k\Tinf(P)$. If $M(P)<E(P)+T(P)$, then $M(P^k)<E(P^k)+T(P^k)$, and
$E(P^k)+\Tinf(P^k)-M(P^k)=k\bigl(E(P)+\Tinf(P)-M(P)\bigr)$ is the greatest $\delta$ of
\cref{prop:component-tests} for $P^k$.
\end{corollary}

\begin{proof}
Reindexing words by $\nset m\times\nset k\simeq\nset{mk}$ identifies $P^{mk}$ with $(P^k)^m$, so
$r_m(P^k)=k\,r_{mk}(P)$, and $r_n\to\Tinf$ along $n=mk$. Under strictness $E+r_k\ne M$ by
\cref{thm:equality}(f), while $E(P^k)=kE$, $M(P^k)=kM$ and $T(P^k)\ge k(M-E)$ (\cref{prop:products}); so
$M(P^k)<E(P^k)+T(P^k)$, and \cref{prop:component-tests} for $P^k$ gives the rest.
\end{proof}

If $j\le k$ and $P$ passes the linear test at order $k$, it passes at order $j$: under restriction
to the leading $j\times j$ square every tested event pulls back to the same event at the embedded
positions, and a grid of positive image weight has a supported preimage.

\needspace{10\baselineskip}
\begin{corollary}\label{cor:certificates}
Let $P$ be a law on $A\times B$ and $d=\sz{A\times B}$.
\begin{enumerate}[label=(\alph*)]
\item If $T(P)>0$, there is $N\in\N$ such that $P$ fails the linear test at every order $k>N$.
\item If $k\ge1$ and $P$ passes the linear test at order $k$, then
$T(P)\le2f_d\bigl(2\sqrt{26d/k}\bigr)$.
\item If $T(P)=0$, then for every $k\ge1$ some extension of $P$ has $I(C;D)=0$, $\sz C,\sz D\le k$,
$C$ and $D$ uniform on exactly $k$ values, and $b\le2f_d\bigl(4\sqrt{d/k}\bigr)$.
\item $P$ has a uniform gap if and only if some component law $P_j$ fails the linear test at some
order $k\ge4$.
\end{enumerate}
\end{corollary}

\begin{proof}
Item (a) negates \cref{thm:covering}(iv); (b) and (c) combine \cref{prop:finite-order}(b),
respectively the sharp array tests of \cref{thm:covering}(v), with \cref{prop:finite-order}(c),
monotonicity of $f_d$ (\cref{lem:facts}(c)), $T\le b$ and $2\sqrt{4d/k}=4\sqrt{d/k}$. For (d), a
uniform gap means $M<E+T$ (\cref{thm:equality}) and $M\le E+T$ always; negate the equivalence of
\cref{thm:equality} between $E+T=M$ and all linear tests of every component law.
\end{proof}

Already on $\{0,1\}\times\{0,1\}$, the least order at which a law with $T>0$ fails the linear test is not bounded by any function of $d$.

\begin{proposition}\label{prop:no-test-order}
\begin{enumerate}[label=(\alph*)]
\item Let $k\ge2$ be an integer, $0<\rho\le1/(3k)$ and $\eps=(1-\rho)/2$. Then $\Pe$ passes the linear
test at order $k$, and $T(\Pe)>0$.
\item For every $k\ge2$ some law $P$ on $\{0,1\}\times\{0,1\}$ has $T(P)>0$ and passes the linear test
at every order $j\le k$. There is no function $N\colon\N\to\N$ such that every law $P$ on
$\{0,1\}\times\{0,1\}$ with $T(P)>0$ fails the linear test at some order $j\le N(d)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) As $0<\eps<1/2$, $T(\Pe)\ge\Tinf(\Pe)>0$ by \cref{prop:stars}(c) and \cref{prop:products}(b).
Write signs as $\pm1$, and let the grid have entry $(1,0)$ at $(i,j)$ if $A_i=B_j=1$, entry $(0,1)$
if $A_i=B_j=-1$, and $(0,0)$ otherwise, for random signs $A_i,B_j$; all three cells have positive
mass. Put $V=k-k(k-1)\rho\ge(2k+1)/3$, take $a\ge0$ with $a\equiv k\pmod2$ and $a^2\le V<(a+2)^2$, so
that $a\le k-2$, and put $t=(V-a^2)/(4(a+1))\in[0,1)$. Let $\alpha$ be a uniformly random permutation
of a sign vector with $(k+a)/2$ entries $1$, or with $(k+a)/2+1$ such entries with probability $t$,
and $\beta$ an independent copy; let $(\sigma,\tau)$ be uniform signs, independent of them, with
$\Ex[\sigma\tau]=c=k^2\rho/(a+2t)^2$, and $A=\sigma\alpha$, $B=\tau\beta$. Here
$a+2t=(u^2+V-1)/(2u)\ge\sqrt{V-1}$ with $u=a+1$, and $V-1\ge(3V-1)/6\ge k^2\rho$, the last step being
$\rho\le1/(3k)$; so $0\le c\le1$. With $S=2\sum_i\ind{\alpha_i=1}-k$ we have $\Ex S=a+2t$ and
$\Ex S^2=V$, so $\Ex\alpha_i=(a+2t)/k$ and $\Ex\alpha_i\alpha_{i'}=(V-k)/(k(k-1))=-\rho$ for $i\ne i'$.
Hence all odd moments of $(A_i,A_{i'},B_j,B_{j'})$ vanish, $\Ex A_iB_j=\rho$,
$\Ex A_iA_{i'}=\Ex B_jB_{j'}=-\rho$ and $\Ex A_iA_{i'}B_jB_{j'}=\rho^2$ for $i\ne i'$, $j\ne j'$. These
moments give each entry the law $\Pe$ and, by a check of the sixteen sign patterns, the pair of
entries at $(i,j)$ and $(i',j')$ the law $\Pe\otimes\Pe$. Given $A_i$, the signs $B$ are exchangeable;
split each probability in the line equation along row $i$ according to $A_i$. If $A_i=1$, the row has $\ell^Y=0$ and $\ell^X_b=1$ exactly when $B_b=1$, so each line combination
vanishes identically; if $A_i=-1$, it has $\ell^X=0$, the combinations at $(1,y)$ vanish, and the one at $(0,y)$ is
$\Pr(B_a=B_b=s)-2\Pr(B_a=B_c=s)+\Pr(B_c=B_d=s)$ for one sign $s$, which is zero by exchangeability.
Columns are the same, as the entry is symmetric in $A_i$ and $B_j$.
(b) Take $\rho=1/(3k)$ in (a) and restrict to the orders $j\le k$ as before \cref{cor:certificates}. If $N$ existed, the law
of (a) for $k=\max(2,N(4))$, where $d=4$, would contradict it.
\end{proof}

\section{Special supports, obstructions and examples}\label{sec:special}

\subsection{Stars, cycles and disjoint supports}\label{sec:stars}

Without four-cycles, the condition $T(P_j)=0$ of \cref{thm:equality} becomes an explicit test, which decides the bit law and the sign of $\Ginf$.

\begin{definition}\label{def:star}
Let $P$ be a table on $A\times B$. Its support is \emph{four-cycle-free} if there are no $x\ne x'$ in
$A$ and $y\ne y'$ in $B$ with $P(x,y),P(x,y'),P(x',y),P(x',y')>0$. The table $P$ satisfies the
\emph{star criterion} if there are $x\in A$ and $y\in B$ with $P(x,y)>0$ such that every cell $z$ with
$P(z)>0$ has $z_1=x$ or $z_2=y$, and $\sqrt{\Pr_P(Y\ne y)}+\sqrt{\Pr_P(X\ne x)}\le1$.
\end{definition}

\begin{proposition}\label{prop:stars}
\begin{enumerate}[label=(\alph*)]
\item Let $P$ be a law on $A\times B$ with four-cycle-free support. Then $T(P)=0$ if and only if $P$
satisfies the star criterion, if and only if some extension of $P$ has $\sz C\le2$, $\sz D\le2$ and
$b=0$. Each of $E+T=M$ and $E+\Tinf=M$ holds if and only if $P_j$ satisfies the star criterion for
every component $j$ of $P$.
\item Let $n\ge3$ and let $P$ be a law on $\nset n\times\nset n$ with $P(i,j)>0$ if and only if
$j=i$ or $j=(i+1)\bmod n$. Then $P$ has a uniform gap.
\item Let $0<\eps<1$. For $P=\Pe$, $E+T=M$ holds if and only if $\eps\ge1/2$, and so does
$E+\Tinf=M$. If $\eps<1/2$, then $\Tinf(\Pe)>0$, $\Vinf<E(\Pe)$ and $\Ginf>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
A \emph{vertex} is a row or a column. Let $P$ be as in (a) with $T(P)=0$, and for laws $Q$ vanishing
off its support let $a(Q)$ be the least mass outside one vertex. Then $e(Q)\le2M(Q)$ by
$\sum c_i^2\le(\sum\abs{c_i})^2$ and \cref{lem:facts}(a), and $e(Q)=0$ forces $a(Q)=0$, as a product
law whose marginals both have two points or more charges a four-cycle; so for each $\eta>0$ compactness
gives $\gamma>0$ with $a\le\eta+e/\gamma$. In an extension, vertices $V,W$ minimizing $a$ at the
posteriors of $Z$ given $C$ and given $D$ have $\Pr(Z\notin V)+\Pr(Z\notin W)\le2\eta+2b/\gamma$, and
the law of $(V,W)$ is within $\TV$ distance $\sqrt{b/2}$ of the product of its marginals. For a law
$\nu$ of a triple $(Z,V,W)$ of a cell and two vertices put
$\delta(\nu)=\Pr_\nu(Z\notin V)+\Pr_\nu(Z\notin W)+2\TV(\nu_{VW},\nu_V\otimes\nu_W)$, a continuous
function of $\nu$. Choosing $\eta$ small and then an extension with $b$ small, we find laws $\nu$ with
$\nu_Z=P$ and $\delta(\nu)$ arbitrarily small. These laws form a compact set, on which $\delta$ attains
its minimum, so the minimum is $0$; a minimizer gives random vertices $V,W$, independent with laws
$\alpha,\beta$, and $Z\in V\cap W$ almost surely.

If $\alpha(v),\beta(w)>0$, some positive cell lies in $v$ and in $w$; so two such rows, or columns,
are equal, and such a row $x$ and column $y$ have $P(x,y)>0$. If $\alpha$ charges rows $x_1\ne x_2$,
every vertex charged by $\beta$ is a column meeting both, hence unique by four-cycle-freeness, and it
contains every positive cell, which lies in a vertex charged by $\beta$; then any positive cell $(x,y)$ satisfies the criterion, as $\Pr_P(Y\ne y)=0$.
The cases of two columns, of $\beta$, and of no row or no column are alike. Otherwise $\alpha$ and
$\beta$ charge the same single row $x_1$ and column $y_1$, $P(x_1,y_1)>0$, and the support lies in
their union. On $\{Y\ne y_1\}$ both $V,W$ are the row, on $\{X\ne x_1\}$ both are the column; with
$r=\alpha(x_1)$, $s=\beta(x_1)$ this gives $\Pr_P(Y\ne y_1)\le rs$, $\Pr_P(X\ne x_1)\le\alpha(y_1)\beta(y_1)\le(1-r)(1-s)$, and
$\sqrt{rs}+\sqrt{(1-r)(1-s)}\le\frac{r+s}2+\frac{2-r-s}2=1$.

Conversely let $(x_0,y_0)=c$ be as in the criterion, $t=\sqrt{\Pr_P(Y\ne y_0)}$, $v=\Pr_P(X\ne x_0)$;
then $v\le(1-t)^2$ and $P(c)=1-t^2-v$. On $(A\times B)\times\{0,1\}^2$ put $\mu(z,1,1)=P(z)$ if
$z_2\ne y_0$, $\mu(z,0,0)=P(z)$ if $z_1\ne x_0$, $\mu(c,1,0)=\mu(c,0,1)=t(1-t)$,
$\mu(c,0,0)=(1-t)^2-v$, and $\mu=0$ elsewhere. The cell marginal is $P$, and the bits $C,D$ are
independent with $\Pr(C=1)=\Pr(D=1)=t$. On positive atoms $C=1$ forces $X=x_0$ and $C=0$ forces
$Y=y_0$, so $I(X;Y\mid C)=0$; likewise for $D$. Hence $b=0$ with $\sz C,\sz D\le2$, and $T=0$. Positive cells of $P_j$ are
positive in $P$, so the second assertion follows from the first and \cref{thm:equality}.

(b) The support is connected through $(i,i),(i,i+1),(i+1,i+1)$; a four-cycle on rows $x\ne x'$ gives
$\{x,x+1\}=\{x',x'+1\}$, so $x=x+2$; and a cell $(x_0,y_0)$ as in the criterion would put
$(x_0+1,x_0+1)$ and $(x_0+1,x_0+2)$ into column $y_0$, which is absurd. So $T\ne0$ by (a). The support being
connected, $P$ is its only component law, so $E+\Tinf\ne M$ by \cref{thm:equality}(a); hence
$M<E+\Tinf\le E+T$ by \cref{prop:products}(b), and \cref{thm:equality}(c) gives the gap. (c) The support $\{00,01,10\}$ is connected and four-cycle-free, and only $00$ can
satisfy the criterion, which there reads $2\sqrt{(1-\eps)/2}\le1$. For $\eps\ge1/2$, $T=\Tinf=0$ and
$E=M$ by $E\le M\le E+T$; for $\eps<1/2$, as in (b), $M<E+\Tinf\le E+T$, so $\Tinf>M-E\ge0$,
$\Vinf<E$, and $\Ginf=(E-\Vinf)/(\eps L)>0$ as $L>0$.
\end{proof}

\begin{proposition}\label{prop:disjoint}
Let $P$ be a law on $A\times B$. A table $Q$ on finite sets $A'\times B'$ has \emph{disjoint rows}
if there are $x,x'\in A'$, each with a positive cell in its row, such that no $y\in B'$ has
$Q(x,y)>0$ and $Q(x',y)>0$.
\begin{enumerate}[label=(\alph*)]
\item Let $x,x'\in A$ be such that no $y\in B$ has $P(x,y)>0$ and $P(x',y)>0$, and let
$p=\sum_yP(x,y)\cdot\sum_yP(x',y)$. Then $p^2/6\le T(P)$, and every extension of $P$ satisfies
$p\le2\sqrt{I(X;Y\mid C)/2}+2\sqrt{I(X;Y\mid D)/2}+2\sqrt{I(C;D)/2}$.
\item Assertion (a) holds with $\tp P$ in place of $P$.
\item If $P$ has connected support and $P$ or $\tp P$ has disjoint rows, then $P$ has a uniform gap.
\item If $P_j$ or $\tp{P_j}$ has disjoint rows for some component $j$ of $P$, then $P$ has a uniform
gap.
\item Let $j$ be a component of $P$. If $x,x'\in A$ are such that no $y\in B$ has $P_j(x,y)>0$ and
$P_j(x',y)>0$, then $T(P)\ge H(J)+w_j\bigl(\sum_yP_j(x,y)\cdot\sum_yP_j(x',y)\bigr)^2/6$. If $y,y'\in B$
are such that no $x\in A$ has $P_j(x,y)>0$ and $P_j(x,y')>0$, then
$T(P)\ge H(J)+w_j\bigl(\sum_xP_j(x,y)\cdot\sum_xP_j(x,y')\bigr)^2/6$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $f=\Pr(X=x\mid C)$ and $g=\Pr(X=x'\mid D)$, of means the two row masses. As $0\le f,g\le1$,
\cref{lem:facts}(a) and Jensen's inequality give $\Ex f\,\Ex g\le\Ex fg+2\sqrt{I(C;D)/2}$. As
$fg\le f\ind{P(x,Y)=0}+g\ind{P(x',Y)=0}$ and on $\{P(x,Y)=0\}$ the value $f$ is the drop of
$\Pr(X=x\mid\cdot)$ from $C$ to $(C,Y)$, the same two facts bound $\Ex fg$ by
$2\sqrt{I(X;Y\mid C)/2}+2\sqrt{I(X;Y\mid D)/2}$. This is the second inequality of (a); with $u,v,w$ its
three roots, $p^2\le4(u+v+w)^2\le12(u^2+v^2+w^2)=6b$ gives the first. (b) is (a) for $\tp P$, and
$T(\tp P)=T(P)$; so disjoint rows of $P$ or $\tp P$ give $T(P)\ne0$, and (c) follows as
\cref{prop:stars}(b). Under (d), $T(P_j)\ne0$, so $M<E+T$ by \cref{thm:equality}(a) and
\cref{prop:products}(b), and \cref{thm:equality}(c) gives the gap. For (e), $T(P)=H(J)+\sum_iw_iT(P_i)$
by \cref{prop:components}, with nonnegative terms, and (a), (b) for the law $P_j$ bound $T(P_j)$.
\end{proof}

\subsection{Exact entropy ratios at prescribed entanglement}\label{sec:ratios}

This section determines which triples $(H(X),H(Y),M)$ occur, up to a common factor, with a
prescribed value of $E$, and the region of entropy ratios at which $E=M$.

\begin{definition}\label{def:realization}
Let $x,y,z\in\R$ and let $p$ be a property of laws on the sets $\nset i\times\nset j$, $i,j\in\N$.
The triple $(x,y,z)$ is \emph{realized with} $p$ if for some $i,j\in\N$ there is a law $P$ on
$\nset i\times\nset j$ with $H_P(X)=x$, $H_P(Y)=y$, $M(P)=z$ and $p(P)$; the \emph{ray} of
$(x,y,z)$ is realized with $p$ if $(cx,cy,cz)$ is realized with $p$ for some real $c>0$. For a table
$P$ put $M_{\min}(P)=\min\bigl(M(P),H_P(X)-M(P),H_P(Y)-M(P)\bigr)$. The \emph{ratio region} $\Rar$ is the
set of $(u,v)\in\R^2$ with $0<u<1$ and $\max(u,1-u)\le v\le1$ for which some $i,j\in\N$ and some law
$P$ on $\nset i\times\nset j$ satisfy $H_P(X)+H_P(Y)>0$, $u=H_P(X)/(H_P(X)+H_P(Y))$,
$v=H_P(X,Y)/(H_P(X)+H_P(Y))$ and $E(P)=M(P)$.
\end{definition}

\begin{theorem}\label{thm:ratios}
Let $x,y,z,t,u,v\in\R$.
\begin{enumerate}[label=(\alph*)]
\item $\bigl[\exists c>0:\ (cx,cy,cz)\text{ is realized with }E=ct\bigr]$ if and only if
$0\le t\le z\le\min(x,y)$ and either $t=0$ or $t<\min(x,y)-z$.
\item If $z>0$, the ray of $(x,y,z)$ is realized with $E=M$ if and only if $2z<\min(x,y)$.
\item If $0\le z\le\min(x,y)$, the ray of $(x,y,z)$ is realized with $E=M_{\min}$ if and only if
$(x-z)(y-z)=0$ or $z<\min(x-z,y-z)$.
\item $(u,v)\in\Rar$ if and only if $0<u<1$ and $1-\min(u,1-u)/2<v\le1$.
\item If $0\le z\le\min(x,y)$ and
$0\le t\le\min\bigl(z,\max(0,\min(x-z,y-z)-8\log2)\bigr)$, then $(x,y,z)$ is realized with $E=t$.
\item If $0\le t\le z$ and $t<\min(x,y)-z$, then $(cx,cy,cz)$ is realized with $E=ct$ for every real
$c\ge8\log2/(\min(x,y)-z-t)$.
\item If $s\in\N$, $s\ge4$ and $0\le t\le(s-3)\log2$, then $(2s\log2,2s\log2,t)$ is realized with
$E=t$.
\end{enumerate}
\end{theorem}

\begin{definition}\label{def:spectral}
A table $P$ on $A\times B$ \emph{passes the bilinear test} if
$\sum_{(x,y)}P(x,y)f(x)g(y)\le1$ for all $f\colon A\to\R$ and $g\colon B\to\R$ with $f,g\ge0$,
$\sum_xf(x)^{3/2}=\sz A$ and $\sum_yg(y)^{3/2}=\sz B$. For $S\colon A\times B\to\R$ and
$f\colon A\to\C$, $g\colon B\to\C$ put $S(f,g)=\sum_{x}\sum_{y}S(x,y)f(x)g(y)$; $S$ has the
\emph{spectral bound} $s\in\R$ if $\abs{S(f,g)}^2\le s\sum_x\abs{f(x)}^2\sum_y\abs{g(y)}^2$ for all
such $f,g$. For $D\colon A\times A\to\R$ and $d\in\R$ the \emph{centred matrix} is
$D(x,y)-d/\sz A$ and the \emph{regular law} is the table $D(x,y)/(\sz A\,d)$ on $A\times A$.
\end{definition}

\needspace{10\baselineskip}
\begin{proposition}\label{prop:bilinear}
\begin{enumerate}[label=(\alph*)]
\item If a law $P$ on $A\times B$ passes the bilinear test, then $E(P)=M(P)$.
\item Let $A$ be a nonempty finite set, $D\colon A\times A\to\R$ with values in $\{0,1\}$ and all
row and column sums equal to $d>0$, and $l\ge0$ such that the centred matrix has the spectral bound
$l^2$ and $8\sz A\,l^2\le d^3$. Then the regular law $Q$ passes the bilinear test and
$E(Q)=M(Q)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Interpolation and moments. Put $\sigma(f)=\sum_i\abs{f_i}^{3/2}$. Let $S$ have
$\max_{x,y}\abs{S(x,y)}\le1$ and the spectral bound $s\ge0$ and let $f,g$ be real. For real $r$ put
$\phi_r(\zeta)=r\exp\bigl((\tfrac12-\tfrac34\zeta)\log\abs r\bigr)$, so that
$\abs{\phi_r(\zeta)}=\abs r\exp\bigl(\log\abs r\,(\tfrac12-\tfrac34\Re\zeta)\bigr)$ and
$\phi_r(2/3)=r$. The entire function $F(\zeta)=S(\phi_f(\zeta),\phi_g(\zeta))$ is bounded on
$0\le\Re\zeta\le1$ by $\abs{S(f',g')}\le\sum\abs{f'_x}\sum\abs{g'_y}$. On $\Re\zeta=0$,
$\abs{\phi_r}=\abs r^{3/2}$ and $\abs F\le\sigma(f)\sigma(g)$; on $\Re\zeta=1$,
$\abs{\phi_r}^2=\abs r^{3/2}$ and $\abs F^2\le s\,\sigma(f)\sigma(g)$. Hadamard's three lines theorem
at $\Re\zeta=2/3$ gives $\abs{S(f,g)}\le(\sigma(f)\sigma(g))^{1/3}(s\,\sigma(f)\sigma(g))^{1/3}$, the
interpolation bound $\abs{S(f,g)}^3\le s\,\sigma(f)^2\sigma(g)^2$. Now let $f\ge0$ on $N\ge1$
points with $\sum f_i^{3/2}=N$ and mean $a$. Summing $3f_i\le2f_i^{3/2}+1$, that is
$(\sqrt{f_i}-1)^2(2\sqrt{f_i}+1)\ge0$, gives $0\le a\le1$. With $t=\sqrt a$, $r_i=\sqrt{f_i}$,
$\alpha_i=(r_i-t)^2(r_i+t/2)$ and $\beta_i=(r_i+t)^2/(r_i+t/2)$ ($\beta_i=0$ if $r_i=t=0$) we have $(f_i-a)^2=\alpha_i\beta_i$,
and the Cauchy--Schwarz inequalities $(\sum\abs{f_i-a}^{3/2})^2\le\sum\alpha_i\sum\beta_i\abs{f_i-a}$
and $(\sum\beta_i\abs{f_i-a})^2\le\sum\alpha_i\sum\beta_i^3$ give
$\sigma(f-a)^4\le(\sum\alpha_i)^3\sum\beta_i^3$, where $\sum\alpha_i=N(1-t^3)$ by
$\alpha_i=r_i^3-\frac32tr_i^2+\frac12t^3$. For $r\ge0$ and $0\le t\le1$,
\[
81(r+t)^6\le512(r^3+2t^3)(r+t/2)^3,\qquad
(1-t^3)^3\cdot\tfrac{512}{81}(1+2t^3)\le\bigl(2(1-t^4)\bigr)^3:
\]
after the substitution $r=t+u$ or $t=r+u$ in the first, and $t=1/(1+u)$ in the second (which at $t=0$ reads $512/81\le8$),
with $u\ge0$ and positive denominators cleared, each difference is a polynomial with nonnegative
coefficients. The first gives $\sum\beta_i^3\le\frac{512}{81}N(1+2t^3)$, and the second the
moment bound $\sigma(f-a)^4\le N^4\bigl(2(1-a^2)\bigr)^3$.

Proof of (b). Let $N=\sz A$ and $S$ the centred matrix; $0<d=\sum_yD(x,y)\le N$ gives
$\max_{x,y}\abs{S(x,y)}\le1$. Let $f,g\ge0$ with $\sum f^{3/2}=\sum g^{3/2}=N$ and means $a,a'$. As $S$ has zero row
and column sums, $w=S(f-a,g-a')=S(f,g)=D(f,g)-Nd\,aa'$, and the two bounds give
\[
w^6\le l^4\sigma(f-a)^4\sigma(g-a')^4\le N^6(8Nl^2)^2\bigl((1-a^2)(1-a'^2)\bigr)^3
\le N^6d^6(1-aa')^6,
\]
by $8Nl^2\le d^3$ and $(1-a^2)(1-a'^2)\le(1-aa')^2$, that is $(a-a')^2\ge0$. As $1-aa'\ge0$,
$w\le Nd(1-aa')$, so $\sum Q(x,y)f(x)g(y)=D(f,g)/(Nd)\le1$. Being nonnegative with row sums $1/N$,
$Q$ is a law, and (a) gives $E(Q)=M(Q)$.

Proof of (a). Let $Q$ be a law vanishing where $P$ vanishes, put $f_Q(x)=(\sz A\,Q_X(x))^{2/3}$ and $g_Q(y)=(\sz B\,Q_Y(y))^{2/3}$, so that
$\sum f_Q^{3/2}=\sz A$ and $\sum g_Q^{3/2}=\sz B$, and $R(x,y)=P(x,y)f_Q(x)g_Q(y)$. Then $R>0$ wherever
$Q>0$ and $\sum_{Q>0}Q\cdot(R/Q)\le\sum R\le1$, so concavity of the logarithm gives
$\sum_zQ(z)\log(Q(z)/R(z))\ge0$. Expanding $\log R$ and multiplying by $3$,
\[
2H_Q(X)+2H_Q(Y)-3H_Q(X,Y)\ge2\log\sz A+2\log\sz B+3\sum_zQ(z)\log P(z),
\]
and $H_P(X)\le\log\sz A$, $H_P(Y)\le\log\sz B$ give $g(Q)\ge2H_P(X)+2H_P(Y)+3\sum_zQ(z)\log P(z)$
for the objective $g$ in the proof of \cref{prop:minimum}. For an extension, with $w_j,Q_j$ as there, $\sum_jw_jQ_j=P$ gives $\sum_jw_j\sum_zQ_j(z)\log P(z)=-H_P(X,Y)$, so
$\Acost(W)\ge2H_P(X,Y)-H_P(X)-H_P(Y)+2H_P(X)+2H_P(Y)-3H_P(X,Y)=M(P)$. A constant record gives $E\le M$.
\end{proof}

\noindent Under the hypotheses of \cref{prop:bilinear}(b), with $Q_X(x)=\sum_yQ(x,y)$ and
$Q_Y(y)=\sum_xQ(x,y)$, every $g\colon A\to\R$ satisfies
\[
\Bigl(\sum_xQ_X(x)\Bigl\lvert\frac{\sum_yQ(x,y)g(y)}{Q_X(x)}\Bigr\rvert^3\Bigr)^{1/3}
\le\Bigl(\sum_yQ_Y(y)\abs{g(y)}^{3/2}\Bigr)^{2/3}.
\]
Indeed, with $N=\sz A$, $Q_X=Q_Y=1/N$ and the quotient is $h(x)=\sum_yD(x,y)g(y)/d$, so
$\abs h\le\sum_yD(x,y)\abs g/d$. Let $c=\sum\abs h^3/N$ and $a=\sum\abs g^{3/2}/N$. If $c>0$, then
$a>0$, as $g=0$ forces $h=0$, and testing $Q$ with $(\abs h/c^{1/3})^2$ and $\abs g/a^{2/3}$ gives
$c^{1/3}/a^{2/3}\le\sum_{x,y}Q(x,y)(\abs{h(x)}/c^{1/3})^2\abs{g(y)}/a^{2/3}\le1$, so
$c^{1/3}\le a^{2/3}$, which is the display; for $c=0$ the display is trivial.

\begin{proposition}\label{prop:record-test}
Let $P$ be a law on $A\times B$. Every extension of $P$ with record $W$ satisfies
$\Acost(W)-M(P)=3I(W;X,Y)-2I(W;X)-2I(W;Y)$. Hence $E(P)=M(P)$ if and only if
$2I(W;X)+2I(W;Y)\le3I(W;X,Y)$ for every extension of $P$ with record $W$.
\end{proposition}

\begin{proof}
Written through joint entropies, $\Acost(W)$ and $3I(W;X,Y)-2I(W;X)-2I(W;Y)+I(X;Y)$ both equal
$2H(W,X)+2H(W,Y)-3H(W,X,Y)-H(W)+2H(X,Y)-H(X)-H(Y)$, and $I(X;Y)=M(P)$. As $E\le M$ and $E$ is the
infimum of $\Acost(W)$, $E=M$ holds if and only if $\Acost(W)\ge M$ for every extension.
\end{proof}

\noindent Earlier spectral lower bounds for $E$ on uniform edges of biregular graphs lose an additive
term: $E\ge\min(M,2\log(\lambda_1/\lambda_2))-3\log2$ when $\lambda_2>0$ in
\cite[Theorem~5.1]{LiSpectral26}, and the same minimum up to $O(\log H(X,Y))$, for at least three
edges and $M>\log2$, in \cite[Theorem~7.1.C]{MR26}. Under the hypotheses of \cref{prop:bilinear}(b)
the conclusion is exact. Nair shows that for $p\ge1$ the hypercontractivity parameter at $p$ of a
finite pair with positive marginals equals the supremum, over finite $U$ with $I(U;X,Y)>0$, of $I(U;Y)/(pI(U;X,Y)-(p-1)I(U;X))$
\cite[Theorem~1, p.~2]{Nair14}; Beigi and Gohari write the region of pairs $(l_1,l_2)$ with
$l_1I(X;U)+l_2I(Y;U)\le I(X,Y;U)$ for every $U$ and its norm form
$\Ex[f(X)g(Y)]\le\nrm f_{1/l_1}\nrm g_{1/l_2}$ \cite[Example~4 and Theorem~5, p.~12]{BG16}, whose
defining inequality at $l_1=l_2=2/3$ is that of \cref{prop:record-test} divided by $3$; and
Matveev shows that for a uniform law on a homogeneous bipartite graph the shape at
$(1-1/p,1-1/q)$ equals the logarithm of the $(p,q)$ norm of its incidence form, for all
$p,q\in[1,\infty]$ \cite[Theorem~5.1.A, p.~17]{Matveev26}.

\begin{proof}[Proof of \cref{thm:ratios}]
Clause (g). Finite laws are renumbered onto $\nset i\times\nset j$. Let $K$ be a field with $q=2^s\ge16$ elements and $L\subseteq K$ a set of eight
elements. For $b\in K$ and $x,y\in K^2$ let $I_b(x,y)=1$ if $y_2=x_1y_1+x_2+b$ and $0$ otherwise,
and $D=\sum_{b\in L}I_b$. Only $b=y_2-x_1y_1-x_2$ contributes at $(x,y)$, so $D$ has values in
$\{0,1\}$, and each row and column of $I_b$ has $q$ ones, so $d=8q$. For fixed $y_1$ the ones of
rows $x,x'$ meet iff $(x_1-x'_1)y_1=x'_2-x_2$, so
$\sum_yI_b(x,y)I_b(x',y)$ is $q$, $0$ or $1$ according as $x=x'$, $x\ne x'$ with $x_1=x'_1$, or
$x_1\ne x'_1$. Hence $\kappa_b=I_b-1/q$ has $\sum_y\kappa_b(x,y)\kappa_b(x',y)=q\ind{x=x'}-\ind{x_1=x'_1}$,
and for real $f$ on $K^2$,
\[
\sum_y\Bigl(\sum_x\kappa_b(x,y)f(x)\Bigr)^2=q\sum_xf(x)^2-\sum_{x_1}\Bigl(\sum_{x_2}f(x_1,x_2)\Bigr)^2
\le q\sum_xf(x)^2.
\]
Applied to real and imaginary parts, with the Cauchy--Schwarz inequality in $y$, this gives
$\kappa_b$ the spectral bound $q$. The centred matrix of $D$ is
$\sum_{b\in L}\kappa_b$, as $d/q^2=8/q$, and by the Cauchy--Schwarz inequality over $L$ it has the
spectral bound $64q=l^2$; moreover $8q^2l^2=(8q)^3=d^3$. By \cref{prop:bilinear}(b) the regular law
$Q$ passes the bilinear test. So does the uniform law $U=1/q^4$, as $\sum Ufg$ is the
product of the means, which lie in $[0,1]$; hence so does $R_\gamma=\gamma Q+(1-\gamma)U$ for $\gamma\in[0,1]$, and
$E(R_\gamma)=M(R_\gamma)$ by \cref{prop:bilinear}(a). Both marginals of $R_\gamma$ are uniform, so
$H(X)=H(Y)=2\log q=2s\log2$. As $R_0$ and $R_1$ are uniform on $q^4$ and on $8q^3$ cells, the
entropy $H_{R_\gamma}(X,Y)$ moves continuously from $4\log q$ to $\log(8q^3)$, and since
$t\le(s-3)\log2=\log(q^2)-\log(8q)$ some $\gamma$ has $H_{R_\gamma}(X,Y)=4\log q-t$, that is
$M(R_\gamma)=E(R_\gamma)=t$.

Additive realizations. Write $\langle x,y,z;t\rangle$ for \enquote{$(x,y,z)$ is realized with
$E=t$}. Every $x\ge0$ is the entropy of a law on a finite set: with $n=\ce{x/\log2}+1$, a binary law of entropy
$x/n\le\log2$ exists by continuity of $h$ on $[0,1/2]$, and $n$ independent copies have entropy $x$.
By the additivity of entropies and of $E$ (\cref{prop:products}(a)) on products,
$\langle x,y,z;t\rangle$ and $\langle x',y',z';t'\rangle$ give
$\langle x+x',y+y',z+z';t+t'\rangle$. The law of $(V,V)$ with $H(V)=z\ge0$ gives
$\langle z,z,z;0\rangle$, since $0\le E\le H(X\mid Y)=0$ (record $W=X$), and a product law gives
$\langle x,y,0;0\rangle$ for $x,y\ge0$, since $0\le E\le M=0$. Hence
$\langle x,y,z;0\rangle$ whenever $0\le z\le\min(x,y)$. If $t>0$, take $n=\ce{t/\log2}$ and
$s=n+3\ge4$; then $t\le n\log2=(s-3)\log2$ and $(n-1)\log2<t$, so (g) gives
$\langle u,u,t;t\rangle$ with $u=2s\log2$ and $u-t<t+8\log2$. Adding
$\langle x-u,y-u,z-t;0\rangle$ gives $\langle x,y,z;t\rangle$ whenever $t\le z$,
$u-t\le x-z$ and $u-t\le y-z$.

Clauses (e), (f) and (a). In (e), $t>0$ forces
$t\le\min(x-z,y-z)-8\log2$, so $u-t<t+8\log2\le\min(x-z,y-z)$. In (f), $c>0$ and
$c(\min(x,y)-z-t)\ge8\log2$, so (e) applies to $(cx,cy,cz)$ and $ct$. In (a), sufficiency is
(e) with $c=1$ for $t=0$ and (f) for $t>0$. Conversely let a law $P$ have
$(H_P(X),H_P(Y),M,E)=(cx,cy,cz,ct)$. A constant record gives
$0\le E\le M\le\min(H_P(X),H_P(Y))$, and the records $W=X$ and $W=Y$ give $E\le H_P(X)-M$ and $E\le H_P(Y)-M$. If $t>0$,
both conditional entropies are positive and \cref{lem:spread}(a) gives
$E<\min(H_P(X),H_P(Y))-M$; divide by $c$.

Clauses (b), (c) and (d). They are cases of (a). A ray realized with $E=M$ is (a) with $t=z$;
for $z>0$ its condition reads $z<\min(x,y)-z$, that is $2z<\min(x,y)$. For $0\le z\le\min(x,y)$, a
ray realized with $E=M_{\min}$ is (a) with $t=\min(z,x-z,y-z)\in[0,z]$; here $t=0$ exactly when $z=0$
or $(x-z)(y-z)=0$, and for $t>0$ the condition $t<\min(x-z,y-z)$ holds exactly when
$t=z<\min(x-z,y-z)$; as $z=0<\min(x-z,y-z)$ when $z=0$ and $(x-z)(y-z)\ne0$, this is (c). For (d),
a law with $E=M$ and $\Sigma=H_P(X)+H_P(Y)>0$ has $(H_P(X),H_P(Y),M,E)=\Sigma(u,1-u,1-v,1-v)$ for its
ratios $u,v$, and conversely a law with these values for some $\Sigma>0$ has ratios $u,v$. So for
$0<u<1$, $(u,v)\in\Rar$ exactly when (a) holds for $(u,1-u,1-v,1-v)$, that is, when
$0\le1-v\le\min(u,1-u)$ and either $v=1$ or $2(1-v)<\min(u,1-u)$, which is $1-\min(u,1-u)/2<v\le1$
and implies the condition $\max(u,1-u)\le v\le1$ of the definition of $\Rar$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Is there a law $P$ on $\{0,1\}\times\{0,1\}$ with $T(P\otimes P)<2T(P)$?
\item Is there a law $P$ on a finite product $A\times B$ such that for every $k\ge1$ the supremum of
$\Delta$ over the extensions of $P$ with both record sizes at most $k$ is strictly less than
$M(P)-T(P)$?
\item Is there a law $P$ with $\Tinf(P)<T(P^m)/m$ for every $m\ge1$?
\item If $T(P)=0$, is there an independent covering of $P$ in the sense of \cref{def:covering} on two
finite sets with their discrete $\sigma$-algebras?
\end{enumerate}

\needspace{10\baselineskip}
\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:equality}, for the numbered statements of \cref{sec:tests} and for
\cref{prop:disjoint} they are declarations of batch \texttt{B0185} of \cite{clarelab2026math} at
commit \texttt{\StrLeft{\revB}{8}} and of the Lake project \texttt{papers/P0064/lean-covering} of
\cite{li2026math}, together with declarations of batch \texttt{B0184} and of the Lake project
\texttt{papers/P0064/lean} where a row names them; for \cref{lem:quantize} they are declarations
of batches \texttt{B0184} and \texttt{B0185} at these commits; for all
other numbered statements they are declarations of batch \texttt{B0184} of \cite{clarelab2026math}
at commit \texttt{\StrLeft{\rev}{8}} and of the Lake project \texttt{papers/P0064/lean} of
\cite{li2026math}. The Lean development encodes the cap $\infty$ of \cref{sec:caps} by the natural
number $0$ (\texttt{AdmissibleCap}, \texttt{WithinCap} and \texttt{capMin} in
\texttt{B0184/Statements/Main.lean}), and it indexes rates, suprema and infima over $m\ge1$ by
$m=n+1$ with $n\in\N$.

A path such as \texttt{B0184/Statements/Main.lean} denotes the file
\path{batches/B0184/B0184/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0184}, and the names in it are relative to the namespace \texttt{B0184}. A path such as
\texttt{B0185/Statements/Main.lean} denotes the file \path{batches/B0185/B0185/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the
tag \texttt{B0185}, and the names in it are relative to the namespace \texttt{B0185}. The batch
\texttt{B0185} contains, in its directory \path{batches/B0185/B0184}, unchanged copies of the files of
batch \texttt{B0184} that its files import directly or indirectly; these copies are not listed
separately. A path such as \texttt{P0064/Theorems.lean} denotes the file
\path{papers/P0064/lean/P0064/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0064}. A path such as \texttt{P0064Covering/Theorems.lean} denotes the file
\path{papers/P0064/lean-covering/P0064Covering/Theorems.lean} of \cite{li2026math}, and the names in
it are relative to the namespace \texttt{P0064Covering}. A path such as
\path{Mathlib/Analysis/SpecialFunctions/BinaryEntropy.lean} denotes that file of Mathlib at the
commit \texttt{fc4f59e5} recorded in the manifests of both Lake projects.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:counterexample}] \path{Statements.FiniteCounterexample}, \path{Statements.StrictSubadditivity}, \path{Statements.RegionSeparation}, \path{RegionsSeparate}, \path{R0482}, \path{exists_bounded}, \path{closure_convexHull_subset}, \path{stabilizedRegion_subset}, \path{regionsSeparate_of_lt}, \path{region_separation}, \path{exists_extension_fiber}, \path{Tinf_le_rate}, \path{exists_costT_lt}, \path{T_le}, \path{Tinf_erasure_lt}, \path{thm_strict_subadditivity}, \path{cor_power_point_outside}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{B0184/Region/Separation.lean}, \path{B0184/Region/Fiber.lean}, \path{B0184/Cost/Stabilization.lean}, \path{B0184/Cost/Extension.lean}, \path{B0184/Counter/Small.lean}, \path{P0064/Theorems.lean}, \path{P0064/Midpoint.lean}
\item[\cref{thm:profile}] \path{Statements.BlockProfile}, \path{Statements.LengthProfile}, \path{Statements.UncertaintyGapProfile}, \path{R0483}, \path{thm_block_profile}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{P0064/Theorems.lean}
\item[\cref{def:regions}] \path{Point}, \path{ingletonTriples}, \path{ingletonRegion}, \path{stabilizedRegion}, \path{lowerEnvelope}, \path{square}, \path{convexEnvelope}, in \path{B0184/Statements/Main.lean}
\item[\cref{prop:products}] \path{Statements.ProductsAndStabilization}, \path{Statements.UncertaintyIdentity}, \path{R0476}, \path{E_tensor}, \path{E_tensor_le}, \path{E_tensor_ge}, \path{T_tensor_le}, \path{tendsto_rate}, \path{isLUB_deficitRate}, \path{M_le_E_add_Tinf}, \path{Tinf_le_T}, \path{E_power}, \path{M_power}, \path{T_power_add}, \path{E_add_T_power}, \path{costE_add_costT_ge}, \path{M_le_E_add_T}, \path{markov_terms}, \path{condMutualInfo_nonneg}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{B0184/Cost/Product.lean}, \path{B0184/Cost/Stabilization.lean}, \path{B0184/Cost/Power.lean}, \path{B0184/Cost/Uncertainty.lean}, \path{B0184/Rigidity/Block.lean}, \path{B0184/Finite/Basic.lean}
\item[\cref{def:incidence}] \path{offDiagonal}, \path{offDiagonalDegree}, \path{incidentMass}, \path{incidentCells}, in \path{B0184/Statements/Main.lean}
\item[\cref{prop:incidence}] \path{weighted_incident_bound}, \path{average_incident_bound}, \path{relativeSum}, in \path{B0184/Bound/WeightedLog.lean}, \path{B0184/Bound/Average.lean}
\item[\cref{def:caps}] \path{odds}, \path{OddsAtLeastSixteen}, \path{AdmissibleCap}, \path{WithinCap}, \path{capMin}, \path{cappedDeficit}, \path{CapRetains}, in \path{B0184/Statements/Main.lean}
\item[\cref{thm:alphabet}] \path{Statements.AlphabetGrowth}, \path{R0480}, \path{thm_alphabet_growth}, \path{alphabet_growth}, \path{cap_exists}, \path{cap_loss}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{P0064/Theorems.lean}, \path{B0184/Alphabet/Main.lean}
\item[\cref{cor:cap-exponent}] \path{cor_cap_exponent}, \path{cor_no_common_cap}, in \path{P0064/Caps.lean}
\item[\cref{def:lists}] \path{PositionLists}, \path{PositionLists.deficit}, \path{Bits}, \path{flipAt}, \path{parityData}, \path{parityWeight}, \path{parityDeficit}, \path{atMostOneErasure}, \path{oneErasureProb}, \path{errorShare}, \path{odds}, in \path{B0184/Statements/Main.lean}
\item[\cref{lem:lists}] \path{Statements.PositionListBounds}, \path{R0481}, \path{position_list_bounds}, \path{exists_sphereLists}, \path{exists_sphereLists_sqrt}, \path{exists_layer}, \path{parallelogram_zero}, \path{sphereEmbedding_injective}, \path{sphereLists}, \path{sphereLists_deficit}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{B0184/Lists/Main.lean}, \path{B0184/Lists/Choice.lean}, \path{B0184/Lists/Sphere.lean}, \path{B0184/Lists/SphereBound.lean}
\item[\cref{lem:restriction}] \path{Statements.PositionListBounds}, \path{R0481}, \path{position_list_bounds}, \path{isLaw_parityWeight}, \path{parityDeficit_uniform}, \path{parityDeficit_directed}, \path{deficit_restrict}, \path{law_block}, \path{oneErasureBlock}, \path{oneErasureBlock_deficit}, \path{oneErasure_bound}, \path{exists_restrict_deficit}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{B0184/Lists/Main.lean}, \path{B0184/Lists/Parity.lean}, \path{B0184/Finite/Restriction.lean}, \path{B0184/Lists/Block.lean}, \path{P0064/Corollaries.lean}
\item[\cref{prop:flags}] \path{Statements.PositionListBounds}, \path{R0481}, \path{separate_flags}, \path{position_list_bounds}, \path{PositionLists.flagWeight}, \path{PositionLists.entropy_pair_strings}, \path{PositionLists.entropy_strings_ge}, \path{PositionLists.record}, \path{PositionLists.entropy_string_record_le}, \path{PositionLists.entropy_v_record_le}, \path{PositionLists.entropy_strings_record}, \path{PositionLists.firstRecord}, \path{PositionLists.secondRecord}, \path{PositionLists.entropy_records}, \path{PositionLists.entropy_flags_ge}, \path{PositionLists.deficit_flags}, \path{PositionLists.errorShare_eq}, \path{PositionLists.errorShare_mem}, \path{PositionLists.restricted_cell}, \path{PositionLists.law_conditional}, \path{entropy_binaryMix}, \path{entropy_binaryMix_ge}, \path{binEntropy_le}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{B0184/Lists/Main.lean}, \path{B0184/Lists/Flags.lean}, \path{B0184/Lists/Record.lean}, \path{B0184/Lists/Recovery.lean}, \path{B0184/Lists/Deficit.lean}, \path{B0184/Lists/Conditioning.lean}, \path{B0184/Finite/Binary.lean}, \path{B0184/Counter/Main.lean}
\item[\cref{lem:lengths}] \path{Statements.BlockProfile}, \path{Statements.LengthProfile}, \path{Statements.UncertaintyGapProfile}, \path{Length.fixed_length}, \path{Length.fixed_failure}, \path{Length.tendsto_small}, \path{Length.failure_threshold}, \path{Length.uniform_limit}, \path{Length.normalized_convergence}, \path{Length.gap_limit_zero}, \path{Length.gap_fixed}, \path{Length.ratio_limit}, \path{Length.E_normalized}, \path{cor_fixed_length}, \path{cor_varying_length}, \path{normalized_profile_bound}, \path{tendsto_logScale}, \path{scale_large}, in \path{B0184/Statements/Main.lean}, \path{B0184/Length/Limit.lean}, \path{B0184/Length/Main.lean}, \path{B0184/Length/Convergence.lean}, \path{B0184/Length/Gap.lean}, \path{P0064/Profile.lean}
\item[\cref{cor:least-length}] \path{Length.least_limit}, \path{Length.tendsto_small}, in \path{B0184/Length/Limit.lean}
\item[\cref{def:components}] \path{Adjacent}, \path{component}, \path{components}, \path{componentWeight}, \path{componentLaw}, \path{EachComponent}, \path{componentEntropy}, \path{ConnectedSupport}, \path{UniformUncertaintyGap}, in \path{B0184/Statements/Main.lean}
\item[\cref{thm:equality}] \path{Statements.EqualityCriterion}, \path{Statements.ComponentBounds}, \path{equality_criterion}, \path{R0476}, \path{R0478}, \path{component_Tinf_bound}, \path{component_rigidity}, \path{equality_stabilizes}, \path{equality_of_zero_components}, \path{uniform_gap_iff}, \path{connected_strict}, \path{thm_component_bounds}, \path{thm_block_bound_and_criterion}, \path{Statements.ComponentCriterion}, \path{R0485}, \path{thm_component_criterion}, \path{thm_component_tests}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{B0184/Rigidity/Criterion.lean}, \path{B0184/Cost/Equality.lean}, \path{B0184/Rigidity/Erasure.lean}, \path{P0064/Theorems.lean}, \path{B0185/Statements/Main.lean}, \path{B0185/Verify.lean}, \path{P0064Covering/Theorems.lean}
\item[\cref{prop:minimum}] \path{minimum_card}, \path{realize_card}, \path{Posterior.objective}, \path{Posterior.cost_posterior}, \path{Perturbation.cost_identity}, \path{convex_representation}, \path{compact_convexHull}, \path{Posterior.face}, \path{Posterior.point}, \path{Posterior.line}, \path{Posterior.hull}, \path{Posterior.compact_hull}, \path{Posterior.exists_minimum}, \path{Posterior.recover_mean}, \path{Posterior.line_mem}, \path{Posterior.realize}, \path{Posterior.minimum}, \path{eq_pos_convex_span_of_mem_convexHull}, \path{AffineBasis.interior_convexHull}, in \path{P0064/Corollaries.lean}, \path{B0184/Cost/Posterior.lean}, \path{B0184/Cost/Variation.lean}, \path{B0184/Finite/ConvexHull.lean}, \path{B0184/Cost/Graph.lean}, \path{B0184/Cost/Minimum.lean}, \path{Mathlib/Analysis/Convex/Caratheodory.lean}, \path{Mathlib/Analysis/Normed/Affine/AddTorsorBases.lean}
\item[\cref{lem:spread}] \path{Statements.OptimalAuxiliary}, \path{Perturbation.variation_bounds}, \path{Perturbation.cost_identity}, \path{Perturbation.transfer}, \path{Perturbation.entropy_transfer}, \path{Perturbation.loss_bounds}, \path{Alphabet.loss_ge}, \path{Perturbation.adjacent_support}, \path{Perturbation.full_support}, \path{Perturbation.strict_conditional}, in \path{B0184/Statements/Main.lean}, \path{B0184/Cost/Variation.lean}, \path{B0184/Cost/Transfer.lean}, \path{B0184/Alphabet/Entropy.lean}, \path{B0184/Cost/Support.lean}, \path{B0184/Cost/Strict.lean}
\item[\cref{prop:components}] \path{Statements.OptimalAuxiliary}, \path{Statements.ComponentOptimality}, \path{component_optimality}, \path{M_components}, \path{component_given}, \path{component_weight}, \path{component_pos}, \path{IsFnOf.mutualInfo_eq}, \path{IsFnOf.costE}, \path{IsFnOf.costT}, \path{index_isFnOf}, \path{Extension.restrict}, \path{E_components_ge}, \path{T_components_ge}, \path{Components.assemble}, \path{Components.assemble_costE}, \path{Components.assemble_costT}, \path{E_components}, \path{T_components}, \path{entropy_le_pair}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{B0184/Cost/Component.lean}, \path{B0184/Cost/Common.lean}, \path{B0184/Cost/Restriction.lean}, \path{B0184/Cost/Assembly.lean}, \path{B0184/Cost/AssemblyCost.lean}, \path{B0184/Cost/Optimal.lean}, \path{B0184/Finite/Basic.lean}
\item[\cref{def:modulus}] \path{tv}, \path{entropyModulus}, \path{roundFactor}, \path{Real.binEntropy}, in \path{B0184/Continuity/Variation.lean}, \path{B0184/Statements/Main.lean}, \path{Mathlib/Analysis/SpecialFunctions/BinaryEntropy.lean}
\item[\cref{lem:facts}] \path{Divergence.scalar}, \path{divergence}, \path{tv_le}, \path{information_divergence}, \path{posterior_support}, \path{posterior_tv}, \path{prediction_entropy}, \path{error_bound}, \path{conditional_entropy_le}, \path{entropy_continuity}, \path{posterior}, \path{entropy_transport}, \path{condEntropy_mean}, \path{transport}, \path{tv_comm}, \path{corrected}, \path{corrected_snd}, \path{corrected_error}, \path{corrected_entropy}, \path{continuous_entropyModulus}, \path{entropyModulus_zero}, \path{entropyModulus_nonneg}, \path{entropyModulus_affine}, \path{entropyModulus_tangent}, \path{entropyModulus_average}, \path{entropyModulus_mono}, \path{Extension.correct}, \path{conditional_info_continuity}, \path{corrected_cost}, \path{T_continuity_le}, \path{equality_criterion}, in \path{B0184/Continuity/Logarithm.lean}, \path{B0184/Continuity/Distance.lean}, \path{B0184/Continuity/Information.lean}, \path{B0184/Continuity/Prediction.lean}, \path{B0184/Continuity/Error.lean}, \path{B0184/Continuity/Conditional.lean}, \path{B0184/Continuity/Variation.lean}, \path{B0184/Continuity/Coupling.lean}, \path{B0184/Continuity/Modulus.lean}, \path{B0184/Continuity/Average.lean}, \path{B0184/Rigidity/Rates.lean}, \path{B0184/Continuity/Correction.lean}, \path{B0184/Verify.lean}
\item[\cref{lem:quantize}] \path{levels}, \path{quantize}, \path{quantize_eq}, \path{quantize_diameter}, \path{quantized}, \path{quantized_isFnOf}, \path{quantized_loss}, \path{quantized_card}, \path{tower}, \path{posterior_close}, \path{condEntropy_close}, \path{condInfo_loss_le}, \path{mutualInfo_process}, \path{cost_quantized}, in \path{B0184/Continuity/Quantization.lean}, \path{B0184/Continuity/Tower.lean}, \path{B0184/Finite/Chain.lean}, \path{B0185/Continuity/Cap.lean}
\item[\cref{lem:round}] \path{Extraction.round_exists}, \path{Extraction.entropyLoss}, in \path{B0184/Extraction/Estimate.lean}, \path{B0184/Extraction/Round.lean}
\item[\cref{prop:extract}] \path{Statements.SingleCopyEstimate}, \path{Statements.EqualityCriterion}, \path{single_copy_estimate}, \path{Tinf_eq_zero_iff}, \path{equality_criterion}, \path{R0478}, \path{cor_stabilized_extraction}, \path{extraction_step}, \path{extractionBound}, \path{thm_block_bound_and_criterion}, in \path{B0184/Statements/Main.lean}, \path{B0184/Extraction/Estimate.lean}, \path{B0184/Extraction/Zero.lean}, \path{B0184/Verify.lean}, \path{P0064/Extraction.lean}, \path{P0064/Theorems.lean}
\item[\cref{lem:thinning}] \path{ThinningData}, \path{thinning}, \path{sideOf}, \path{blockInfo}, \path{localInfo}, \path{attach}, in \path{B0184/Rigidity/Hybrid.lean}, \path{B0184/Rigidity/Thinning.lean}, \path{B0184/Rigidity/Attach.lean}
\item[\cref{lem:withheld}] \path{FullChannel}, \path{rowChannel}, \path{columnChannel}, \path{labelVector}, \path{labelError}, \path{coordinate_bound}, \path{localInfo}, \path{blockLaw}, in \path{B0184/Rigidity/Sides.lean}, \path{B0184/Rigidity/Posterior.lean}, \path{B0184/Rigidity/Bounds.lean}, \path{B0184/Rigidity/Thinning.lean}, \path{B0184/Rigidity/Block.lean}
\item[\cref{def:covering}] \path{LawSpace}, \path{IsProductTable}, \path{IndependentCoveringOn}, \path{CompactIndependentCovering}, in \path{B0185/Statements/Main.lean}
\item[\cref{def:grids}] \path{Grid}, \path{Supported}, \path{empirical}, \path{arrayDistance}, \path{ArrayPasses}, \path{SharpArrayTests}, \path{SmallDiscrepancy}, \path{uniformLaw}, \path{HasUniformLaw}, in \path{B0185/Statements/Main.lean}
\item[\cref{def:linear-tests}] \path{LineTest}, \path{LinearTestsFeasible}, \path{LinearTests}, \path{sampleMean}, \path{LineBound}, in \path{B0185/Statements/Main.lean}
\item[\cref{lem:labels}] \path{LabelModel}, \path{LabelModel.row}, \path{LabelModel.col}, \path{LabelModel.source}, \path{LabelModel.Approximates}, \path{approximation_of_cost}, \path{label_approximation}, \path{productDistance}, \path{LabelApproximation}, \path{approximation_of_cover}, in \path{B0185/Arrays/Approximation.lean}, \path{B0185/Arrays/Distance.lean}, \path{B0185/Arrays/Sampling.lean}, \path{B0185/Covering/Equivalence.lean}
\item[\cref{thm:covering}] \path{Statements.CoveringCriterion}, \path{R0484}, \path{covering_criterion}, \path{small_discrepancy_iff}, \path{thm_covering}, in \path{B0185/Statements/Main.lean}, \path{B0185/Verify.lean}, \path{B0185/Criteria.lean}, \path{P0064Covering/Theorems.lean}
\item[\cref{prop:finite-order}] \path{Statements.CoveringCriterion}, \path{R0484}, \path{covering_criterion}, \path{thm_covering}, in \path{B0185/Statements/Main.lean}, \path{B0185/Verify.lean}, \path{B0185/Criteria.lean}, \path{P0064Covering/Theorems.lean}
\item[\cref{prop:component-tests}] \path{Statements.ComponentCriterion}, \path{R0485}, \path{component_criterion}, \path{rate_bound}, \path{uniform_gap_iff_strict}, \path{thm_component_tests}, in \path{B0185/Statements/Main.lean}, \path{B0185/Verify.lean}, \path{B0185/Criteria.lean}, \path{B0185/Rigidity/Equality.lean}, \path{P0064Covering/Theorems.lean}
\item[\cref{cor:power-rates}] \path{blockEquiv}, \path{power_block}, \path{T_power_block}, \path{rate_power_block}, \path{cor_power_Tinf}, \path{cor_power_margin}, in \path{P0064Covering/Powers.lean}
\item[\cref{cor:certificates}] \path{cor_linear_tests_fail}, \path{cor_linear_pass_bound}, \path{cor_zero_uniform_records}, \path{cor_component_witness}, in \path{P0064Covering/Tests.lean}
\item[\cref{prop:no-test-order}] \path{prop_no_test_order}, \path{cor_no_test_order}, in \path{P0064Covering/NoTestOrder.lean}
\item[\cref{def:star}] \path{NoFourCycle}, \path{StarCriterion}, in \path{B0184/Statements/Main.lean}
\item[\cref{prop:stars}] \path{Statements.FourCycleFreeCriterion}, \path{Statements.BlockBoundAndCriterion}, \path{Statements.BlockProfile}, \path{R0478}, \path{R0483}, \path{four_cycle_free_criterion}, \path{four_cycle_free_zero}, \path{binary_records_of_star}, \path{star_of_vertexLaw}, \path{noFourCycle_component}, \path{cycle_facts}, \path{cycle_gap}, \path{erasure_clauses}, \path{connected_strict}, \path{erasure_star_iff}, \path{erasure_strict}, \path{E_le_M}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{B0184/Rigidity/Criterion.lean}, \path{B0184/FourCycle/Construction.lean}, \path{B0184/FourCycle/Star.lean}, \path{B0184/Rigidity/Cycles.lean}, \path{B0184/Rigidity/Erasure.lean}, \path{B0184/Cost/Equality.lean}
\item[\cref{prop:disjoint}] \path{Statements.ComponentCriterion}, \path{DisjointRows}, \path{DisjointRowBound}, \path{R0485}, \path{coupling_lower}, \path{row_cross_bound}, \path{disjoint_rows_bound}, \path{disjointRows_T_ne_zero}, \path{T_transpose}, \path{disjoint_row_bound}, \path{component_criterion}, \path{connected_uniform_gap}, \path{posterior_tv}, \path{conditional_tv_le}, \path{mean_le_sqrt}, \path{excess_of_component}, \path{cor_component_excess_rows}, \path{cor_component_excess_columns}, \path{thm_disjoint}, in \path{B0185/Statements/Main.lean}, \path{B0185/Verify.lean}, \path{B0185/Rigidity/Disjoint.lean}, \path{B0185/Criteria.lean}, \path{B0185/Rigidity/Equality.lean}, \path{B0184/Continuity/Information.lean}, \path{B0184/Rigidity/Distance.lean}, \path{P0064Covering/Components.lean}, \path{P0064Covering/Theorems.lean}
\item[\cref{def:realization}] \path{RealizesTriple}, \path{RealizesRay}, \path{minInfo}, \path{ratioRegion}, in \path{B0184/Statements/Main.lean}
\item[\cref{thm:ratios}] \path{Statements.TripleRatios}, \path{Statements.EntropyRatios}, \path{Statements.ExactRatios}, \path{R0477}, \path{triple_ratios}, \path{entropy_ratios}, \path{scaled_attainable}, \path{Ratios.ray_sufficiency}, \path{Ratios.minimum_sufficiency}, \path{Ratios.region_sufficiency}, \path{thm_exact_ratios}, in \path{B0184/Statements/Main.lean}, \path{B0184/Verify.lean}, \path{B0184/Ratios/Main.lean}, \path{P0064/Theorems.lean}
\item[\cref{def:spectral}] \path{Ratios.Hypercontractive}, \path{Ratios.complexForm}, \path{Ratios.SpectralBound}, \path{Ratios.centered}, \path{Ratios.regularLaw}, in \path{B0184/Statements/Main.lean}
\item[\cref{prop:bilinear}] \path{Ratios.E_eq_of_hypercontractive}, \path{Ratios.objective_ge}, \path{Ratios.tilt}, \path{Ratios.sum_tilt}, \path{Ratios.sum_log_mass}, \path{Statements.RegularGraphBound}, \path{regular_graph_bound}, \path{Ratios.regular_hypercontractive}, \path{Ratios.numerical_bound}, \path{Ratios.form_centered}, \path{Ratios.regular_rows}, \path{Ratios.law_of_rows}, \path{Posterior.cost_posterior}, \path{Posterior.objective}, \path{E_le_M}, \path{cor_bilinear_equality}, in \path{B0184/Ratios/Hypercontractivity.lean}, \path{B0184/Statements/Main.lean}, \path{B0184/Ratios/Main.lean}, \path{B0184/Ratios/Regular.lean}, \path{B0184/Ratios/Bilinear.lean}, \path{B0184/Ratios/Mixing.lean}, \path{B0184/Cost/Posterior.lean}, \path{B0184/Cost/Equality.lean}, \path{P0064/Ratios.lean}
\item[\cref{prop:record-test}] \path{costE_sub_M}, \path{E_eq_M_iff}, in \path{P0064/Ratios.lean}
\end{itemize}
\end{small}

\end{document}